\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem}
\usepackage[margin=28mm,headheight=15pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs}
\ifdefined\pdfmapfile\pdfmapfile{+rsfs.map}\fi
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={A proof of Sharifi's conjecture},pdfauthor={Fukuhiro Ueda}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Cl}{Cl}

\DeclareMathOperator{\coker}{coker}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\cor}{cor}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\OO}{\mathcal O}
\newcommand{\ar}{\mathrm{ar}}
\newcommand{\et}{\mathrm{\acute et}}
\title{A proof of Sharifi's conjecture}
\author{Fukuhiro Ueda}
\address{Research Institute for Mathematical Sciences, Kyoto University, Kyoto 606--8502, Japan}
\date{2 January 2027}
\begin{document}
\raggedbottom
\begin{abstract}
We prove Sharifi's conjecture for every odd prime $p$ and every
level $m\ge5$. The two maps constructed by Sharifi between the
Eisenstein quotient of $H_1(X_1(m),\Z_p)^+$ and
$(K_2(\Z[\zeta_m])\otimes\Z_p)^+$ are mutually inverse.

The main idea is to vary the tame conductor at a fixed zero of a
cyclotomic characteristic series. We choose auxiliary primes so
that the derivatives of a presentation matrix for a Galois
cohomology group in the corresponding character directions span
all linear maps from its kernel to its cokernel. This yields a
non-zero-divisor in the annihilating ideal obtained from winding
classes. Specialization to the original level then gives the
inverse identity on the entire primary component, even at a
multiple zero. As an application we prove the
generation conjecture of McCallum and Sharifi under Vandiver's
hypothesis.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

Let $p$ be an odd prime and $m\geq5$ an integer. Put $m=Mp^r$ with
$p\nmid M$ and $r\geq0$. Choose an embedding $\overline{\Q}\subset\mathbf C$
and write $\zeta_m=\exp(2\pi i/m)$. We consider the groups
\[
 P_m=H_1(X_1(m)(\mathbf C),\Z_p)^+/I_m,\qquad
 Y_m=\bigl(K_2(\Z[\zeta_m])\otimes\Z_p\bigr)^+ .
\]
Here $+$ denotes invariants under complex conjugation. For the
covariant Hecke action with geometric diamonds $\langle d\rangle$,
the Eisenstein ideal $I_m$ is generated by
\[
 T_\ell-1-\ell\langle\ell\rangle\quad(\ell\nmid m),\qquad
 U_\ell-1\quad(\ell\mid m).
\]
We normalize Sharifi's maps $\varpi_m:P_m\to Y_m$ and
$\Upsilon_m:Y_m\to P_m$ as in \cite[pp.~3, 11--15]{Survey}.

\begin{theorem}[Sharifi's conjecture, {\cite[Conjecture~7]{Survey}}]\label{thm:main}
For every odd prime $p$ and every $m\geq5$ one has
\[
 \varpi_m\Upsilon_m=1_{Y_m},\qquad
 \Upsilon_m\varpi_m=1_{P_m}.
\]
The identities are equivariant for $(\Z/m\Z)^\times/\{\pm1\}$.
\end{theorem}

\subsection{The arithmetic question}
On relative homology Sharifi's map sends the adjusted Manin
symbol $[a:b]_m$, with $a,b\ne0\bmod m$, to the plus projection of
$\{1-\zeta_m^a,1-\zeta_m^b\}$. The reverse map uses an
extension of Galois modules cut out of the homology of the same
curve, with a prescribed splitting at $p$. The question is whether this extension recovers the
original modular symbol, with the given normalization.

This question brings together two earlier developments.
Mazur's study of the Eisenstein ideal and the winding
homomorphism \cite[Ch.~II, \S18]{Mazur} and Ribet's construction
of unramified extensions \cite{Ribet} led to the use of
Eisenstein congruences in the arithmetic of cyclotomic fields.
Mazur and Wiles \cite{MW} proved the main conjecture over
$\Q$. Hida's ordinary theory and Ohta's integral
Eichler--Shimura theory \cite{GOhta99,GOhta00} give the
Galois modules in the tower. On the arithmetic side McCallum
and Sharifi \cite[Conjecture~5.3]{MCSh} asked whether symbols
of $p$-units generate the $p$-part of $K_2$ at level $p$ under
Vandiver's hypothesis.

Sharifi formulated the comparison in the tower in
\cite[Conjecture~4.12]{Orig} and the equivariant finite-level
question in \cite[Conjecture~7]{Survey}. We follow the latter,
including the normalization of Remark~9 there. The two maps
are defined in \S\S\ref{sec:conv}, \ref{sec:onto} and
\ref{sec:norm}. Surjectivity of the symbol map alone gives
generation by cyclotomic symbols on the plus part at prime-power
levels. We give the deductions, including the passage to the
full group under Vandiver's hypothesis, in
\S\ref{sec:applications}.

\subsection{Earlier results}
Fukaya and Kato \cite[Theorem~5.2.3]{FK} proved the Eisenstein
property of the symbol map for $p\ge5$ dividing the level.
Sharifi and Venkatesh \cite[Theorem~4.3.7]{SV} treated the
operators away from the level on absolute homology.
Lecouturier and Wang \cite[Theorems~1.4 and~1.6]{LW} proved
compatibility under change of level and obtained the full
Eisenstein property on absolute homology after inverting $6$.
Xu \cite[Theorem~1.2]{Xu} proved the stronger assertion on
relative homology after inverting $2$. We need the Hecke
relations only on absolute cycles. In \S\ref{sec:badoperators}
we deduce them at the primes dividing the level, including
at $3$, from the norm relation of Lecouturier and Wang by
transfer and passage to the cyclotomic tower.

On the Galois side, Wake and Wang-Erickson \cite{WWE} studied the kernel and
cokernel of the reverse map using ordinary pseudorepresentations.
Ohta \cite{GOhta20,GOhta26} proved an isomorphism theorem using
the vanishing of subgroups of multiplicative type. Vu
\cite[\S\S4.1, 4.3]{GVu} studied the ordinary filtration and
the Galois orbit for nonexceptional characters. At an exceptional
zero the map out of the unramified class module can vanish
after localization \cite{SW21}. Shih and Wang computed a local
Hilbert symbol in \cite[Theorem~4.2]{SW21} and subsequently
obtained a weight-one factorization under a Gorenstein
hypothesis \cite[Theorem~1.2]{SW26}. The connecting homomorphism
used here retains the local section at $p$. We will need it
even for a globally split extension.

For an even character $\vartheta$ in the range of
\cite[(1)]{Survey} use, in this paragraph, the conventions of
that paper. Write $\xi_\vartheta=\xi_{\infty,\vartheta}^{(p)}$
for the cyclotomic series and put $X=[t]-1$ with
$t\in 1+p\Z_p$ determined by $(1-p^{-1})\log_p t=1$.
Let $\xi'_\vartheta$ denote the image of
$(1+X)d\xi_\vartheta/dX$ in the Eisenstein quotient.
Fukaya and Kato \cite[Theorem~7.2.3(1)]{FK} proved the
derivative identity after inverting $p$. The integral refinement
uses the work of Fukaya, Kato and Sharifi \cite{FKS} on zeta
elements. See Sharifi \cite[Theorem~5.21]{JEMS} for the proof.
In the normalization of \cite[Theorem~8 and Remark~9]{Survey}
it reads
\[
 \xi'_\vartheta(\Upsilon_\vartheta\varpi_\vartheta-1)=0
 \qquad\text{in }\End(P_\vartheta).
\]
A multiple factor of $\xi_\vartheta$ can divide $\xi'_\vartheta$.
Even a check of an endomorphism on the residue fields of all the
zeros would leave its action on the higher powers of such factors
undetermined. We first study the action of $\varpi_m\Upsilon_m$ on arithmetic
classes.

The winding calculation of \cite[\S10.3, Theorem~7.2.3(2)]{FK}
already identifies both maps on one distinguished class in its
range of validity. See \cite[Theorem~10 and Remark~11]{Survey}
for the relation with the symbol $\{1-\zeta_m,p\}$ and the
reciprocity map on units. In \S\ref{sec:winding} we use differences
of paths and a variable rational prime in the second entry of a
symbol. The resulting family tests the alternating products of
values of two Galois cocycles. We then need an argument showing
that the annihilators obtained from these tests force equality of
the maps.

The use of auxiliary primes congruent to $1$ modulo high powers
of $p$ to detect cohomology classes goes back to Wiles
\cite[pp.~521--523]{Wiles}. The passage through compatible
finite reductions is related to the argument of Taylor and
Wiles \cite[proof of Proposition~3]{TW}. An earlier use in
the theory of class groups is \cite{Brumer}. The specific idea
of choosing the same primes to detect a kernel and a dual
cokernel comes from \cite[\S11]{ATG}. We use no theorem of
that preprint.

The point of varying the tame conductor is to obtain a
non-zero-divisor before returning to the original level.
At a fixed zero of the cyclotomic series the derivatives in the
auxiliary directions span all maps from the kernel to the
cokernel of a rectangular presentation matrix. Its maximal minors
then generate an ideal of height at least two, unless they
generate the unit ideal. A second, square matrix presents the
module containing the class we wish to kill. Its associated
primes have height one. We show that the ideal furnished by the
winding calculation avoids all these primes. Specialization
preserves the vanishing of the class with its prescribed local
coordinates, including at a multiple zero.

\subsection{Structure of the argument}
The following diagram gives the dependencies. The two arrows
into the normalization come from independent results.
\[
\begin{array}{c@{\quad}c@{\quad}c}
\text{Ordinary orbit (Appendix~\ref{app:geom})}&&
                  \text{Main conjecture}\\
\downarrow&&\downarrow\\
 U_t\text{ surjective }(\S\ref{sec:onto}) &&
                     L_mY_m=0\ (\S\ref{sec:openperiod})\\
\searrow&&\swarrow\\
\multicolumn{3}{c}{L_mP_m=0,\quad
    \Upsilon_m\text{ surjective }(\S\ref{sec:norm})}\\
\multicolumn{3}{c}{\big\downarrow\ \text{Winding }(\S\ref{sec:winding})}\\
\multicolumn{3}{c}{\text{Annihilation of the two differences}}\\
\multicolumn{3}{c}{\big\downarrow\ \text{Tame variation and descent }
      (\S\S\ref{sec:variation}--\ref{sec:end})}\\
\multicolumn{3}{c}{\varpi_m\Upsilon_m=1,\quad \Upsilon_m\varpi_m=1}
\end{array}
\]
The two uses of primes are distinct. A test prime
$\ell\equiv-1\bmod mp$ supplies a winding class.
The primes $q\equiv1\bmod p^n$ supply independent characters
by which we vary the tame conductor. The Galois cohomology
criterion of Theorem~\ref{thm:variation} can be read separately
using only \S\S\ref{sec:ar}--\ref{sec:structure}.
Its application uses equality on the full primary modules,
including when a characteristic series has multiple zeros.
Proposition~\ref{prop:oneprime} isolates the simpler argument
at a point outside the common support.

\subsection{Conventions}
We use arithmetic Frobenius and covariant homology.
The action of a group element $[d]$ is $\sigma_d$ on arithmetic
classes and $\langle d\rangle^{-1}$ on homology.
Thus our character $\theta$ is labelled $\theta^{-1}$ in
\cite{Survey}. Complex conjugation is denoted by $c$.
The twist $(1)$ is by the cyclotomic character $\varepsilon$.
Unless a projection is specified, all finite $p$-groups in the
diamond operators are retained. The proof of
Theorem~\ref{thm:main} uses neither a squarefreeness assumption nor an
intermediate global zeta map as in \cite[Theorem~5.25]{JEMS}.

\medskip
\noindent\emph{Acknowledgment.}
The author used ChatGPT and Codex in developing the arguments
and preparing the manuscript, and Claude for a critical reading
of an earlier version.

\section{Hecke actions and the symbol map}\label{sec:conv}
\subsection{Actions}
Write $G_{\Q}=\Gal(\overline{\Q}/\Q)$, $c$ for complex conjugation
and $\varepsilon$ for the $p$-adic cyclotomic character. For each
finite prime fix an embedding into a local algebraic closure, with
decomposition group $G_v$ and inertia $I_v$. Frobenius is arithmetic.
Let $\varepsilon_m$ be the character on $\mu_m$. Put
\[
 R=R_m=\Z_p[(\Z/m\Z)^\times/\{\pm1\}],\qquad
 \delta(g)=\varepsilon(g)[\varepsilon_m(g)]^{-1},\quad
 D=\delta^{-1},\qquad W=\varepsilon\delta .
\]
For an $R$-module $B$, $B(\rho)$ denotes the module with scalar
action $\rho$. We write $(1)$ for twist by $\varepsilon$.
In particular $R(W)=R(\delta)(1)$. When using an infinite tower
we take these characters in its completed group ring.

Write $\iota$ for the involution $[d]\mapsto[d]^{-1}$.
Our group element $[d]$ acts as $\sigma_d:\zeta_m\mapsto\zeta_m^d$ on
arithmetic classes and as $\langle d\rangle^{-1}$ on homology.
It corresponds to $\iota([d])$ in the notation of \cite{Survey}.
Thus the character $\theta$ in our notation corresponds to the label
$\theta^{-1}$ there. On homology put
\[
 T=T_m=H_1(X_1(m)(\mathbf C),\Z_p)/I_m,\qquad P=P_m=T^+ .
\]
We use the model with a point of order $m$ and rational cusp $0$.
The Galois action on compact homology is the covariant action on
the Tate module of the Jacobian, or equivalently the action on
$H^1_{\et}$ with twist $(1)$. For a Galois-stable set of cusps
$\mathscr C$ we use the comparison and duality isomorphism
\[
 H_1(X_1(m)(\mathbf C),\mathscr C,\Z_p)
 \simeq H^1_{\et}((X_1(m)-\mathscr C)_{\overline{\Q}},\Z_p(1)).
\]
In this description the map to degree-zero cusp divisors is
the boundary of paths, terminal endpoint minus initial endpoint.
The Betti generator of a positive loop agrees with the positive
Kummer winding number. We use compatible roots of unity to
identify the Betti Tate twist.
An operator written $T_\ell^*$ or $U_\ell^*$ in a dual description
of the adjusted symbols denotes the action corresponding to the
above operator on cycles. All signs on homology refer to $c$, independently
of the sign in the quotient defining $R$.

\begin{lemma}\label{lem:sign}
In the decomposition $T=P\oplus T^-$ the matrix of $g$ is
\[
 \rho(g)=\begin{pmatrix}1&b_g\\c_g&\delta(g)\end{pmatrix},
 \qquad b_gc_{g'}=c_gb_{g'}=0\quad(g,g'\in G_{\Q}).
\]
\end{lemma}
\begin{proof}
The Eichler--Shimura relation of \cite[Step~2, p.~12]{Survey}
and the definition of $I_m$ give
$\rho(g)+\delta(g)\rho(g)^{-1}=(1+\delta(g))1_T$
at every good Frobenius away from $p$. This is conjugation invariant,
so Chebotarev and continuity give it for every $g$. Write the same
formula at $cg$, use $\rho(c)=\operatorname{diag}(1,-1)$ and
$\delta(c)=-1$, and multiply that formula on the left by $\rho(c)$.
Adding the two formulas gives the two claimed diagonal blocks,
since the diagonal blocks of $\rho(g)^{-1}$ cancel. Now compare the
diagonal blocks of $\rho(gg')$ and $\rho(g)\rho(g')$.

\end{proof}

\subsection{Relative symbols and absolute cycles}\label{sec:relsym}
Put
\[
 \mathcal H_m=H_1(X_1(m)(\mathbf C),\Z_p)^+,\qquad
 \mathcal K_m=\bigl(K_2(\Z[\zeta_m,1/m])\otimes\Z_p\bigr)^+ .
\]
Localization identifies $Y_m$ with a subgroup of $\mathcal K_m$
since the $K_2$ of a finite field is zero.
Write $w_m z=-1/(mz)$. For
$\left(\begin{smallmatrix}A&B\\u&v\end{smallmatrix}\right)
\in\mathrm{SL}_2(\Z)$ the adjusted Manin symbol $[u:v]_m$ is the
plus projection of the image by $w_m$ of the path from $B/v$ to $A/u$.
Rows are read modulo $m$. The symbols with both entries nonzero
generate the plus part of homology relative to the cusps away
from the fibre of $0$ on $X_0(m)$. By the construction of
Busuioc and Sharifi \cite[Proposition~4.3.2]{SV}, the rule
\[
 [u:v]_m\longmapsto
 \{1-\zeta_m^u,1-\zeta_m^v\}^+
\]
defines a homomorphism on this relative group with values in
$\mathcal K_m$. We write $\Phi_m:\mathcal H_m\to\mathcal K_m$
for its restriction to absolute cycles. The Fricke involution
interchanges the two diamond actions, so that $[d]$ sends
$[u:v]_m$ to $[du:dv]_m$ and acts on its image by $\sigma_d$.
This is the convention of \cite[\S\S1.2--1.4]{LW}. Throughout,
$(1+c)/2$ identifies coinvariants with invariants.

\begin{lemma}\label{lem:intgood}
The image of $\Phi_m$ lies in $Y_m$, and
$\Phi_m(T_\ell-1-\ell\langle\ell\rangle)=0$ for $\ell\nmid m$.
\end{lemma}
\begin{proof}
The comparison with the absolute map is
\cite[Proposition~4.3.3]{SV}. Conjugating the relation of
\cite[Theorem~4.3.7]{SV} by $w_m$ gives
$\Phi_m T_\ell=(1+\ell\sigma_\ell^{-1})\Phi_m$,
as required.

For completeness we check the residues. Fix a prime over $q\mid m$
and write $m=q^an$, $q\nmid n$. At $q=p$ the residue multiplicative
group has order prime to $p$. Otherwise write its $p$-part additively.
The sign in the tame symbol disappears since $p$ is odd.

Suppose $n>1$. The first entry $1-\zeta_m^u$ has positive valuation
exactly when $n\mid u$, in which case the valuation is $q^{v_q(u)}$
and $Av\equiv1\bmod n$. The residue of the second entry after
projection is $\tfrac12([1-\bar\zeta_m^v]+[1-\bar\zeta_m^{-v}])$.
Thus the contribution depends only on the terminal cusp before
Fricke, which determines $u\bmod m$ and $A\bmod(u,m)$ up to
simultaneous sign. For $n\mid v$, the congruence $Bu\equiv-1\bmod n$
gives the same function of the initial cusp with opposite sign.

If $n=1$, put $\pi=1-\zeta_m$. For $j=v_q(u)<a$, expansion of
$1-(1-\pi)^{q^j}$ using $v_\pi(q)=q^{a-1}(q-1)$ gives
$(1-\zeta_m^u)/\pi^{q^j}\equiv u/q^j\bmod\pi$.
Since raising to $q^j$ acts trivially on $\F_q^\times$, the
residue is again a difference of cusp values. Such differences
sum to zero on absolute cycles, so localization gives the claim.
\end{proof}

\subsection{Operators at primes dividing the level}\label{sec:badoperators}
For a prime $q$ let $\pi_1,\pi_2:X_1(mq)\to X_1(m)$ be given
by $z\mapsto z$ and $z\mapsto qz$, respectively. We denote
homological transfer by $\pi_i^!$. For $q\mid m$ let
$N:\mathcal K_{mq}\to\mathcal K_m$ and
$\res:\mathcal K_m\to\mathcal K_{mq}$ be norm and restriction.

\begin{lemma}\label{lem:transfer}
If $q\mid m$, then on absolute homology
\[
 N\Phi_{mq}=\Phi_m\pi_{1*},\qquad
 \Phi_{mq}\pi_2^!=\res\Phi_m,\qquad
 \pi_{1*}\pi_2^!=qU_q .
\]
In particular $q\,\Phi_m(U_q-1)=0$.
\end{lemma}
\begin{proof}
The first identity is the restriction of
\cite[Theorem~1.4(i)]{LW} to absolute cycles. It holds before
passage to the Eisenstein quotient, with $2$ inverted.

For the second, $\pi_2w_{mq}=w_m\pi_1$. Thus on an adjusted
symbol we first lift the path by $\pi_1$ before applying
$w_{mq}$. Put $\Gamma=\Gamma_1(m)$ and $\Gamma'=\Gamma_1(mq)$.
The cosets in $\Gamma'\backslash\Gamma$ are parametrized by
the bottom rows $(mi,1+mj)$ modulo $mq$, with $i,j\bmod q$.
Each row is primitive since $q\mid m$, so it extends to a
matrix in $\mathrm{SL}_2(\Z/mq\Z)$. Lifting by elementary
matrices gives an element of $\Gamma$. Two lifts $\gamma_1,\gamma_2$
give the same row precisely when $\gamma_1\gamma_2^{-1}\in\Gamma'$.
Right multiplication by the matrix of
the symbol gives all the lifts
\[
             (u+am,v+bm)\pmod{mq},\qquad a,b\bmod q .
\]
The choice of the row $(u,v)$ modulo $m$ fixes the sign, since
a primitive row is distinct from its negative for $m\ge5$.
Both coordinates of every lift are nonzero modulo $mq$.

This calculation on relative paths computes transfer on
absolute cycles. Indeed, triangulate with the cusps among the
vertices and lift open edges and faces. The lifted edges count
each point over an endpoint with its ramification index, so the
boundary of a closed chain still vanishes. On cycles avoiding the
branch values this is the usual transfer. The lifted symbols
therefore give the second identity by bilinearity and
\[
 \prod_{a\bmod q}(1-\zeta_{mq}^{u+am})=1-\zeta_m^u
\]
together with the same formula for $v$. All the maps commute
with the plus projection.

For the third identity put $D_q=\operatorname{diag}(q,1)$ and
$B_q=\{\gamma\in\Gamma:q\mid\gamma_{12}\}$. Both inclusions
$D_q\Gamma'D_q^{-1}\subset B_q\subset\Gamma$ have index $q$.
In fact reduction modulo $q$ gives
$[\Gamma:B_q]=q$, and conjugation preserves covolume, while
$[\Gamma:\Gamma']=q^2$ by the row count. With $T_0(z)=z+1$,
the $T_0^j$ for $0\le j<q$ represent $B_q\backslash\Gamma$.
The lifts along $\pi_2$ followed by $\pi_1$ are represented by
$D_q^{-1}bT_0^jz$, where $b$ runs over representatives for
$(D_q\Gamma'D_q^{-1})\backslash B_q$.
Since $D_q^{-1}bD_q\in\Gamma$, each branch $z\mapsto(z+j)/q$
of the covariant operator $U_q$ occurs exactly $q$ times.
Finally
\[
 q\Phi_m U_q=\Phi_m\pi_{1*}\pi_2^!
           =N\Phi_{mq}\pi_2^!=N\res\Phi_m=q\Phi_m .
\]
Indeed $\Z[\zeta_{mq},1/m]$ is free over $\Z[\zeta_m,1/m]$
with basis $1,\zeta_{mq},\ldots,\zeta_{mq}^{q-1}$, so that
$N\res$ is multiplication by $q$.
\end{proof}

\begin{lemma}\label{lem:abs}
For every odd $p$ and $m\ge5$ the restriction of the symbol map
to absolute cycles induces an $R_m$-linear map
$\varpi_m:P_m\to Y_m$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:intgood} and~\ref{lem:transfer} it remains
to prove $\Phi_m(U_p-1)=0$ when $p\mid m$. We use the
arithmetic results of Lemmas~\ref{lem:arith} and~\ref{lem:structure}
below, whose proofs are independent of the symbol map.

First, $\pi_{1*}:\mathcal H_{mp}\to\mathcal H_m$ is onto.
For $j=0,1$ the parabolic elements
$A_j=T_0^{-j}\left(\begin{smallmatrix}1&0\\m&1\end{smallmatrix}\right)T_0^j$
have trivial class in compact homology.
If $\gamma\in\Gamma_1(m)$ has bottom row $(mh,1+mk)$, then
the bottom row of $\gamma A_0^a A_1^b$ modulo $mp$ is
\[
              \bigl(m(h+a+b),\,1+m(k+b)\bigr),
\]
as $mp\mid m^2$. Taking $b=-k$ and $a=k-h$ gives a matrix in
$\Gamma_1(mp)$ representing the same class at level $m$.
Filling the cusps gives a surjection from the abelianization of
$\Gamma_1(m)$ onto integral compact homology. Extension of
scalars and the plus projector give the asserted surjectivity.

Given $x_0\in\mathcal H_m$, choose successively
$x_i\in\mathcal H_{mp^i}$ with $\pi_{1*}x_{i+1}=x_i$.
The branches $z\mapsto(z+j)/p$ at both levels give
$\pi_{1*}U_p=U_p\pi_{1*}$. Consequently the classes
\[
              y_i=\Phi_{mp^i}\bigl((U_p-1)x_i\bigr)
\]
are norm compatible and satisfy $p y_i=0$ by
Lemma~\ref{lem:transfer}. They belong to $Y_{mp^i}$ by
Lemma~\ref{lem:intgood}. The injections in Lemma~\ref{lem:arith}
commute with corestriction. Passing to the limit gives
\[
 \varprojlim_i Y_{mp^i}\lhook\joinrel\longrightarrow
 \varprojlim_i F^o_{mp^i}=F^o_\infty
\]
in the notation of \S\S\ref{sec:ar}--\ref{sec:structure}, since
the levels $mp^i$ are cofinal in the tower with tame level
$M=m/p^{v_p(m)}$. By Lemma~\ref{lem:structure} the target has
no $p$-torsion on any component. Thus $(y_i)_i=0$, in particular
$\Phi_m((U_p-1)x_0)=0$.
\end{proof}

\subsection{Change of level}
\begin{lemma}\label{lem:level}
For any prime $q$ put
\[
 \mathscr D_q=
 \begin{cases}
 \pi_{1*},&q\mid m,\\
 \pi_{1*}-[q]^{-1}\pi_{2*},&q\nmid m .
 \end{cases}
\]
This induces $T_{mq}\to T_m$ over $R_{mq}\to R_m$, and
$\varpi_m\mathscr D_q=\cor_{mq/m} \varpi_{mq}$ on $P_{mq}$.
\end{lemma}
\begin{proof}
Only the operator at $q$ needs checking. For $q\nmid m$ one has
\[
 \mathscr D_q(U_q-1)=(T_q-1-q[q]^{-1})\pi_{1*}.
\]
Pair with holomorphic differentials. With $V_q f=qf(qz)$, the dual
map is $f\mapsto f-V_q\langle q\rangle f$. The result follows from
$U_q f=T_q f-V_q\langle q\rangle f$ and $U_q V_q f=qf$.
For $q\mid m$ use $U_q$ on the first degeneracy at both levels.
Conjugate differentials give the other summand and torsion-freeness
gives the integral equalities. For the symbol formula use
Lemma~\ref{lem:transfer} if $q\mid m$ and
\cite[Theorem~1.4(ii)]{LW} on absolute cycles if $q\nmid m$.
The equality with the primes dividing $mq$ inverted implies
the assertion by injectivity of localization on $K_2$.
In particular no division by $q-1$ occurs.
\end{proof}

\section{Arithmetic classes and their local coordinates}\label{sec:ar}
Let $S$ consist of $\infty$ and the primes dividing $Mp$. We also
allow enlarged $S$. Write $G_S=G_{\Q,S}$, $V_S=\Spec\Z[1/S]$,
$X=\Spec\Z[1/p]$, and $j:V_S\hookrightarrow X$, with the finite
primes in $S$ inverted in $\Z[1/S]$. Write $H^i_S$ for continuous
cohomology of $G_S$. Compact support uses Tate cochains at infinity,
which are acyclic here. Put
\[
 E_m=R_m(W),\qquad F^o_{m,S}=H^2_S(E_m).
\]
Abbreviate the latter to $F^o_m$ for the set attached to $m$.
We use $F^o$ with the specified open set even for coefficients
coming from a lower level.

\subsection{The arithmetic realization}
\begin{lemma}\label{lem:arith}
There is an identification $Y_m=H^2_{\et}(X,j_*E_m)$ and
an exact sequence
\begin{equation}\label{eq:arith}
 0\longrightarrow Y_m\longrightarrow F^o_{m,S}
 \longrightarrow \bigoplus_{\substack{q\in S\\ q\ne p,\infty}}
 H^2(\Q_q,E_m)\longrightarrow0 .
\end{equation}
Under inverse Shapiro with full cyclotomic coefficients followed
by projection modulo sign, a plus class is corestricted to the
real subfield.
\end{lemma}
\begin{proof}
For $K=\Q(\mu_m)$ the induced coefficient on $V_S$ for
$\Z_p(2)$ is $\Z_p[\Gal(K/\Q)]$ with action by
$\varepsilon^2[\varepsilon_m]^{-1}$. The quotient killing
$[-1]-1$ is $E_m$. Shapiro identifies the quotient map with
corestriction, whose composite with restriction back is $1+c$ on
the original group. Its inverse on the plus part is half of
restriction. This specifies the identification in
\cite[p.~14]{Survey}. The same calculation holds with the tame
primes filled in. Indeed the direct image under the finite
normalization over $X$ has no higher direct images by proper
base change at finite precision. Its stalks at the branch primes are
the inertia invariants of the permutation modules with twist, giving
$j_*$ there. These assertions pass to the inverse limit.

Use Tate's identification for rings of $S$-integers
\cite{Tate}, in the form of \cite[Theorem~1.3]{Weibel}, with the symbol mapping to the cup
product in the displayed order. Inverting $p$ does not alter the
$p$-part of $K_2$, by localization and the orders of the residue
multiplicative groups. At an omitted prime above $q\ne p$ the
residue term in degree one of localization is
$H^0(k_w,\Z_p(1))=0$ and the next term is $H^1(k_w,\Z_p(1))$.
The latter equals local degree two, by localization over the
henselian ring. This proves exactness through the middle term
of \eqref{eq:arith}. Put $E_{m,a}^*=\Hom(E_m/p^a,\mu_{p^a})$.
By local duality and the last terms of the Poitou--Tate sequence
\cite[Theorems~(7.2.6) and~(8.6.10)(i)]{NSW}, the cokernel of
\[
 H^2_S(E_m/p^a)\longrightarrow
        \bigoplus_{v\in S}H^2(\Q_v,E_m/p^a)
\]
is dual to $H^0_S(E_{m,a}^*)$. This group vanishes since $c$
acts as $-1$ on $E_{m,a}^*$. Passing to the inverse limit by
compactness and projecting away from $p$ gives the asserted
surjection. For the compactly supported pairing we use
\cite[\S2.4]{WRec}.
\end{proof}

\begin{remark}\label{rem:raw}
By inverse Shapiro we mean the map from field classes to cohomology
with the regular coefficient. On the kernel of the cyclotomic
action the coefficient at $[d]$ before passage to the sign quotient
is $\sigma_{d^{-1}}$ applied to the identity coefficient. This
follows by conjugating cochains, including the twist on the values,
and using the inverse regular action. The formula holds in
cohomology and pointwise for degree-one cocycles on subgroups
acting trivially on the coefficients. Projection to $R$ adds the
entries indexed by $d,-d$. For an odd coefficient, normalization
at $c$ means subtracting the unique coboundary giving value zero
there. A normalized cocycle is determined by its class.
\end{remark}

\subsection{Cochains and base change}
All local coefficient rings in the cochain calculation are
complete Noetherian local rings with finite residue field of
characteristic $p$. Semilocal rings are treated one factor at a time.

\begin{lemma}\label{lem:models}
Let $B$ be such a ring and $L$ a finite free $B$-module with
continuous $B$-linear $G_S$-action. The cochains admit a finite
free model in degrees $0,1,2$ whose differentials vanish over the
residue field. Its ranks equal the residual cohomology dimensions.
The model computes cohomology after tensoring with any finitely
generated compact $B$-module. In particular top cohomology commutes
with these base changes. The analogous assertions hold at a
finite local place. Over $\Q$ a rank-one odd coefficient has ranks
$(0,d+1,d)$, and a rank-one even coefficient has ranks $(e,d+e,d)$,
where $e$ is $1$ or $0$ according as the residual character is
trivial or not.
\end{lemma}
\begin{proof}
Choose an increasing sequence of finite clopen partitions cofinal
for locally constant functions on each power of $G_S$. Such a
sequence exists since there are only countably many finite extensions.
Functions on each partition form a split summand at the next
partition by evaluation on chosen representatives. Successively
extended bases give a direct sum basis at every Artinian precision.
Continuous cochains are therefore adic completions of free modules,
also after completed tensor product.

Over the residue field choose bases for boundaries, representatives
of cohomology and preimages of bases for the next boundaries. Lift
the last two sets and use the actual differentials of the lifted
preimages for the first. These give topological bases. Indeed the
change of basis has an inverse modulo the maximal ideal, and
lifting that inverse and summing the error series gives a two-sided
inverse. The free pairs formed by preimages and boundaries are a
contractible subcomplex with split inclusions in each degree.
Quotienting by it proves the assertion, including after base
change, since the contractions persist. Residual finiteness and
cohomological dimension at most two give the indicated range
\cite[\S\S7.1--7.2, 8.3, in particular (8.3.20)]{NSW}.
For the ranks use the global Euler characteristic
\cite[(8.7.4)]{NSW}, which over $\Q$ is minus the dimension of
the negative part.
\end{proof}

\subsection{The compact class of a homomorphism}
For restriction to local cochains use the shifted cone with
differential
\[
 d(x,y)=(dx,-\res x-dy).
\]
For an $R$-module $B$ with trivial action before twisting, a
compact pair with coefficient $B(D)$ in degree one is a
cocycle $b$ and elements $h_v\in B$ with
\[
 b(g)=(1-D(g))h_v\qquad(g\in G_v).
\]
We call $h_v$ the local coordinate. The primitive whose
coboundary is $b|_{G_v}$ is $-h_v$.

\begin{lemma}\label{lem:trace}
With the above cone, the extension of $R(\delta)$ by $B$ given by
\[
  g(x,y)=(x+\delta(g)b(g)y,\delta(g)y)
\]
and the sections $y\mapsto(h_v y,y)$ has the following connecting
map after twist by $(1)$. A degree-two cocycle $z$ in $E_m$ maps
to the trace of
\[
             (b\cup z,\ (h_v\,\res_v z)_v).
\]
On purely local terms the trace is the sum of the local invariants.
At a finite place away from $p$, if $u$ is unramified with values
in $\Z/p^a$ and $\pi$ is a uniformizer, the resulting invariant of
$u\cup(\pi)$ in $\Z/p^a$ is $u(\operatorname{Fr}_{\rm ar})$.
\end{lemma}
\begin{proof}
Lift $z$ by the section with first coordinate zero and take zero
as its cone coordinate. The first component of its differential
is the left cup with $b$. The local retraction is $(x,y)\mapsto
x-h_vy$, so the negative of the retracted restriction gives the
displayed local component. This is \cite[(2.9), Proposition~2.3.3]{WRec}.
Use the trace for which the positive inclusion of the local
degree-two groups is followed by the sum of invariants, as in
\cite[\S2.4, Remark~3.1.7]{WRec}. For the last assertion lift
$u$ to an integral cochain $\widetilde u$ and take $w^{p^a}=\pi$.
In additive cochain notation,
$d(\widetilde u\cup w)=d\widetilde u\cup w-\widetilde u\cup dw$.
The Brauer class is consequently the cyclic algebra of the
integral Bockstein of $u$ and $\pi$. Its invariant is
$u(\operatorname{Fr}_{\rm ar})/p^a$, by the normalization of the
invariant on unramified cyclic algebras. Evaluation by additive
functionals gives the formula with finite coefficients and the
indicated pairing of twists.
\end{proof}

\begin{proposition}\label{prop:pair}
Call a pair normalized if $b(c)=0$. Cup product and trace give a natural bijection between normalized
compact pairs for $B(D)$ and $\Hom_R(F^o_{m,S},B)$ for finite
$R$-modules $B$. The identity corresponds to a unique pair
$(b_{\ar},(h_{\ar,v})_v)$ with values in $F^o_{m,S}$. Write
$h_{\ar}=h_{\ar,p}$. These assertions persist in the tower with
compact coefficients.
\end{proposition}
\begin{proof}
Write $B^\vee=\Hom_{\rm cts}(B,\Q_p/\Z_p)$ with its transpose
$R$-action. The Tate dual of $B(D)$ is $B^\vee\otimes_R E_m$.
Poitou--Tate identifies the compact group with the Pontryagin dual of
\[
 H^2_S(B^\vee\otimes_R E_m)=B^\vee\otimes_R F^o_{m,S}
\]
by Lemma~\ref{lem:models}. Adjunction gives precisely the asserted
homomorphisms. This proof does not require $B$ to be flat.
Any global coboundary vanishing at $c$ is the coboundary of zero,
since $D(c)=-1$. This proves uniqueness of the entire normalized
pair. Use finite quotients of source coefficients and targets
and the same top-degree base change to pass to compact inverse
limits. Compatible normalized representatives are actual cochains
in the limit.
\end{proof}

\begin{lemma}\label{lem:enlarge}
Under a coefficient quotient at fixed $S$, the two coordinates
$b_{\ar},h_{\ar}$ specialize to the corresponding coordinates for
the quotient. Upon enlarging $S$ without changing the coefficient,
they change by inflation of cocycles and the map on degree two.
\end{lemma}
\begin{proof}
For a quotient use the preceding pairing and base change, testing
against all finite targets. For $S'\supset S$ a compact pair for
$S'$ with the old coefficients has global cocycle zero on inertia
at each extra prime, since it is locally a coboundary and inertia
acts trivially there. It descends to $G_S$ by the cocycle law.
Forgetting the extra local coordinates is dual to the map
$H^2_S\to H^2_{S'}$ by the cup formula and extension by zero on
the compact factor. Applied to the identity at $S'$, this gives
the pair at $S$ pushed through the map on degree two. Normalization
determines the values of both indicated coordinates.
\end{proof}

\section{Integral structure in the cyclotomic tower}\label{sec:structure}
Fix $M$ and take inverse limits by corestriction over $r\geq1$.
Thus $F^o_\infty=H^2_S(R_\infty(W))$, by Shapiro and inverse
limits, as in \cite[\S2.5]{WRec}. Let $\omega$ denote the
Teichm\"uller character and $\Gamma=1+p\Z_p$. Write $1+s=[1+p]$
on the wild factor. On a fixed character of the prime-to-$p$
part of the finite group, after unramified coefficient extension,
the ring has the form
\[
 B=\OO[\Delta][[s]],\qquad
 \Delta=((\Z/M\Z)^\times)_p .
\]
Here $\OO$ is an unramified coefficient DVR with residue field
$k$, and the subscript $p$ denotes the Sylow subgroup. The finite
character at $p$ is written $\omega^i$, with $i$ taken modulo $p-1$.

\begin{lemma}\label{lem:structure}
On this component $F^o_\infty$ is finite free over $\OO$. If the
residual character $\overline W$ is nontrivial it is also free over
$\OO[\Delta]$. At $M=1$ with the minimal set of places it is zero
for $i=0,2$.
\end{lemma}
\begin{proof}
The Kummer coefficient in the full cyclotomic tower is
$\varepsilon(g)[\varepsilon(g)]^{-1}$ with the entire finite
group initially retained. Substituting $D(g)$ for the group
element gives $W$. Explicitly this sends $[a]$ to
$a_p^{-1}[a]$, where $a_p$ is the $p$-adic component. It changes
the finite character by $\omega^{-1}$ and sends $1+s$ to
$(1+p)^{-1}(1+s)$. One must use the full group before passing to
the required sign. This is a projection and an invertible change
of the wild parameter, preserving the tame Sylow group.

For $F_j=\Q(\mu_{Mp^j})$, $j\ge1$, write $A_j$ and $A_{j,S}$
for the $p$-parts of its class group and $S$-class group.
Let $S_j$ be the finite places of $F_j$ over $S$. The Kummer
sequence and the sum of the local Brauer invariants give
\[
 0\longrightarrow A_{j,S}\longrightarrow
 H^2_{\et}(\OO_{F_j}[1/S],\Z_p(1))\longrightarrow
 \ker\left(\bigoplus_{w\in S_j}\Z_p
                \xrightarrow{\ \sum\ }\Z_p\right)\longrightarrow0 .
\]
These sequences pass to inverse limits by compactness.
In particular $\varprojlim_j A_{j,S}$ is a quotient of
$\mathcal X=\varprojlim_j A_j$. By Ferrero--Washington
\cite{FW} and \cite[Proposition~13.23]{Washington}, the
$p$-ranks of the $A_j$ are bounded. Thus
$\mathcal X/p\mathcal X=\varprojlim_j(A_j/pA_j)$ is finite.
Indeed any finite linearly independent family in the limit
remains independent at some finite stage, since there are only
finitely many nonzero combinations to test. Compact Nakayama
now gives finite generation of $\mathcal X$ over $\Z_p$.

Each finite place of $F_1$ has open decomposition group in
the tower. At $p$ the local cyclotomic extension is infinite.
Away from $p$ the absolute norm of the place is an integer
greater than one, hence has infinite order in $\Z_p^\times$.
Thus the number of places in $S_j$ stabilizes. Corestriction
then preserves each local invariant, so the limit of the
right-hand terms is finite free over $\Z_p$. This proves
finiteness over $\OO$ after the change of coefficients above.

First suppose $\overline W\ne1$. The model of
Lemma~\ref{lem:models} is a square matrix in degrees one and two.
Its reduction over $k[[s]]$ has nonzero determinant by finiteness
and top-degree base change. Weierstrass preparation over
$\OO[\Delta]$ makes its determinant regular over $B$. Thus this
is a resolution of $F^o_\infty$ by modules flat over $\OO[\Delta]$.
It remains injective on the left on tensoring over $\OO[\Delta]$
with $k$, so $\operatorname{Tor}_1^{\OO[\Delta]}(F^o_\infty,k)=0$.
The assertion follows by a minimal set of generators.

Suppose now that $\overline W=1$. Write $d$ for the number of
primes $q\mid M$ with $p\mid q-1$. For the natural set $S$,
Kronecker--Weber gives residual degree-one dimension $d+1$,
one generator for the wild direction and one at each such $q$.
The model has ranks $(1,d+1,d)$. Write $z_j$ for a generator
minus one in each cyclic factor of $\Delta$ and
$t=W(\tau)-1$ for $\tau$ acting by $1+p$ on wild roots and
trivially on the finite factors. This is a parameter since
$W(\tau)=(1+p)^2/(1+s)$. The entries of $d^0$ generate
$(t,z_1,\ldots,z_d)$. Indeed modulo any proper ideal they all
vanish precisely when the residual invariant lifts to an invariant
with unit coordinate. This is equivalent to triviality of $W$
in the quotient. The same test allows additional inverted primes,
which may increase the other two ranks equally.

Let $L^\bullet$ be the model modulo $p$. Inverting $t$ kills
$H^0$ by this description and $H^2$ by finiteness. The Euler
characteristic over $k((t))$ is zero, so the localized complex is
acyclic. The boundary map from its quotient by $L^\bullet$ gives
\[
 H^1(L^\bullet)=
 \left((B/p)[1/t]/(B/p)\right)[t,z_1,\ldots,z_d]
      = k\,\nu_\Delta/t,\qquad \nu_\Delta=\sum_{\sigma\in\Delta}\sigma .
\]
The bracket means joint annihilation. A numerator killed by all
$z_j$ is in the invariant line of the regular representation.
Over $B$, $d^0(1)\nu_\Delta/t$ is integral since the $z_j$
kill $\nu_\Delta$. It is a cycle by regularity of $t$. Hence the
boundary generator lifts, and the sequence for multiplication by
$p$ gives $F^o_\infty[p]=0$. This proves the first assertion
without taking a nonflat finite character quotient.

Finally at $M=1$ and $i=2$ the residual coefficient is trivial
and the calculation with $d=0$ gives zero in degree two. At
$i=0$ use $H^2_{\{p,\infty\}}(\Z_p(2))=0$ from
$K_2(\Z)=\Z/2$ and Tate's theorem. Top-degree base change gives
vanishing for the residual coefficient, and Nakayama gives the
assertion. The two cases coincide for $p=3$.
\end{proof}

\section{Ordinary homology and tame inertia}\label{sec:geomorbit}

Write $m=Mp^r$, with $p\nmid M$. Denote by $\mathscr T_r$ the
ordinary summand of the integral compact homology before Eisenstein
reduction. The projector is the limit of the factorial powers of
$U_p$ if $r>0$, and of $T_p$ if $r=0$. It acts as the identity on
$T$, since $U_p=1$ or $T_p=1+p\langle p\rangle$ there. Use the
point model with rational cusp $0$. In covariant homology put
\[
 \mathfrak d(g)=\varepsilon(g)\langle\varepsilon_m(g)\rangle,
 \qquad \langle a\rangle=[a]^{-1}.
\]
Thus $\mathfrak d$ acts as $\delta$ on $T$. This convention is fixed
by the coefficient of degree zero in the good Frobenius polynomial
$X^2-T_vX+v\langle v\rangle$.

The projector at $r=0$ means the factor on which $T_p$ is
invertible. The ordinary submodule $\mathscr L_r$ of $\mathscr T_r$ is the
saturated submodule on which inertia at $p$ acts by $\mathfrak d$
and with unramified quotient. These conditions characterize it.
Indeed, on inertia over $\mathbf Q_p(\mu_m)$ choose an element
with cyclotomic value different from $1$. The rational subspace
is its eigenspace for that value. We denote the image of
$\mathscr L_r$ in $T$ by $H$. Taking this image allows for failure of
exactness of reduction on the left.

\begin{theorem}\label{thm:orbit}
For every odd prime $p$ and every $m=Mp^r\ge5$, $p\nmid M$, $r\ge0$,
the ordinary submodule exists. Its image $H$ is cyclic over $R$,
$G_{\mathbf Q_p}$ acts by $\delta$ on $H$ and trivially on $T/H$,
and
\[
                    R[G_{\mathbf Q}]H=T.
\]
In particular every surjective equivariant $R$-linear map from $T$
to a cyclic quotient of $R(\delta)$ is surjective on $H$.
\end{theorem}

The orbit argument in earlier forms occurs in Ohta
\cite[Part II, \S\S5--6]{GOhta20} and Vu \cite[\S4.3]{GVu}.
We give the details of the local test for the full ordinary
summand and of the field bound when $p\mid\varphi(M)$.
In particular a character of $(\mathbf Z/p)^\times$ with trivial
kernel is allowed. We refer to the Teichm\"uller subgroup of
$(\mathbf Z/p^r)^\times$ as the finite diamond group at $p$.

The proof is in Appendix~\ref{app:geom}. We record here a
consequence for lifting from an Eisenstein quotient.

\begin{corollary}
Let $\mathfrak h$ be the cuspidal Hecke algebra acting on
$\mathscr T_r$, localized at a maximal ideal containing
$I_m$. On this localization the $\mathfrak h[G_\Q]$-span
of $\mathscr L_r$ is $\mathscr T_r$.
\end{corollary}
\begin{proof}
The span maps onto the Eisenstein quotient by
Theorem~\ref{thm:orbit}, since the diamond action is in
$\mathfrak h$. Its cokernel is finitely generated over
$\mathfrak h$ and equals its product with $I_m$. Apply
Nakayama's lemma.
\end{proof}

\subsection{Inertia at the primes of the tame level}

In this subsection let $e_-$ be any element of $T^-$. Put
$\beta(g)=D(g)b_g e_-$, a cocycle with values in $P(D)$ by
Lemma~\ref{lem:sign}. Write $\mathcal E$ for $P\oplus R$
with action
\[
            g(x,a)=(x+\delta(g)\beta(g)a,\delta(g)a).
\]

\begin{lemma}\label{lem:inertia}
For every $q\mid M$ the sequence
$0\to P\to\mathcal E\to R(\delta)\to0$
remains exact on $I_q$-invariants, integrally and modulo every
$p^n$. This holds also after a Tate twist. On a component with
trivial prime-to-$p$ inertia character take $\tau$ lifting a
generator of the pro-$p$ tame inertia quotient and put
$z_q=D(\tau)-1$. On $G_q$ one has
\[
             z_q\beta(g)=(D(g)-1)\beta(\tau).
\]
On the other components $\beta|_{G_q}$ has a unique primitive.
\end{lemma}

\begin{proof}
For arithmetic Frobenius $F$ and every $\tau\in I_q$, on the
integral summand where $U_q$ is invertible we have
\[
   (\rho(F)-\mathfrak d(F)U_q^{-1})(\rho(\tau)-1)=0.
\]
Here $\rho$ first denotes the action before Eisenstein reduction.
It suffices to verify the identity in characteristic zero by
torsion-freeness. Use the old and new decomposition
\cite[\S\S6.2--6.3]{GDI}. On the block attached to a newform
$f$ of level $L$ prime to $q$, inertia is trivial. If $q\mid L$,
$U_q$ on the translates $f(bq^j z)$, $q\nmid b$, sends a
translate with $j>0$ to the preceding one and acts at $j=0$
by $a_q(f)$. Thus the invertible part is zero or has scalar
$U_q=a_q(f)\ne0$. This polynomial calculation passes to compact
homology by duality with the differentials and their conjugates.
The Galois constituents on the old space are copies of the
representation of $f$ by the degeneracy isogenies.
By the local description in \cite[Theorem 12.5.14 and the
following coinvariant formula]{GDI}, the inertia coinvariants
of the covariant representation have dimension one with
arithmetic Frobenius $a_q(f)$. On the kernel line Frobenius acts
by $\mathfrak d(F)/a_q(f)$ by the determinant. The second
factor in the displayed identity has image in this kernel.

On reduction, $U_q=1$. Apply the relation to $e_-$ and take the
positive coordinate. Since
$\rho(\tau)e_-=\delta(\tau)(e_-+\beta(\tau))$, this gives
\[
       (D(F)-1)\beta(\tau)=(D(\tau)-1)\beta(F).
\]
If the prime-to-$p$ inertia character is nontrivial, the kernel
of the projection of inertia onto its pro-$p$ tame quotient is a
normal pro-prime-to-$p$ subgroup with zero invariants in $P(D)$
and $R(\delta)$. Inflation--restriction gives the assertions in
this case.

Otherwise $\beta$ vanishes on this kernel, since the action is
trivial and a continuous homomorphism to a pro-$p$ group vanishes
there. The formula for $z_q\beta$ holds on $F$ and $\tau$ and
therefore throughout $G_q$. Put
\[
 t=D(\tau),\qquad h=p^{v_p(q-1)},\qquad
 \nu=1+t+\cdots+t^{h-1}.
\]
The order of $t$ in the full group ring on this component is
$h$, since the prime is away from $p$ and the sign quotient has
order prime to $p$. Compute $\beta(F\tau)=\beta(\tau^q F)$
on the tame quotient. This gives
\[
 (D(F)-1)\beta(\tau)-(t-1)\beta(F)
            =\frac{q-1}{h}\nu\beta(\tau).
\]
The left side is zero and the scalar on the right is a $p$-unit.
Thus $\nu\beta(\tau)=0$, also when $h=1$.
In the regular group ring the invariants of $t$ are precisely
the multiples of $\nu$ by comparison of coefficients on each
coset, equally over $\mathbf Z/p^n$. Each such invariant $a$
in the quotient lifts to $(0,a)$ fixed by inertia, by the
norm identity. The Tate character is unramified at $q$.
\end{proof}

\section{Surjectivity with an arbitrary ordinary generator}\label{sec:onto}
Use the natural set of places $S$ at level $m$. All constructions
in this section precede the choice of a period. In particular, no
description of the congruence ideal enters the surjectivity argument.

\subsection{An extension with a specified section}
Choose a generator $t$ of $H$ over $R$, component by component,
and write $t=h+e$ in signs $(+,-)$. Put
\[
 \beta_t(g)=D(g)\operatorname{pr}_+(ge)=D(g)b_g e .
\]
The block identities of Lemma~\ref{lem:sign} imply
$\beta_t(gg')=\beta_t(g)+D(g)\beta_t(g')$ and $\beta_t(c)=0$.
The ordinary action in Theorem~\ref{thm:orbit} gives
\begin{equation}\label{eq:local}
          \beta_t(g)=(1-D(g))h\qquad(g\in G_p).
\end{equation}
Let $\mathcal E_t=P\oplus R$ with action and local section
\[
 g(x,a)=(x+\delta(g)\beta_t(g)a,\delta(g)a),\qquad
 s_p(a)=(ah,a).
\]
Then $\mathcal E_t$ is an extension of $R(\delta)$ by the trivial
Galois module $P$. Write $r_p(x,a)=x-ah$ for the local retraction.

\begin{definition}\label{def:Ut}
After twisting by $(1)$ and applying $j_*$, Lemma~\ref{lem:inertia}
gives an exact sequence on $X$ with end terms $P(1),j_*E_m$.
Form the fibre
\[
 \mathcal C_t=\operatorname{fib}\bigl(
 R\Gamma(X,j_*\mathcal E_t(1))
       \xrightarrow{r_p\res_p}R\Gamma(\Q_p,P(1))\bigr).
\]
The first arrow of the exact sequence induces a triangle
\[
 R\Gamma_c(X,P(1))\longrightarrow\mathcal C_t
  \longrightarrow R\Gamma(X,j_*E_m)
  \longrightarrow R\Gamma_c(X,P(1))[1] .
\]
Define $U_t:Y_m\to P$ by the connecting homomorphism from
degree two and the trace $H^3_c(X,P(1))\simeq P$.
\end{definition}

The definition works for any $t\in H$. Multiplication by $a\in R$
on the kernel and the identity on the quotient map the extension
with section for $t$ to that for $at$. Hence $U_{at}=aU_t$.

\begin{theorem}\label{thm:onto}
For $m=Mp^r\ge5$, $r\ge0$, and each generator $t$ of $H$ the map $U_t$ is surjective.
\end{theorem}
\begin{proof}
Work on one local factor of $R$. Write it as $\OO[\Pi]$ with
$\Pi$ the full finite $p$-group and $\OO$ unramified with residue
field $k$. We retain $\Pi$ in the source. If the image is proper,
there is by Nakayama a nonzero $R$-linear $\lambda:P\to k$
annihilating it. We give two tests for this functional.

\smallskip
\noindent\emph{The global test.}
Set $E_k=E_m\otimes_{\OO}k$ on the chosen factor. Let
$\overline D$ be the character over the residue field of $R$.
The pushout class on $V_S$ is the image of $\lambda\beta_t$ under
\[
 k(\overline D)\lhook\joinrel\longrightarrow
 \Hom_k(E_k,k(1)),\qquad
 b\longmapsto \bigl(x\mapsto b\,\operatorname{aug}_\Pi(x)\bigr)
\]
with the indicated twists. Since $c$ acts by $-1$ on the
right, the cokernel has no invariants and the map is injective
on $H^1_S$.

Precompose $\lambda U_t$ by
$H^2_c(V_S,E_m)\to H^2(X,j_*E_m)$.
The resulting functional is cup with this pushout class followed
by trace. To see the comparison, use the compact triangle for the
sequence on $V_S$ and map it to the triangle of
Definition~\ref{def:Ut}. At omitted tame places use extension by
zero followed by $j_!\to j_*$. At $p$ apply $r_p$ to the local
nullhomotopy of the compact cochain. On the kernel this is
extension by zero, preserving the trace, and on the quotient it
forgets the local nullhomotopies. The compact boundary formula
\cite[Proposition~2.3.3]{WRec} gives the asserted pairing.
The choice of a local splitting does not enter this test.

The reduction onto $H^2_c(V_S,E_k)$ is surjective. Indeed
$H^3_c(V_S,E_m)$ vanishes by duality at every finite precision,
since the dual has $c=-1$. The pairing of this reduced group
with $H^1_S(\Hom_k(E_k,k(1)))$ is perfect by Poitou--Tate.
Consequently $\lambda\beta_t$ is a coboundary. Its value at $c$
is zero, so it vanishes as a cocycle.

\smallskip
\noindent\emph{The local test.}
The extension pushed out to $k$ now splits globally by the section
with first coordinate zero. This splitting extends under $j_*$.
The only contribution to the connecting map is the difference
from the given splitting at $p$. By \eqref{eq:local}, $\lambda h$
defines an invariant local functional on $E_k$ with values in
$k(1)$. More precisely the functional is
$(\lambda h)\operatorname{aug}_\Pi$. The cone formula pairs it
with the restriction of the input to $H^2(\Q_p,E_k)$.

If $\lambda h\ne0$, local duality gives a local degree-two
class with nonzero pairing. Lift it to integral coefficients
by Lemma~\ref{lem:models}. Specify zero at every tame place.
The surjectivity onto the sum including $p$ in the proof of
Lemma~\ref{lem:arith} realizes these prescriptions by a global
class. It belongs to $Y_m$ by \eqref{eq:arith}. This contradicts
$\lambda U_t=0$, proving $\lambda h=0$.

Finally $\operatorname{pr}_+(gt)=h+\delta(g)\beta_t(g)$ for each
$g$. These elements span $P$ by Theorem~\ref{thm:orbit}. Both
tests together say that $\lambda$ vanishes on all of them.
\end{proof}

\section{Open periods and their integral quotient}\label{sec:openperiod}

\subsection{The rational period}

Fix $m=Mp^r\ge5$, $(M,p)=1$, and write $R=R_m$ and $R_{\mathbf Q}=R[1/p]$.
With coefficients in $\mathbf Z_p$ put
\[
 N_m=H_1(Y_1(m)),\qquad
 B_m=\ker\bigl(N_m\longrightarrow H_1(X_1(m))\bigr).
\]
Thus $B_m$ is generated by small positively oriented cusp loops.
Let $w_m$ be the Fricke map $z\mapsto-1/(mz)$. Let $G_a$ be the
rational Kummer class of the Siegel unit $g_{0,a/m}$, and set $G=G_1$.
In linear combinations of these classes write $[a]G=G_a$.
Use evaluation on Betti cycles with the convention
$\langle g,x\rangle=(2\pi i)^{-1}\int_x d\log g$.
Set
\begin{align*}
 d_m(x)&=\sum_{a\in(\mathbf Z/m)^\times}[a]^{-1}
             \langle G_a,(w_m)_*x\rangle,\\
 C_m&=d_m(B_m)\subset R_{\mathbf Q},\qquad L_m=C_m\cap R .
\end{align*}
The sum is over all units, including both signs. For a chosen system
of roots of unity the Tate twist on a value of $d_m$ is implicit.
Put $B_2(X)=X^2-X+1/6$ and
\[
 \xi_m^\sharp=-\frac m2\sum_{a\in(\mathbf Z/m)^\times}
                     [a]^{-1}B_2(\{a/m\}).
\]

\begin{lemma}\label{lem:ratperiod}
The map $d_m$ is $R$-linear with Galois character $\delta$.
It has the Eisenstein eigenvalues on open homology. In our group
coordinate it is the period $-2\int E$ of
\cite[pp.~11--12]{Survey}, and the value at the loop about infinity is
$-\xi_m^\sharp$.
\end{lemma}

\begin{proof}
Write $\langle a\rangle$ for the geometric diamond on points. Fricke
inverts diamonds. Applying $[a]$ to the input therefore replaces $G_t$
by $G_{at}$ in the sum. This gives the asserted linearity. The relation
$w_m\sigma=\langle\varepsilon_m(\sigma)^{-1}\rangle\sigma w_m$
on points follows by transporting the chosen value of the Weil
pairing in the definition of the dual level structure. Each $G_t$
is defined over $\mathbf Q$ on the point model. Evaluation contributes
$\varepsilon(\sigma)$ and reindexing contributes
$[\varepsilon_m(\sigma)]^{-1}$.

By \cite[Proposition~1.3(3), \S\S1.4 and 1.9]{WKato}, the order of
$g_{0,a/m}(w_m z)$ in $Q=\exp(2\pi iz)$ is $m B_2(\{a/m\})/2$.
The two progressions in its product give the coefficient
$-\sum_{k\mid n,\ k\equiv\pm a\bmod m} k$ of $Q^n$ in its
logarithmic derivative $Q\,d\log(g)/dQ$, for $n>0$. Thus for
\[
 E(z)=\frac12\xi_m^\sharp+
       \sum_{n\ge1}\bigg(\sum_{k\mid n,\ (k,m)=1}k[k]^{-1}\bigg)Q^n
\]
termwise comparison gives $d_m=-2\int E(z)\,dz$.
For $l\nmid m$ the eigenvalue is $1+l[l]^{-1}$ by the weight two
coefficient recursion with diamond $[l]^{-1}$. For $l\mid m$ the
inner sum is unchanged on replacing $n$ by $ln$, giving eigenvalue
one. The same identities hold on the constant term. Duality of
correspondences with integration gives the assertions on homology.
\end{proof}

\subsection{The integral lattice}

For an $R$-submodule $A\subset R_{\mathbf Q}$ put
$A^*=\{\lambda\in R_{\mathbf Q}:\lambda A\subset R\}$.
For a full lattice this is the ordinary dual under the coefficient
of the identity in a product, since $A$ is stable under translation.
In particular $R^*=R$ and $A^{**}=A$.

\begin{lemma}\label{lem:perdenom}
Let $\mathfrak b_m$ be the ideal generated by
$u_b=b^2-[b]$ for positive integers $b$ prime to $6mp$. Then
\[
 (R+C_m)^*=\{\lambda\in R:\lambda\xi_m^\sharp\in R\}
   =\mathfrak b_m,\qquad R\subset d_m(N_m)\subset R+C_m .
\]
For $r>0$ the denominator ideal $\mathfrak b_m$ is the kernel of
$[a]\mapsto a^2$ with values in $\mathbf Z/p^r$.
For $r=0$ it is $R$ if $p\ge5$ and the kernel of augmentation
modulo $3$ if $p=3$.
\end{lemma}

\begin{proof}
First take $r>0$. Write $\lambda=\sum_a\lambda_a[a]\in R$ using one
representative of each pair. The coefficient of the identity in
$\lambda\xi_m^\sharp$ differs from $-\sum_a\lambda_a a^2/m$ by
an element of $\mathbf Z_p$, since $m/6\in\mathbf Z_p$ even at $3$.
The kernel of the resulting congruence is $\mathfrak b_m$.
Indeed by the Chinese remainder theorem every basis element becomes
a scalar modulo this ideal, and taking $b\equiv1\pmod m$ with
$v_p(b-1)=r$ gives $p^r\in\mathfrak b_m$. All generators satisfy the
congruence. For $p=3$ and $3\nmid m$ the only denominator comes from
$-m/6$, independently of the basis element. Use $b\equiv1\pmod m$
with $v_3(b^2-1)=1$ to get the augmentation kernel modulo $3$.
If $p\ge5$ and $p\nmid m$, take $b\equiv1\pmod m$
with $b^2\not\equiv1\pmod p$.

It follows from the loop at infinity that $(R+C_m)^*$ is contained
in the displayed denominator ideal. Conversely $u_bG$ is the
integral Kummer class of $ {}_bg_{0,1/m}$ by \cite[\S1.4]{WKato}.
Thus $\mathfrak b_m d_m(N_m)\subset R$. This proves the equalities
and gives $d_m(N_m)\subset R+C_m$ by duality.

We prove $R\subset d_m(N_m)$ by a primitivity test. If
$\lambda\in d_m(N_m)^*$, then $\lambda G$ is integral by
Betti--\'etale comparison. Indeed the identity coefficient of
$\lambda d_m(x)$ is twice the pairing of $\lambda G$ with $(w_m)_*x$,
and $w_m$ is an automorphism. Test this class on
$(\operatorname{Tate}(z^m),z)$ over
\[
 A_z=\bigcup_{B/\mathbf Q_p\ {\rm finite}}
                    \mathcal O_B[[z]][1/(pz)]
\]
with $B$ inside $\overline{\mathbf Q}_p$. Here $z$ represents a point
of exact order $m$ in the Tate uniformization. Each ring in the union
is a localization of a factorial regular local ring and has trivial
Picard group. The same holds for $A_z$ by finite presentation. By
Kummer theory at precision $p^n$ a pulled-back integral class is
represented by a unit modulo $p^n$-th powers. Such a unit is a product
of a constant, a power of $z$ and a power series unit over some
$\mathcal O_B$, by unique factorization before localization. The
coefficient of $z$ in $zu'(z)/u(z)$ is therefore integral and well
defined modulo $p^n$. This gives an integral test with values in
$\mathcal O_{\mathbf C_p}$ on taking the limit, extended linearly
after inverting $p$.

On $G_a$, $0<a<m$, the result is $-1$ if $a=1,m-1$ and zero
otherwise. Indeed the first exponents in the two products are $a$
and $m-a$, and the initial monomial gives a constant logarithmic
derivative. One may evaluate an integral stabilization first and
divide rationally. Testing every diamond translate of $\lambda G$
now shows $\lambda\in R$. Thus $d_m(N_m)^*\subset R$. In particular
$d_m(N_m)$ has full rational span, since otherwise its dual would
contain a nonzero rational line. Dualizing proves the claim.
\end{proof}

\begin{lemma}\label{lem:period}
There is a surjective $R[G_{\mathbf Q}]$-map
\[
                 f=f_m:T\longrightarrow (R/L_m)(\delta)
\]
given by integration on lifts of integral period. Its normalization
is that of \cite[(5)--(6)]{Survey}. For an arbitrary open lift
$x^\circ$ of a compact cycle $x$ one has
$u_b f(x)=u_b d_m(x^\circ)\bmod L_m$.
For $\rho:R_{mq}\to R_m$ the projection at a prime $q$ and
$\mathscr D_q$ as in Lemma~\ref{lem:level}, one has
$\rho L_{mq}\subset L_m$ and $f_m\mathscr D_q=\rho f_{mq}$.
The map $\mathscr D_q$ preserves the ordinary images.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:perdenom} allows an open lift with integral period
by subtracting a combination of loops. The difference between two
such values lies in $L_m$. The same lemma gives surjectivity and the
formula on arbitrary lifts, since $u_b C_m\subset L_m$.
Lemma~\ref{lem:ratperiod} gives equivariance and factorization.

For the comparison with (5) of \cite{Survey}, denote its open
cohomology lattice by $\widetilde T$ and the inverse image of
the Eisenstein kernel in the boundary lattice by $A$. The latter
is saturated in $\widetilde T$, being the kernel of the composite
residue and Eisenstein operators with values in a torsion-free
lattice. The additional rational generator is $t(\kappa)=-G$, as
seen by its residues and the absence of rational compact Eisenstein
classes. In fact the logarithmic differential above gives the same
residues after the Fricke permutation of the cusps, and a good
Frobenius at $l\equiv1\bmod m$ excludes an Eisenstein eigenvector
on compact cohomology by the Weil bound.
A functional on $A+Rt(\kappa)$ restricts to one on $A$, which extends
integrally to $\widetilde T$. For this extension one takes the
identity coefficient, uses saturation over $\mathbf Z_p$, and
recovers the group-ring functional using $R^*=R$. The twisted
pairing realizes it by an open cycle. Rational linearity then fixes
its value on $t(\kappa)\in A[1/p]$. Conversely an open cycle
restricts to an integral functional on the enlarged lattice precisely
when its additional value is integral. In the order of pairing of
(6) this value is $d_m(x^\circ)$ by Lemma~\ref{lem:ratperiod}.
The cycles representing the boundary dual are exactly the integral
period lifts of zero in compact homology, so their image is $L_m$.
This identifies both the ideal and the numerical functional without
a presentation of the full Hecke quotient.

The identity $d_m\mathscr D_q=\rho d_{mq}$ follows on open cycles
by comparing the differentials. For $q\nmid m$ projection deletes
the divisors divisible by $q$ from the Fourier expansion, giving
$\mathscr E_m(z)-q[q]^{-1}\mathscr E_m(qz)$ for the form $\mathscr E_m=E$ of Lemma~\ref{lem:ratperiod}. For $q\mid m$ every lift occurs.
The assertion on constant terms follows from
$\sum_{j=0}^{q-1}B_2((x+j)/q)=q^{-1}B_2(x)$.
Loops map to combinations of loops with local degrees. Hence
$\rho C_{mq}\subset C_m$, and integral lifts map to integral lifts.

On the ordinary lattices the subgroup of inertia fixing both finite cyclotomic levels acts
by $\varepsilon$ on the submodule and trivially on the torsion-free
quotient. This distinguishes the submodule integrally, since this
subgroup contains an element on which $\varepsilon\ne1$.
Projecting to the lower ordinary localization therefore preserves
the submodule. For $q=p$ new, the relation in Lemma~\ref{lem:level} ensures that
only the ordinary upper factor contributes after Eisenstein reduction.
\end{proof}

\subsection{Wild lifting and annihilation}

\begin{lemma}\label{lem:looplift}
At fixed $M$ the projections from the inverse limits of the
ideals $L_{Mp^s}$ and the arithmetic groups $Y_{Mp^s}$ onto
$L_m$ and $Y_m$ are surjective. For the groups the transitions
are norms.
\end{lemma}

\begin{proof}
For $a\mid m$ let $\nu_a^m$ denote additive transfer, sending a
basis element to the sum of its lifts modulo sign. With the same
Bernoulli formula for all $a$, including $1,2$, we have
\[
               C_m=\sum_{a\mid m} R_m\nu_a^m(\xi_a^\sharp).
\]
Indeed at a cusp after Fricke let $j$ be the exponent of the marked
point in the Tate parameter with denominator $m$. Its width equals
$a=m/(m,j)$. The stabilizer condition for width $w$ is $m\mid wj$,
and a negative stabilizing sign would force $m\mid4$ by taking
traces. The order of the $d$-th unit is
$aB_2(\{jd/m\})/2$. Grouping by $d\bmod a$ gives the indicated
transfer up to sign, a translate and a factor of two for $a=1,2$.
Every $j=m/a$ occurs by choosing a primitive column. Conversely,
translates of the periods are periods since $d_m$ is linear.

For $r>0$ and $D'\mid M$ put
$g_{D',r}=\nu_{D'p^r}^m(\xi_{D'p^r}^\sharp)$.
These elements alone generate $C_m$. Indeed the projection from
$D'p^r$ to $D'p^j$, $0\le j<r$, sends the upper Bernoulli element
to the lower one multiplied by $1$ if $j>0$, and by the unit
$1-p[p]^{-1}$ if $j=0$. Transfer of a projection is multiplication
by the kernel norm. Lifting coefficients and using transitivity of
transfer gives the claim.
The coefficient of $[t]$ in $g_{D',r}$ is $-a^2/(D'p^r)$ modulo
$\mathbf Z_p$ with $a$ a lift of $t^{-1}$. In particular
\[
 L_m=\sum_{D'\mid M} R_m\bigl(g_{D',r}-(M/D')\xi_m^\sharp\bigr)
                  +\mathfrak b_m\xi_m^\sharp .
\]
Indeed the displayed differences are integral, and subtracting
their multiples leaves a multiple of $\xi_m^\sharp$ to which
Lemma~\ref{lem:perdenom} applies. Each generator lifts to every
higher level by the same formula. In the tame transfer the kernel
is independent of $r>0$ since its sign is fixed by requiring its
elements to reduce to $1$ modulo $p^r$.

For $r=0$ projection $\rho:R_{Mp}\to R_M$ sends $C_{Mp}$ onto
$C_M$. The image of $g_{D',1}$ is the transfer of
$(1-p[p]^{-1})\xi_{D'}^\sharp$, up to a factor of two for
$D'=1,2$ by counting lifts modulo sign. For $p\ge5$, project any
lift to the trivial finite $p$-diamond component. Its period is
integral by Lemma~\ref{lem:perdenom}, since the character $a^2$
modulo $p$ is nontrivial. For $p=3$ the map on the fractional
groups $(C+R)/R$ is surjective between groups of order three
by the denominator computation. Thus every lift of an integral
period is integral.

For the arithmetic assertion use the sequences
\eqref{eq:arith}. They remain exact in the inverse limit since
all groups are compact. Indeed for a compatible element on the right,
the closed conditions on a tuple of lifts given by any finite list
of transition maps can be imposed by lifting at one upper level. For $r>0$ the last
two terms specialize exactly to the indicated terms at level $m$ by
right exactness of degree two for the fixed set of places. Tensoring
the limit sequence with $R_m$ therefore gives surjectivity onto the
kernel at level $m$. No left exactness under specialization is
required. For $r=0$ the norm following restriction is multiplication
by $p-1$, a unit.
\end{proof}

Write $Y_{M,\infty}=\varprojlim_{a\ge1}Y_{Mp^a}$ with the
norm maps. We use $1+s=[1+p]$ for the wild variable and
$\OO$ for the integers of a coefficient field containing
the character values. In the next lemma the subscript $\theta$
means projection for the fixed finite group after inverting $p$.

\begin{lemma}\label{lem:minus}
Let $\theta=\eta\omega^i$ be even, with $\eta$ primitive of
conductor $M$ prime to $p$, allowing $M=1$. Exclude the case
$\theta=\omega^2$. Over $\OO[[s]][1/p]$ the characteristic
ideal of $Y_{M,\infty,\theta}$ is generated by the projection
of the system $(\xi_{Mp^a}^\sharp)_{a\ge1}$.
\end{lemma}
\begin{proof}
Take a coefficient field containing the character values. The
fixed finite group is split only after inverting $p$. Put
$\chi=\theta\omega^{-1}$, which is odd, and write $X_\chi$
for the corresponding part of the inverse limit of the $p$-class
groups of $F_a=\Q(\mu_{Mp^a})$. Untwisting the coefficient of
Lemma~\ref{lem:arith} as in Lemma~\ref{lem:structure} removes a
Tate twist. At tame primes dividing $M$ the residue and divisor
terms disappear by primitivity. At $p$, let $V_\chi$ denote
the inverse limit of the modules of $p$-divisors on this component
and $X'_\chi$ the class module modulo the primes above $p$.
The two exact sequences after rational projection are
\[
 \begin{split}
 0&\longrightarrow V_\chi\longrightarrow X_\chi
                  \longrightarrow X'_\chi\longrightarrow0,\\
 0&\longrightarrow X'_\chi\longrightarrow
       Y_{M,\infty,\theta}(-1)\longrightarrow V_\chi
                  \longrightarrow0 .
 \end{split}
\]
In the second sequence untwisting includes the change of wild
variable. This sequence follows from the Kummer sequence and the
sum of local invariants. The sum has trivial action and $\chi$
is odd. Norm on divisors and corestriction on local invariants
are both summation once the tower is totally ramified at $p$.

For injectivity in the first sequence, fix $a\ge1$ and let
$b>a$. Every divisor over $p$ at level $b$ is invariant under
$G=\Gal(F_b/F_a)$. An invariant principal divisor in the
$p$-completed minus part comes from an element at level $a$.
Indeed the obstruction belongs to
$H^1(G,(\OO_{F_b}^{\times}\otimes\Z_p)^-)$, and the module of
minus units is $\mu_{p^b}$ by the CM unit theorem. This
cohomology group is zero. In additive coordinates the kernel
of the cyclic norm is $p^a(\Z/p^b)$, which is also the image
of a generator minus one. Thus the coefficients of any such
principal divisor are divisible by $p^{b-a}$. Its norm to level
$a$ has the same coefficients. Letting $b$ increase proves the
claim, first integrally in the minus part. Exactness elsewhere
follows by compactness before projection. It follows that the
required characteristic ideal equals that of $X_\chi(1)$.

Use the main conjecture of Mazur and Wiles
\cite[Ch.~I, in particular \S9]{MW} in the odd character
form of \cite[\S1 and Theorem~3.2]{MGreither}.
Here the base field $\Q(\mu_M)$ is unramified at $p$, and the
even character of the $p$-adic $L$-function is
$\omega\chi^{-1}=\omega^2\theta^{-1}\ne1$.
The twist replaces the group generator by $(1+s)/(1+p)$.
To check the convention, at a finite character $\psi$ of the
wild group the resulting series takes the value
\[
 L_p(-1,\omega^2\theta^{-1}\psi^{-1})
    =-\frac{Mp^a}{2}
        \sum_{d\in(\Z/Mp^a)^\times}
          (\theta\psi)^{-1}(d) B_2(\{d/(Mp^a)\})
\]
for $a$ sufficiently large. This is the interpolation formula
with the $p$-Euler factor removed. There are no omitted primes
of the tame conductor. It is exactly the evaluation of
$\xi_{Mp^a}^\sharp$ in our action. The distribution has bounded
denominators on the chosen component by
Lemma~\ref{lem:perdenom}, using $[d]-1$ for a tame unit with
$\eta(d)\ne1$ if $M>1$. Equality on all finite characters
determines the series by Weierstrass preparation. This also
explains the inversion in comparing with
\cite[Theorem~3 and Remark~4]{Survey}.
\end{proof}

\begin{theorem}\label{thm:ann}
For every $m$ in the stated range, $L_mY_m=0$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:looplift} it suffices to prove that any
$\lambda=(\lambda_s)\in\varprojlim_s L_{Mp^s}$ kills
$Y_{M,\infty}$. This module is
$p$-torsion-free by its inclusion in $F^o_{M,\infty}$ and
Lemma~\ref{lem:structure}. Thus we may invert $p$ and split the
finite tame and Teichm\"uller characters, keeping the full wild
power series variable. If the tame character $\eta$ has conductor
$M'\mid M$, one may pass to level $M'p^\infty$. Indeed restriction
and norm have composites equal to degree and group norm, as seen
after inverting the omitted primes and using injectivity of
localization on $K_2$ of the integers. The degree is bounded in the
wild tower. Tame restriction commutes with wild norm by disjointness
over the common cyclotomic subfield. Lemma~\ref{lem:period}
projects the period ideals into the lower ideals.

Now take $M=M'$. Each transfer from $D'p^s$ with $D'<M$ vanishes
on the $\eta$-component since $\eta$ is nontrivial on the transfer
kernel. Consequently
$\lambda_{s,\eta}=\xi_{Mp^s,\eta}^\sharp v_s$, with $v_s$
in the group ring over the coefficient integers, by the description
of $C_m$ in Lemma~\ref{lem:looplift}. If $\eta\ne1$, the Bernoulli
distribution has a bounded denominator on this component. Indeed
choose a tame unit $d$ acting trivially at $p$ with $\eta(d)\ne1$.
Then $[d]-1$ belongs to the denominator ideal at each level and
specializes to the same nonzero scalar. At $M=1$ the distribution
is integral on finite exponents $i\ne2\bmod(p-1)$ by
Lemma~\ref{lem:perdenom}, and at $i=2$ the pure target is zero by
Lemma~\ref{lem:structure}. In the remaining cases lift $v_s$ into
the integral power series ring and take a convergent subsequence by
compactness. Each fixed finite projection then shows that $\lambda$
is divisible by the compatible Bernoulli series after inverting $p$.

By Lemma~\ref{lem:minus} the Bernoulli series generates the
characteristic ideal on this component after inversion of $p$.
In the one-dimensional regular ring $\mathcal O[[s]][1/p]$, a characteristic generator annihilates a torsion module.
Indeed over each local discrete valuation ring the valuation is the
sum of the elementary divisor exponents, hence at least their maximum.
Thus $\lambda$ annihilates every component, including repeated
primary factors. Integral torsion-freeness and the two surjections
conclude the proof.
\end{proof}

\section{Normalization and change of level}\label{sec:norm}
Fix $m=Mp^r\geq5$ with $r\geq0$ and $p\nmid M$. We use the open period $d_m$,
its ideal $L_m$ of integral loop values and the induced map $f$
of Lemma~\ref{lem:period}.

\begin{proposition}\label{prop:norm}
One has $L_m P=0$. In $\bar T=T/L_mT$ the ordinary image
$\bar H$ maps isomorphically under $f$ onto $(R/L_m)(\delta)$.
The normalized connecting map
$\Upsilon_m:Y_m\longrightarrow P_m$ defined below is surjective.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:ann}, $L_m Y_m=0$.
Theorem~\ref{thm:onto} then gives $L_m P=0$, so $\bar T^+=P$.
Since $f$ is equivariant and surjective, Theorem~\ref{thm:orbit}
gives $f(H)=R/L_m$. The cyclic $R/L_m$-module $\bar H$ therefore
surjects onto $R/L_m$, which makes this restriction an isomorphism.

Let $t$ be the unique element of $\bar H$ with $f(t)=1$ and
write $t=h+e$ in signs $(+,-)$. On each local factor where
$L_m\ne R$ multiply an ordinary generator by a unit lifting
the inverse of its period. This gives a generator $\hat t$ of
$H$ lifting $t$. On the other factors choose any generator, since
there $Y_m=P=0$. Define
\[
                     \Upsilon_m=U_{\hat t}
\]
using Definition~\ref{def:Ut}. Its global and local coordinates are
\[
       \beta(g)=D(g)\operatorname{pr}_+(ge),\qquad h.
\]
Indeed the two projections to $P$ in these formulas are unchanged by
passage to $\bar T$, since $L_mP=0$. This proves independence of
$\hat t$ and Theorem~\ref{thm:onto} gives surjectivity.
\end{proof}

\begin{lemma}[Comparison of the maps]
In the coefficient convention of \S\ref{sec:conv}, the map
$\varpi_m$ of Lemma~\ref{lem:abs} and the preceding map $\Upsilon_m$
agree with the maps of \cite[pp.~3, 11--14]{Survey}.
\end{lemma}
\begin{proof}
Our $[d]$ is $[d]^{-1}$ in \cite{Survey}. The geodesic from
$B/v$ to $A/u$, followed by Fricke, gives in both conventions
the ordered symbol $\{1-\zeta_m^u,1-\zeta_m^v\}^+$.
Passing from coinvariants to invariants takes a class represented
by $x$ to $(1+c)x/2$.

For the reverse map the period in \cite[pp.~11--12]{Survey} is
$-2\int E(z)\,dz$. Lemmas~\ref{lem:ratperiod} and
\ref{lem:period} identify this very functional, including its
integral domain. In particular the coefficient at the first
power of the Fourier parameter in the sum of logarithmic
derivatives is $-2$ from the two indices $1,-1$. The map
in \cite[Remark~9]{Survey} is twice the reverse map in
\cite{JEMS}. We use the survey normalization throughout.

Let $C_-=\sum_g c_g P\subset\bar T^-$. This span is contained
in $\ker f$ and is Galois-stable, since every $b_g$ kills it
by Lemma~\ref{lem:sign}. In $\bar T/C_-$ one has the extension
\[
 0\longrightarrow P\longrightarrow (P+C_-+Rt)/C_-
       \xrightarrow{f} (R/L_m)(\delta)\longrightarrow0 .
\]
Indeed $f(e)=1$, $L_m e=0$, and $ge=\delta(g)(e+\beta(g))$.
The section defined by $t$ is $G_p$-equivariant. On pulling back
along $R(\delta)\to (R/L_m)(\delta)$ the explicit isomorphism from
$\mathcal E_{\hat t}$ is
\[
                 (x,a)\longmapsto(x+ae\bmod C_-,a).
\]
It takes the chosen local section to $(at\bmod C_-,a)$.
Thus using the section $t$ to form a global cocycle gives
\[
 D(g)gt-t=\beta(g)+(D(g)-1)h\qquad\bmod C_- .
\]
Changing from $t$ to $e$ subtracts the compact coboundary
$(dh,-h)$ at $p$. This gives the normalized representative
$(\beta,h)$ and the retraction $(x,a)\mapsto x-ah$.

These are the subquotient and pullback of \cite[(7)--(8)]{Survey}.
More explicitly the action of the cuspidal Hecke algebra on the
surjective period image induces a quotient from its Eisenstein
quotient to $R/L_m$. The map $T\to\bar T$ sends the span of the
lower entries onto $C_-$, is the identity on $P$ and takes the
ordinary element of period one to $t$ by uniqueness.
After the two pullbacks to $R(\delta)$ we therefore have a
morphism of extensions inducing the identity on both ends and
respecting the local sections. The connecting arrows agree.
For their source one must use corestriction to the real field
as in Lemma~\ref{lem:arith}. On restricting back this gives
$1+c$, hence twice the plus class. The target trace sends the
positive inclusion of local classes to the sum of invariants
as in Lemma~\ref{lem:trace}. These are precisely the two outer
arrows of Step~3 of \cite{Survey}. For the left cup product
and the sign of the identification of the quotient, see
\cite[Lemma~3.11 and Remark~3.12]{JEMS}. Interchanging the
order of the two cochain coordinates in the proof of
\cite[Lemma~3.15]{JEMS} gives the differential of
\S\ref{sec:ar} and the same positive local inclusion.
\end{proof}

\begin{lemma}\label{lem:kernel}
Let $K=\ker f\cap\bar T^-$ and $C_p=(D(g)-1:g\in G_p)\subset R$.
Then $C_p K=0$. The statement remains true with the kernel
computed after reduction modulo $p^a$.
\end{lemma}
\begin{proof}
For $x\in K$ and $g\in G_p$, $(g-1)x$ is in the ordinary image
by Theorem~\ref{thm:orbit} and in $\ker f$ by equivariance.
Thus $(g-1)x=0$. Taking the negative part gives the assertion.
The section defined by $e$ splits $f$ on the negative part
over $R/L_m$, hence also identifies the kernel after reduction.
\end{proof}

\begin{definition}\label{def:errors}
View $\varpi$ as taking values in $F^o_m$ via \eqref{eq:arith}. Define
the differences of the global and the local coordinates by
\[
 u_m(g)=\varpi_m\beta_m(g)-b_{\ar,m}(g),\qquad
 v_m=\varpi_m h_m-h_{\ar,m}.
\]
Here $g\in G_{\Q}$ and $b_{\ar,m},h_{\ar,m}$ are the coordinates
of Proposition~\ref{prop:pair}. On $G_p$,
$u_m(g)=(1-D(g))v_m$. This relation alone need not determine $v_m$.
\end{definition}

\begin{proposition}\label{prop:transport}
Under projection of coefficients from $mq$ to $m$ both $u_{mq}(g)$
and $v_{mq}$ go to the respective classes at $m$ with the old
places and $q$ inverted. The assertion holds also for the drop
from $Mp$ to $M$ when $M\geq5$.
\end{proposition}
\begin{proof}
By Lemmas~\ref{lem:level} and \ref{lem:period}, $\mathscr D_q$
induces a map of the period quotients, preserves ordinary images
and takes the generator to the normalized generator, by uniqueness.
It commutes with signs and Galois. Thus it takes both $\beta_{mq}(g)$
and $h_{mq}$ to the corresponding lower elements. Applying $\varpi$
commutes with corestriction. Via Shapiro this is coefficient
projection at the common open set, as in Lemma~\ref{lem:arith}.
The universal pair has the same transition by Lemma~\ref{lem:enlarge}.
When $q=p$ the open set does not change. When a prime disappears
from the tame level, the comparison is in the larger group with
that prime still inverted, without a claim that the smaller group
surjects onto it.
\end{proof}

\section{Winding classes and the two coordinate differences}
\label{sec:winding}

\subsection{The cyclotomic cocycle}

For $m=Mp^r$, $r>0$, write $S$ for the primes dividing $mp$ and
infinity. Use the full inverse Shapiro image of the Kummer class
of $1-\zeta_m$ in degree one, followed by projection to $R$.
It has coefficients $R(\delta)$. Denote by
$a:G_{\mathbf Q,S}\to R(\delta)$ its representative with $a(c)=0$.
This representative is unique since $\delta(c)=-1$. These cocycles
are compatible in the wild tower by the cyclotomic norm relation.
Put $\mathfrak a_{\rm cyc}=(a(g):g\in G_{\mathbf Q,S})$, using the same
notation for the ideal of values of the limit cocycle.

\begin{lemma}\label{lem:raw}
At precision $p^r$, on the subgroup fixing $\mu_m$ one has
\[
 a(g)=\sum_{t\in(\mathbf Z/m)^\times}
              [t]^{-1}\kappa(1-\zeta_m^t)(g),
\]
where $\kappa$ is the Kummer cocycle with values in $\mu_{p^r}$.
For a rational number $x$ with all its prime factors inverted,
the image under the same inverse Shapiro convention in degree two
of the plus projection of $\{1-\zeta_m,x\}$ is $a\cup(x)$.
\end{lemma}
\begin{proof}
As in Remark~\ref{rem:raw}, in the full group ring the action on the group variable is
multiplication by $[\varepsilon_m(g)]^{-1}$. Hence the coefficient
of $[t]$ upon restriction is the transport by $\sigma_{t^{-1}}$ of
the identity coefficient, including the action on the Tate twist.
This follows by conjugating the restricted class by a lift of
$\sigma_{t^{-1}}$ and comparing coefficients. It holds pointwise
on this subgroup modulo $p^r$ since coboundaries restrict to zero.
Passing to the quotient by sign adds the two coefficients in each
pair. Equivalently one takes corestriction to the real field,
which upon restriction gives $1+c$ on the arithmetic classes.
The cup formula follows by the projection formula because $(x)$
is defined over $\mathbf Q$. This calculation uses the sum over
both signs, just as in Lemma~\ref{lem:ratperiod}.
\end{proof}

\subsection{The relative cycle}

At each level take a character $\vartheta$ of the prime-to-$p$
subgroup $H'$ of $(\mathbf Z/m)^\times$, with $\vartheta(-1)=1$.
Extend scalars to contain its values and apply its idempotent
$e_\vartheta$, retaining the full $p$-group. In this section all
coefficient modules and group elements are understood on this
component. Let $d\in(\mathbf Z/m)^\times$, take a positive integer
$b$ prime to $6mp$ representing $d$ and set
\[
              z_*=[d]-1,\qquad u=u_b=b^2-[b].
\]
Use one of the following hypotheses.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $d$ is one in the $p$-direction and $b\equiv1\bmod p^{r+1}$.
\item $\vartheta$ is nontrivial.
\end{enumerate}
In (i) we have $u\equiv-z_*\bmod p^r$ and
$(b^2-1)/12\in p^r\Z$. The extra $p$ in the congruence is
used at $3$. Case (ii) allows a test at a pure $p$-power level.
Fix a unit $w$ modulo $m$ and put
\begin{align*}
 Z(s,w)&=[s:0]_m-[s:w]_m,\\
 Z&=\frac{e_\vartheta}{|H'|}\sum_{s\in H'}\vartheta(s)^{-1}
                         \bigl(Z(ds,w)-Z(s,w)\bigr).
\end{align*}
Here the notation for adjusted plus symbols is extended to the
group of paths relative to all cusps. The ordinary symbol formula
for $\varpi$ cannot be applied directly to $[s:0]_m$.

\begin{proposition}
Let $r>0$, and choose the data on the $\vartheta$-component
as in \textup{(i)} or \textup{(ii)}. The class $gZ-Z$ is absolute. For every prime
$\ell\equiv-1\bmod mp$ the class $Y_\ell=(T_\ell-1-\ell)Z$
is absolute. At precision $p^r$ their images are
\begin{align}
 \varpi Y_\ell&=(1-\ell)z_*\,a\cup(\ell)
                       &&\text{in }F_m^o/p^r,\label{eq:wforward}\\
 u f(gZ-Z)&=-u z_* a(g)
                       &&\text{in }(R/(L_m,p^r))(\delta).\label{eq:wback}
\end{align}
\end{proposition}

\begin{proof}[Proof of absoluteness and \eqref{eq:wforward}]
\emph{1. Boundaries.}
Before Fricke the terminal ends with bottom entry $s$ cancel in
$Z(s,w)$, since $s$ is a unit. The initial end with entry $w$ is
independent of $s$ and disappears on subtraction. The remaining
initial ends have bottom entry zero and top entries $-(ds)^{-1}$
and $-s^{-1}$ modulo $m$. After Fricke these are rational zero cusps.
Thus the boundary of $Z$ is rational.

\emph{2. The auxiliary level.}
For the calculation with $T_\ell$ first fix $s,w$. Lift them to
units modulo $m\ell$. Take $s'\equiv s\bmod m$, $s'\equiv0\bmod\ell$
and $v\equiv0\bmod m$, $v\equiv w\bmod\ell$. The following is an
absolute cycle at level $m\ell$.
\[
 [s:v]_{m\ell}-[s':v]_{m\ell}-[s:w]_{m\ell}+[s':w]_{m\ell}.
\]
Indeed at a unit bottom entry the cusp depends only on that entry.
At $s'$ the top entry modulo $\ell$ is determined by the common
value of $v,w$ there. At $v$ the top entry modulo $m$ is determined
by the common value of $s,s'$ there. These are precisely the
cancellations required by the cusp criterion.

Average the cycle independently over the two unit lifts modulo
$\ell$, and denote the average by $A(s,w)$. Its denominators are
units at $p$. Before Fricke the map $\pi_2$ forgets level and gives
zero. The map $\pi_1$ is induced before Fricke by
$\operatorname{diag}(\ell,1)$. We claim
\[
 (\ell-1)\mathscr D_\ell A(s,w)=(T_\ell-1-\ell)Z(s,w).
\]
For a fixed lower row $(s,t)$ at level $m$, the terms of the good
Hecke correspondence are indexed by projective bottom rows modulo
$\ell$. Indeed the cosets of the subgroup of $\Gamma_1(m)$ with
lower left entry divisible by $\ell$ are distinguished by the line
of the bottom row. Right multiplication by a fixed representative
of the lower symbol permutes those lines. The correspondence
obtained with the indicated diagonal and the usual good operator
differ at most by a diamond, trivial here. For the two rows with
both entries units modulo $\ell$ the average gives the sum of the
$\ell-1$ non-axis terms divided by $\ell-1$. On an axis one divides
by $\ell$ the column whose bottom entry vanishes modulo $\ell$
after applying the diagonal, giving respectively $[s/\ell:t]_m$
and $[s:t/\ell]_m$. These agree with $[s:t]_m$ on the plus part
since $\ell\equiv-1\bmod m$. The terms involving $s'$ subtract the
first axis once more before multiplication by $\ell-1$. Thus the
combined operator is $T_\ell-2-(\ell-1)$, proving the claim and
absoluteness.

\emph{3. Corestriction.}
Write $L_t$ for the Kummer class of $1-\zeta_m^t$ in additive
notation. By the cyclotomic norm relations the two averaged Kummer
differences on the upper field are the restrictions of
\[
 A_s=\frac{L_s-L_{s/\ell}}{\ell-1}-L_{s/\ell},\qquad
 B_w=\frac{(\ell)-L_w+L_{w/\ell}}{\ell-1}.
\]
Indeed for the first term one omits the unique lift divisible by
$\ell$ from the product over all lifts. The terms indexed by $v$
give the product of $1-\zeta_\ell^j$ over all nonzero $j$, hence
$\ell$. The two averages are independent, so the arithmetic image
is the plus part of the restriction of $A_s\cup B_w$. Its even
factors are $-L_s^+$ and $(\ell)/(\ell-1)$. Its odd factors are
both multiples of the class of $\zeta_m$ since $L_t-L_{-t}$
is the class of $-\zeta_m^t$. Their cup vanishes by graded
commutativity. By Lemma~\ref{lem:level}, corestriction of this
restriction contributes $\ell-1$, and passage from the averaged
cycle to the Hecke combination contributes another $\ell-1$.
The result is $(1-\ell)L_s^+\cup(\ell)$. Replacing $s$ by $ds$
and subtracting contributes $z_*$ by Lemma~\ref{lem:raw}, and
the weighted average of $[s]$ acts as the identity on the chosen
component. Finally the extra inversion of $\ell$ does not change
degree two at this precision. The residue coefficient is
$R(\delta)/p^r$, on which Frobenius acts by $-1$, so both residue
groups in the localization sequence vanish.
\end{proof}

\begin{proof}[Proof of \eqref{eq:wback}]
\emph{1. The initial ends.}
First take $g$ fixing $\mu_m$. Undo Fricke. On the two surviving
initial ends the marked Tate points are $\zeta_m^{-ds},\zeta_m^{-s}$.
For example the initial column $(B,v)^t$ with $v\equiv0\bmod m$
can be completed by $(-A,-s)^t$, giving this description of the
level point. The difference of paths may be lifted to homology
relative to these ends on the curve with the other cusps deleted.
Different choices of lift affect an absolute evaluation by loops,
whose stabilized periods lie in $L_m$. One can perform the
calculation before plus projection since the difference of the
two lifts with the same rational boundary is absolute and
$\delta(g)=1$ at this precision.

\emph{2. Extension to the cusps.}
Use the Siegel units $ {}_bg_{0,t/m}$ with coefficients
$e_\vartheta[t]^{-1}$ over all units $t$. Each has order
$(b^2-1)/12$ in the Tate parameter at both surviving ends, by
\cite[Proposition~1.3(3) and \S1.4]{WKato}. The cusp has
width one there, since before Fricke the lower entry is zero
modulo $m$. In case (i) each order is divisible by $p^r$.
In case (ii) the order of the weighted sum vanishes since
\[
        e_\vartheta\sum_{t\in(\Z/m)^\times}[t]^{-1}=0.
\]
To apply this observation at finite precision, take coordinates
in a $\Z_p$-basis of the component ring and lift each list of
coefficients modulo $p^r$ to integers. The corresponding product
of units has order a multiple of $p^r$. Its Kummer cover thus
extends \'etale at the ends by removing a $p^r$-th power of the
parameter. The resulting Kummer value is independent of the
chosen integer lifts and of rescaling the parameter.

\emph{3. The endpoint character.}
At the initial end for $s$, putting $x=\zeta_m^{-st}$,
the leading coefficient of the individual unit is
\[
                 (-x)^{(b-b^2)/2}\frac{(1-x)^{b^2}}{1-x^b}
\]
by \cite[Proposition~1.3(3)]{WKato}. The other end replaces $x$
by $x^d$. Any common constant disappears on subtraction, and
the Kummer contributions of the monomials cancel in the sum over
$t,-t$. The pairing with the difference $g\gamma-\gamma$ of a
path is the terminal Kummer character minus the initial character.
Indeed transport a chosen root at the initial end along the path.
The conjugate transport starts with its translated root, so the
change in transport for a fixed initial root is the difference of
the endpoint characters. In the present difference only initial
ends survive.

\emph{4. Summation.}
In the sum with coefficients $[t]^{-1}$ the term $1-x$ gives
$[s]a(g)$ by Lemma~\ref{lem:raw}. The term $1-x^b$ similarly
gives $[s][b]a(g)$. The difference of the two initial ends and the
weighted average thus give $-u z_* a(g)$. By Lemma~\ref{lem:period}
this computes $u f(gZ-Z)$ on any open representative. Finally
the difference of the two sides is a cocycle trivial on the
kernel of the action on $\mu_m$, and vanishes at $c$ by the plus
projection and the normalization of $a$. It factors through an
abelian group in which $c$ acts on the coefficient by $-1$.
Commuting with $c$ shows that it vanishes identically.
\end{proof}

\subsection{Trace and commutators}

Write $C_p=(D(g)-1:g\in G_p)$ and
$H_D=(D(g)-D(g)^{-1}:g\in G_{\mathbf Q})$.
For each $q\mid M$ at which the prime-to-$p$ part of the inertia
character is trivial, choose a generator $\tau_q$ of the pro-$p$
tame inertia quotient and put $z_q=D(\tau_q)-1$. Write $Z_0$ for
the product of these $z_q$, with empty product one. We allow a
factor to be zero. When applying the result we shall keep all
the tame $p$-groups until specializing a primitive character.
The same notation applies with extra auxiliary primes included
in the tame conductor. In a wild inverse limit use (i), fixing
$d$ at the tame level and lifting by $1$ on the $p$-factor.

\begin{theorem}\label{thm:wind}
Fix $M$ prime to $p$, a character $\vartheta$ as above and
a tame unit $d$ as in \textup{(i)}. Let $(\beta,h)$ be the normalized modular coordinates
of Proposition~\ref{prop:norm} and
$(b_{\rm ar},h_{\rm ar})$ the compact coordinates of the identity
of $F^o$, recording the global cocycle and the choice at $p$.
Regard $\varpi$ as taking values in $F^o$. On the $\vartheta$-component
in the wild inverse limit one has
\begin{align*}
 z_*^2 Z_0 H_D C_p \mathfrak a_{\rm cyc}\bigl(\varpi \beta(g)-b_{\rm ar}(g)\bigr)&=0
                              &&(g\in G_{\mathbf Q,S}),\\
 z_*^2 Z_0 H_D C_p^2 \mathfrak a_{\rm cyc}\bigl(\varpi h-h_{\rm ar}\bigr)&=0.
\end{align*}
At a single level $Mp^r\ge5$ with $r>0$, modulo $p^r$, both
annihilations hold with $u z_*$ in place of $z_*^2$ under
either \textup{(i)} or \textup{(ii)}.
\end{theorem}

\begin{proof}
\emph{1. The compact pair at finite level.}
Work on the $\vartheta$-component, modulo $p^r$ at level
$Mp^r$. For this proof write $F^o$ for the resulting finite module
and use the same convention for $P$ and $\bar T=T/L_mT$.
At $q\mid M$ with nontrivial prime-to-$p$ inertia the local
cohomology of $P(D)$ vanishes. Indeed the kernel of the pro-$p$
tame projection has order prime to $p$ in its finite quotients,
and has no invariants on this component. At the other $q\mid M$,
Lemma~\ref{lem:inertia} gives
\[
              Z_0\beta|_{G_q}=d\bigl((Z_0/z_q)\beta(\tau_q)\bigr),
\]
where the quotient denotes the product over the other indices.
At $p$ we have $\beta|_{G_p}=d(-h)$. Hence there is a compact
pair with global coordinate $Z_0 \varpi \beta$ and coordinate $Z_0 \varpi h$
at $p$. By compact duality let $\Phi$ be the endomorphism of $F^o$
that it represents. Functoriality and normalization at $c$ give
\[
 \Phi b_{\rm ar}(g)=Z_0 \varpi \beta(g),\qquad \Phi h_{\rm ar}=Z_0 \varpi h .
\]

\smallskip\noindent
\emph{2. The positive coordinate of the winding element.}
Let $t=h+e$ be the normalized ordinary generator in $\bar T$,
where $e$ is its negative coordinate. Put $a_0=u z_*$.
For $\lambda\in C_p$ put
$l(g)=\lambda u\,\operatorname{pr}_+(gZ-Z)$.
By \eqref{eq:wback} the negative coordinate of $u(gZ-Z)$ is
$-a_0 a(g)e$ up to $\ker(f)\cap\bar T^-$. The latter is killed
by $C_p$, also after reduction, by Lemma~\ref{lem:kernel}. Consequently
\[
 dl=\lambda a_0\,\beta\cup a .
\]
In fact $g$ takes $e$ to $\delta(g)(e+\beta(g))$, so the
term from the negative coordinate in $l(gg')$ is
$-\lambda a_0\delta(g)\beta(g)a(g')$. The differential on $l$
uses trivial action on its values.

\emph{3. The Hecke correspondence.}
Let $F$ be an arithmetic Frobenius at a testing prime
$\ell\equiv-1\bmod mp$. On homology relative to the zero cusps,
$T_\ell=F+\ell F^{-1}$. To see the integral identity, first
work over $\mathbf Q_p$. Take a second good prime $q_0\equiv1\bmod m$.
The operator $T_{q_0}-1-q_0$ kills the boundary and is invertible on
compact rational homology by the Weil bound. Its kernel therefore
splits off the boundary compatibly with Galois and $T_\ell$.
The asserted identity holds on compact homology by Eichler--Shimura,
and on the rational boundary by the cusp correspondence. Indeed
the $q_0+1$ terms at $q_0$, or the $\ell+1$ terms at $\ell$, preserve
each zero cusp as the indices are congruent to $\pm1$ modulo $m$.
The relative lattice is torsion-free, proving the assertion.
In particular the relative action is unramified at good primes
away from $p$ by the same splitting.

The formula for $dl$ applied to $FF^{-1}$ gives
$l(F^{-1})=-l(F)-\lambda a_0\beta(F)a(F)$.
Using $\delta(F)=\ell$ and $(1-\delta(F))/(D(F)-1)=\delta(F)$
yields
\begin{equation}\label{eq:windtrace}
 \lambda u\,\operatorname{pr}_+Y_\ell
 =(1-\ell)\left(l(F)-
              \frac{\lambda a_0\beta(F)a(F)}{D(F)-1}\right).
\end{equation}
Here $D(F)-1$ is a unit, including at $p=3$.

\smallskip\noindent
\emph{4. The trace.}
For clarity let $(b',(-v_j)_j)$ be any compact pair with
$b'|_{G_j}=dv_j$, and suppose $dl'=b'\cup a$.
The compact differential is $(dx,-\operatorname{res}x-dy)$.
After cupping the pair with $a$ and subtracting the differential
of $(l',0)$ the remaining local terms are
$l'|_{G_j}-v_j a|_{G_j}$, by the left cup formula of
\cite[(2.9), Proposition~2.3.3]{WRec}. Include the prime $\ell$
using the unique unramified primitive $v_\ell=b'(F)/(D(F)-1)$.
The corresponding map on degree two is unchanged, by localization
and the vanishing of the residue groups in the proof of
\eqref{eq:wforward}. Cup now with $(\ell)$. At old primes away
from $p$ the integer $\ell$ is a $p^r$-th power by Hensel's lemma,
since it is congruent to $-1$ and $p$ is odd. At $p$ use
$-\ell\in1+p^{r+1}\mathbf Z_p$ and the logarithm. At infinity the
Tate complex is acyclic. Thus only the term at $\ell$ survives.
With the unramified term on the left and the uniformizer on the
right, its trace is
\[
                     l'(F)-\frac{b'(F)a(F)}{D(F)-1}
\]
by Lemma~\ref{lem:trace}. The sign here agrees with the sign in
\eqref{eq:windtrace}.

Apply this calculation to the compact pair for $\lambda a_0 \Phi$,
using $l'=Z_0 \varpi l$. Multiply \eqref{eq:windtrace} by $Z_0$ and
apply $\varpi$. Its right side becomes
$(1-\ell)\lambda a_0 \Phi(a\cup(\ell))$.
Its left side is $(1-\ell)\lambda a_0 Z_0(a\cup(\ell))$
by \eqref{eq:wforward}. Since $1-\ell$ is a unit, we have
\[
             a_0 C_p(\Phi-Z_0)(a\cup(\ell))=0 .
\]
Here $Z_0$ in a difference of endomorphisms denotes scalar
multiplication. In particular no division by $u$ has occurred.

\smallskip\noindent
\emph{5. The identity pair.}
Write $b'=b_{\rm ar}$. We need a global $l'$ with $dl'=b'\cup a$.
The cup is locally zero, since $b'$ has local primitives. For a
finite trivial $p$-primary coefficient $\mathcal A$ the localization of
$H^2_S(\mathcal A)$ is injective. Its kernel is dual by Poitou--Tate
to the strict kernel in degree one for $(\mathcal A)^\vee(1)$.
For a cyclic summand of order $p^j$ of the underlying finite
group a rational Kummer representative of a strict class has
valuations divisible by $p^j$ outside $S$ by unramifiedness and
inside $S$ by local triviality. It is a global $p^j$-th power
since $p$ is odd. Apply this argument to the underlying group
of $F^o$ with trivial action, as the twists of $b',a$ cancel.

The matrices
\[
 U(g)=
 \begin{pmatrix}
 1 & -b'(g)\delta(g)&l'(g)\\
 0 & \delta(g)& a(g)\\
 0&0&1
 \end{pmatrix}
\]
act on the sum of $F^o$ and two copies of the finite coefficient
ring. This is a representation by the cochain equation. For
$D(g)-1$ invertible the value
\[
                d'(g)=l'(g)-\frac{b'(g)a(g)}{D(g)-1}
\]
is invariant under conjugation. Indeed choose a lift of the
last basis vector with second coordinate $a(g)/(1-\delta(g))$.
Its image by $U(g)-1$ lies in the first summand and equals
$d'(g)$. Any such lift gives the same answer, and conjugation
acts trivially on the first and last summands. By the preceding
trace calculation for the identity pair, $d'(F)=a\cup(\ell)$.

\emph{6. Commutators.}
Take $x,y$ fixing the entire cyclotomic extension and put
$w'=xyx^{-1}y^{-1}$. Then $U(w')$ differs from the identity
only in its top right entry
$b'(y)a(x)-b'(x)a(y)$. In the joint finite quotient of $U$
and the action on $\mu_{mp}$, Chebotarev supplies two primes
with Frobenius classes $cw'$ and $c$. Both are testing primes.
Since $a(c)=b'(c)=0$, subtracting the two $d'$-values gives
the indicated top right entry. Hence
\[
 a_0 C_p(\Phi-Z_0)\bigl(b'(x)a(y)-b'(y)a(x)\bigr)=0 .
\]
Replace $x$ by $gxg^{-1}$ and subtract $D(g)^{-1}$ times this
identity. The values of $b'$ and $a$ on the kernel transform by
$D(g)$ and $D(g)^{-1}$ respectively. This isolates
$(D(g)-D(g)^{-1})b'(x)a(y)$ with the same annihilator.
For arbitrary $v$ the commutator $vcv^{-1}c^{-1}$ fixes every
cyclotomic field and has values $2b'(v),2a(v)$. We obtain the
first assertion at finite precision by the formula for $\Phi b'$.
Restricting it to $G_p$ and using the local primitives gives
the second assertion, with the additional factor $C_p$.

\emph{7. Passage to the limit.}
Use (i) so that $a_0=-z_*^2$ at each precision. Write
$R^{(r)}=e_\vartheta(R_{Mp^r}\otimes_{\Z_p}\OO)/p^r$.
The images in $R^{(r)}$ of $C_p,H_D,\mathfrak a_{\rm cyc}$ in the
completed ring are exactly the corresponding finite ideals.
For the first two this follows by evaluating $D$ on the same
decomposition group and global group. For the last it follows
from norm compatibility and uniqueness of the representatives
with value zero at $c$. Fix the lifts $\tau_q$ once for all $r$,
so that $Z_0$ also specializes exactly. The two differences
specialize by Proposition~\ref{prop:transport}. For each product
of generators of the indicated ideals the product with the
corresponding difference now has image zero in every
$R^{(r)}\otimes_{R_\infty}F^o_\infty$. By
Lemma~\ref{lem:models} these are the finite degree-two groups
used above, and their limit is the full component by cofinality
of the levels and coefficient precisions. This proves both
annihilations. Neither the auxiliary endomorphism $\Phi$ nor the
chosen testing primes need be compatible in the tower.
\end{proof}

\subsection{The normalization at level \texorpdfstring{$37$}{37}}

\begin{proposition}
Take $p=37$ and $\vartheta=\omega^6$ in our convention.
For every $r\ge1$ the winding calculation gives
$\varpi_{37^r}\Upsilon_{37^r}=1$ on $(Y_{37^r})_\vartheta$.
At the first level $\{1-\zeta_{37},37\}_\vartheta$ is nonzero
even modulo $37$.
\end{proposition}
\begin{proof}
We use the maps constructed in \S\S\ref{sec:conv}--\ref{sec:norm}.
The calculation is independent of Theorem~\ref{thm:variation}. At level $37$ the
component of $Y_{37}/37Y_{37}$ with exponent $2-32\bmod36$
is a line by \cite[(20)]{MCSh} and Kummer theory, since the
prime above $37$ is principal and the only finite prime inverted.
In the notation of that paper the Kummer classes $\eta_1$ and $\eta_{31}$ are, additively,
\[
     \frac{1}{36}(37)=-(37),\qquad
     e_{\omega^6}(1-\zeta_{37})\qquad\bmod 37.
\]
The first equality uses the norm of $1-\zeta_{37}$. By
\cite[Theorem~7.5 and the proof of Corollary~7.6]{MCSh},
the radical on $37$-units modulo $37$-th powers for the pairing
with index $32$ is generated by $\zeta_{37},\eta_5,\eta_{27}$.
Each has zero valuation modulo $37$ at $1-\zeta_{37}$, for the
last two by their nontrivial characters. The valuation of $37$
is $36$, so $\eta_1$ is outside the radical. By equivariance its
partner has character $\omega^6$ and may be taken to be
$\eta_{31}$ by the cyclotomic unit description in
\cite[\S5]{MCSh} (Vandiver holds at $37$). Thus
$\eta_1\cup\eta_{31}=\{1-\zeta_{37},37\}_\vartheta\ne0$.
Here we used graded commutativity and the symbol comparison in
Lemma~\ref{lem:arith}.

Take $d=2$ and $b=113$, so $b\equiv d\bmod37$ and $(b,6p)=1$.
We must use (ii), since the tame level is one. The component
ring at this precision is $\mathbf F_{37}$. The factors are
\[
          z_*=2^6-1=26,\qquad u=2^2-2^6=14,\qquad Z_0=1 .
\]
On an inertia element at $37$ of cyclotomic value $2$ modulo
$37$, one has $D=2^5=32$ and $D-D^{-1}=10$. Thus $C_p$ and
$H_D$ are the unit ideal. By Lemma~\ref{lem:raw} the nonzero
symbol above corresponds to $a\cup(37)$, so $\mathfrak a_{\rm cyc}$ also
contains a unit. The finite assertion of Theorem~\ref{thm:wind}
gives equality of both compact coordinates. Since there are no
tame places to restore, $F^o=Y_{37}/37Y_{37}$ on this component
and $\Phi$ in that proof is precisely $\varpi_{37}\Upsilon_{37}$
by Lemma~\ref{lem:trace}.

At level $37^n$ keep $b=113$ and let $d$ be its class modulo
$37^n$. Work modulo $37^n$. The coefficient ring on the
$\vartheta$-component is local with residue map given by
projection to level $37$ followed by reduction modulo $37$.
The preceding factors are still units, including a value of $a$
by norm compatibility. The identical argument gives the first
inverse identity modulo $37^n$. For fixed $r\le n$ the map
$(Y_{37^n})_\vartheta\to(Y_{37^r})_\vartheta$ is surjective by
top-degree base change, since the open set is unchanged.
The composite commutes with this map by
Proposition~\ref{prop:transport} and Lemma~\ref{lem:trace} applied
to the pair $(\varpi \beta,\varpi h)$. Letting $n$ increase proves the
integral assertion by separatedness.
\end{proof}

\begin{remark}
The character just tested is $\omega^{30}$ in \cite{Survey}.
In the conventions of \cite[Theorem~10]{Survey} the class
$\{1-\zeta_{37},37\}$ corresponds after projection to
$(U_{37}-1)\{0\to\infty\}$. To compare with \cite[Theorem~7.2.3(2)]{FK},
reversing the two entries of the symbol changes the sign,
as does replacing $U_{37}-1$ by $1-U_{37}$. The local scalar in \cite[\S\S10.3.8--10]{FK}
is $\operatorname{inv}(\nu\cup(p))=1$ for
$\nu(\operatorname{Fr}_{p,\rm ar})=1$, as in
\eqref{eq:windtrace} with an unramified factor first.
On a relative path one must distinguish $1-U^{-1}$ from $1-U$.
If $U$ is invertible and
$(U-1)w$ is absolute, then $(1-U^{-1})w=U^{-1}(U-1)w$ has
the class of $(U-1)w$ in the absolute Eisenstein quotient.
\end{remark}

\section{Varying the tame conductor at a fixed zero}\label{sec:variation}

We prove a vanishing criterion for classes in Galois cohomology.
There are two different presentations. One is rectangular and
governs the values of the cyclotomic cocycle. The other, after
a split summand is removed, is square and presents the group
containing the class. We vary the first presentation so that the
ideal of values avoids all associated primes of the second.

\subsection{The vanishing criterion}

Let $p$ be an odd prime, let $\varepsilon$ denote the $p$-adic
cyclotomic character, let $\omega$ be the Teichm\"uller character and put
$\varepsilon_{\rm w}=\varepsilon\omega^{-1}$. Fix a nontrivial primitive Dirichlet character
$\eta$ of conductor $M$ prime to $p$ and an integer $i$ modulo
$p-1$ such that $\theta=\eta\omega^i$ is even. We allow $p$ to divide the order of $\eta$.
Let $\mathcal O$ be the ring of integers of a finite extension $E$ of
$\mathbf Q_p$ containing its values. Both may be enlarged.
Write $S$ for the primes of $Mp$ together with infinity and
$\Lambda=\mathcal O[[s]]$, where $1+s=[1+p]$ in the wild direction.
For $u\in 1+p\mathbf Z_p$ put
\[
 [u]=(1+s)^{\log_p(u)/\log_p(1+p)}.
\]
At auxiliary levels, $Q$ denotes a finite set of distinct primes $q$
outside $S$ congruent to $1$ modulo $p$. Put
\[
 \Delta_Q=\prod_{q\in Q}(\mathbf Z/q\mathbf Z)^\times_p,
 \qquad B_Q=\Lambda[\Delta_Q].
\]
The subscript $p$ denotes the Sylow group. Let $\Psi_Q$ be the
projection of the cyclotomic character at the auxiliary primes to
$\Delta_Q$, viewed in $B_Q^\times$. Thus the prime-to-$p$ part
at those primes has been specialized to the trivial character.
Use the characters
\[
 A_Q=\eta\omega^i[\varepsilon_{\rm w}]\Psi_Q,
 \quad C_Q=\delta=\varepsilon A_Q^{-1},
 \quad D=C_Q^{-1},\quad W_Q=\varepsilon C_Q.
\]
Thus $A_Q=\varepsilon D$ is the Tate dual character of $C_Q$.
Subscripts $Q$ will be suppressed when unnecessary and replaced by
$0$ when $Q=\varnothing$. In this section put
\[
 F_Q=H^2_{S\cup Q}(B_Q(W_Q)),\qquad
 \mathfrak a_Q=(a_Q(g):g\in G_{\mathbf Q,S\cup Q}),
\]
where $G_{\Q,S\cup Q}$ is the Galois group of the maximal
extension of $\Q$ unramified outside $S\cup Q$ and $H^j_{S\cup Q}$
denotes its continuous cohomology. To define $a_Q$, take the norm-coherent
Kummer classes of $1-\zeta_{M p^a\prod_{q\in Q}q}$ for $a\ge1$.
Use inverse Shapiro, with action $\varepsilon(g)[g]^{-1}$ on the
regular coefficient, and apply $[g]\mapsto A_Q(g)$. There is a
unique representative $a_Q$ vanishing at complex conjugation $c$,
since $C_Q(c)=-1$.

For each $q\in Q$ choose a generator $t_q$ of its Sylow group and set
$z_q=t_q-1$. For a decomposition group $G_p$ at $p$ put
\[
 C_p=(D(g)-1:g\in G_p),\qquad
 H_D=(D(g)-D(g)^{-1}:g\in G_{\mathbf Q}).
\]
Let $\operatorname{aug}_Q$ set all $z_q$ equal to zero, retaining the
places in $Q$ in the cohomology.

\begin{theorem}\label{thm:variation}
Assume that $p$ is odd and $\theta=\eta\omega^i$ is even, with $\eta$
nontrivial and primitive of conductor $M$ prime to $p$. Suppose that
$u_0\in F_0$ and that for every nonempty finite set $Q$ of primes
$q\nmid Mp$ with $q\equiv1\bmod p$
there is a class $u_Q\in F_Q$ such that
\[
 \operatorname{aug}_Q u_Q=\operatorname{inf}u_0
 \quad\text{in } H^2_{S\cup Q}(\Lambda(W_0)).
\]
Suppose that for a fixed $b\in\mathcal O\setminus\{0\}$ and an
integer $k\ge1$ one has
\begin{equation}\label{eq:varann}
 b\left(\prod_{q\in Q}z_q\right)^k H_D C_p^k \mathfrak a_Q u_Q=0 .
\end{equation}
Then $u_0=0$ in $F_0[1/p]$.
\end{theorem}

The classes at distinct sets of auxiliary primes need only satisfy
the displayed conditions. No transition maps between them are
required. All variation takes place before inverting $p$.

\subsection{The two complexes and the circular unit}

Use the free complexes of Lemma~\ref{lem:models} over $B_Q$.
For $C_Q$ the residual character is odd, so the model in degrees
one and two has the form
\[
 B_Q^{d_Q+1}\xrightarrow{M_Q}B_Q^{d_Q}.
\]
Write $a_Q$ also for its column in $\ker M_Q$.
For $W_Q$ the model has the form
\[
 B_Q^{e_Q}\xrightarrow{N_Q} B_Q^{f_Q+e_Q}
       \xrightarrow{L_Q} B_Q^{f_Q},\qquad e_Q\in\{0,1\},
\]
in degrees zero through two. These ranks follow from the global
Euler characteristic. The coordinate ideal of the column $a_Q$ is
$\mathfrak a_Q$. Indeed, modulo any ideal the column vanishes precisely when
the reduced cocycle is a coboundary. Its value at $c$ is zero, and
$C_Q(c)-1=-2$, so this is equivalent to the vanishing of the cocycle.
When $e_Q=1$ the entries of $N_Q$ generate the ideal of the differences
$W_Q(g)-1$. Modulo a quotient the column vanishes precisely when a
nonzero residual invariant lifts to an invariant with unit coordinate.
Such an invariant exists exactly when every character difference
vanishes. Both tests may equivalently be made on Artinian quotients
by completeness.

\begin{lemma}\label{lem:oldmatrix}
The $\Lambda$-module $H^2_S(\Lambda(C_0))$ is torsion.
For every $\alpha\in E$ with $|\alpha|_p<1$ put
$\mathcal D_\alpha=E[[s-\alpha]]$, viewed as a $\Lambda$-algebra by
Taylor expansion. Over this discrete valuation ring,
\[
 \mathfrak a_0\mathcal D_\alpha
 = I_{d_0}(M_0)\mathcal D_\alpha\ne0,
\]
where $I_j$ denotes the ideal of $j$-rowed minors and $I_0=(1)$.
\end{lemma}

\begin{proof}
Apply inverse Shapiro in the tower
$K_a=\mathbf Q(\mu_{Mp^a})$ to Kummer coefficients. On the group
ring the Galois action is multiplication by
$\varepsilon(g)[g]^{-1}$. The substitution $[g]\mapsto A_0(g)$
therefore gives $C_0$. After inverting $p$ this is the
$\theta$-projection on the finite transport group with the entire
wild variable retained. In particular the finite character in the
units theorem is $\theta$. The inverse in the Galois action is
already included in $C_0$. The projection can be made after the
inverse limit, since the finite group is fixed. On the cochain
models the corresponding base change after inversion of $p$ is
projection to a direct factor after coefficient extension.

Write $\mathcal E,\mathcal E',\mathcal C$ for the inverse limits
of the completed units, $p$-units and circular units, respectively,
and $X,X'$ for those of the $p$-class groups and their quotients by
the classes of the primes over $p$. In the remainder of this proof
these symbols denote their rational $\theta$-parts. The same
convention applies to $V$, the limit of the $p$-divisor modules.
For a prime dividing $M$ the permutation module of places has zero
projection, since inertia fixes every place over that prime in the
abelian field and $\eta$ is primitive. Thus the degree-one group is
$\mathcal E'$ and the divisor and Kummer sequences give
\[
 \begin{split}
 0&\longrightarrow\mathcal E\longrightarrow\mathcal E'
 \longrightarrow V\longrightarrow X\longrightarrow X'
 \longrightarrow0,\\
 0&\longrightarrow X'\longrightarrow
 H^2_S(\Lambda(C_0))[1/p]\longrightarrow V\longrightarrow0 .
 \end{split}
\]
Indeed the sum-of-invariants quotient has trivial finite action
and disappears since $\theta\ne1$. The transition on local Brauer
invariants is summation, and the transition on the $p$-divisors
is the same since the ramification in the tower at $p$ is eventually
total. These exact sequences are obtained over compact modules before
the rational projection. Inverse limits preserve exactness here by
the finite intersection property. The class group and decomposition
arguments in the proof of Lemma~\ref{lem:structure} show that
$X$ and $V$ are finite-dimensional over the coefficient field.
The characteristic polynomial of a topological generator
therefore annihilates each module. This proves the first assertion.

For the circular units form of the main conjecture take
$F=\Q(\mu_M)$ in \cite[Theorem~3.1, Remark~(c) and proof of
Theorem~3.2, pp.~468--470]{MGreither}. The hypotheses there are
that $F/\Q$ is abelian and unramified at $p$ and that the
character of $\Gal(F(\mu_p)/\Q)$ is even and nontrivial.
Both hold for $\theta$, also when $p$ divides the order of $\eta$
or when $i=0$ and $\eta(p)=1$. In particular the ramification
condition concerns $F$ itself. Greither's Theorem~3.1 gives
divisibility. Remark~(c) gives equality by the proof on p.~470.
After extending scalars and inverting $p$, the character quotient
in that statement is the image of
$|\Delta_0|^{-1}\sum_{\sigma\in\Delta_0}\theta(\sigma)^{-1}\sigma$,
where $\Delta_0=\Gal(F(\mu_p)/\Q)$. We use $1+p$ as topological
generator in the cyclotomic direction. Its action is $1+s$.
Consequently
\[
 \operatorname{char}(\mathcal E/\mathcal C)
       =\operatorname{char}(X).
\]
The pro-$p$ parts of the semilocal closures in that statement
identify with the completions by Brumer's proof of Leopoldt's
conjecture for abelian fields \cite{ABrumer},
\cite[Theorem~5.25]{Washington}. By
\cite[Lemma~2.3, p.~456]{MGreither} the projective limit of circular
units is generated by the systems indexed by divisors of $M$ and
the pure cyclotomic part. Each proper divisor contributes zero since
$\eta$ does not factor through it. The surviving generator is the
system of $1-\zeta_{Mp^a}$, up to a compatible change of primitive
roots. This is $a_0$ under Shapiro, up to an invertible scalar and
group element. In particular the argument requires no division by
the degree of a varying auxiliary field.

Multiplicativity in the two exact sequences yields
\[
 \operatorname{char}(\mathcal E'/\mathcal C)
   =\operatorname{char}\bigl(H^2_S(\Lambda(C_0))[1/p]\bigr).
\]
Explicitly, the common characteristic ideal is
$\operatorname{char}(X')\operatorname{char}(V)$.
In the full cyclotomic field the decomposition group at $p$
contains the entire cyclotomic factor and has image
$\langle p\bmod M\rangle$ in $(\Z/M\Z)^\times$.
Thus $V=0$ except when $i=0$ and $\eta(p)=1$, in which case
$V\simeq\Lambda[1/p]/(s)$. This factor occurs on both sides.

The ring $\mathcal D_\alpha$ is the completion of the localization
of $\Lambda[1/p]$ at $(s-\alpha)$. Over it, diagonalize $M_0$.
Its kernel is generated by the last basis vector, and the colength
of $a_0$ in this line is the length of the cokernel by the last
equality. The product of the nonzero diagonal entries has this
valuation, proving the assertion about the ideals.
\end{proof}

\begin{lemma}\label{lem:movingloc}
For $\kappa=C_0,W_0$ let $e_q(\kappa)=1-\kappa(F_q)/q$, with $F_q$
arithmetic Frobenius. Inflation identifies the degree-one groups
for $S$ and $S\cup Q$ over $\Lambda(\kappa)$, and there is an exact sequence
\[
 0\longrightarrow H^2_S(\Lambda(\kappa))
 \longrightarrow H^2_{S\cup Q}(\Lambda(\kappa))
 \longrightarrow\bigoplus_{q\in Q}\Lambda/(e_q(\kappa))
 \longrightarrow0.
\]
If $P_{\kappa}$ presents the first group in this sequence, the middle
group has a presentation
\begin{equation}\label{eq:movblocks}
 \begin{pmatrix}
 P_{\kappa}&V_Q(\kappa)\\
 0&\operatorname{diag}(e_q(\kappa))
 \end{pmatrix}
\end{equation}
in which the inclusion is the first block. Moreover,
\[
 \operatorname{aug}_Q \mathfrak a_Q
       =\left(\prod_{q\in Q}e_q(C_0)\right)\mathfrak a_0.
\]
\end{lemma}

\begin{proof}
Localization at an unramified prime $q$ adds the residue cochains
of $\Lambda(\kappa)(-1)$ shifted into degrees one and two. Equivalently,
the positive inertia cohomology is in degree one with coefficient
$\Lambda(\kappa)(-1)$ and the residue differential is arithmetic
Frobenius minus one. Its multiplier $-e_q(\kappa)$ is nonzero, since the
power of $1+s$ given by $q/\omega(q)$ is nonconstant. Hence
the residue complex contributes only in degree two. Lift one
generator of each residue summand and express the multiples by
$e_q(\kappa)$ in the old generators. These relations and the old ones
generate all relations by projection to the residue summands,
giving \eqref{eq:movblocks}.

For the last assertion, augmentation under inverse Shapiro is the
norm on the cyclotomic system. For $q\nmid m$ the norm from $mq$
to $m$ of $1-\zeta_{mq}$ is
$(1-\zeta_m)^{1-\sigma_q^{-1}}$, where $\sigma_q(\zeta_m)=\zeta_m^q$.
This follows by taking the product over all $q$th roots and deleting
the one in the old field. The factor becomes
$1-A_0(F_q)^{-1}=e_q(C_0)$. The same formula for the ideal holds if
a prime-to-$p$ average is used in the projection. The inflated
normalized cocycle has the old value ideal because the group map
is surjective.
\end{proof}

\subsection{The point and the Frobenius conditions}

The module $F_0$ is finite over $\mathcal O$ by Lemma~\ref{lem:structure}
and top-degree base change from the full tame group ring. Thus
$F_0[1/p]$ is finite-dimensional over $E$. Enlarge $E$ to contain all eigenvalues of $s$. They satisfy
$|\alpha|_p<1$ since the action of $s$ on the finite residual
module is nilpotent. Fix such an eigenvalue $\alpha$ and use a
subscript $\alpha$ for the substitution $s=\alpha$ with no auxiliary
primes. Put
\[
 \nu=\dim_E H^2_S(E(C_\alpha)),\qquad d=\nu(\nu+1).
\]

\begin{lemma}\label{lem:compactinject}
The natural map
$H^1_{c,S}(E(A_\alpha))\longrightarrow H^1_S(E(A_\alpha))$
is injective. Its source has dimension $\nu$, and
$H^1_S(E(C_\alpha))$ has dimension $\nu+1$.
\end{lemma}

\begin{proof}
At a prime dividing $M$ the restriction of $A_\alpha$ to inertia is
nontrivial. If $A_\alpha$ were trivial on $G_p$, its restriction to
inertia would give $i=0$ and $1+\alpha=1$ in the present wild
coordinate. Thus $W_\alpha=\varepsilon^2\eta^{-1}$. Over the field cut out by $\eta$, degree two
for $\mathbf Q_p(2)$ with $p$ inverted vanishes by
Soul\'e \cite[\S6.1, pp.~246--247]{MSoule}, or by Tate's theorem
\cite[Theorem~1.3]{Weibel} and finiteness of $K_2$ of the ring of
integers. Additional primes contribute zero in rational degree two
by localization, since Frobenius acts on the residue twist by the
residue cardinality. Restriction and corestriction now give
$H^2_S(E(W_\alpha))=0$, contradicting $F_0[1/p]/(s-\alpha)\ne0$ by top-degree base change.
There are therefore no finite local invariants of $A_\alpha$.
At infinity the Tate complex is acyclic. The compact exact sequence
gives injectivity, Poitou--Tate duality gives the first dimension,
and the Euler characteristic for $C_\alpha$ gives the second.
\end{proof}

Choose bases $x_1,\ldots,x_{\nu+1}$ of $H^1_S(E(C_\alpha))$ and
$y_1,\ldots,y_\nu$ of $H^1_{c,S}(E(A_\alpha))$. We use the same
notation for the global cocycles. By scaling, take them integral,
including local primitives for the $y_j$. There are continuous
integral cochains $l_{jh}$ with values in $\mathcal O(1)$ satisfying
\[
 d l_{jh}= y_j\cup x_h.
\]
Indeed the cup is locally trivial. The map on $H^2_S(\mathcal O(1))$
to the sum of the local groups is injective by the Kummer sequence,
the vanishing of the class group of $\mathbf Z[1/Mp]$ and the
Brauer invariant sequence, first with finite coefficients and then
by compactness. For $A_\alpha(g)\ne1$ define
\[
 \mathcal D(g)_{jh}
    = l_{jh}(g)-\frac{y_j(g)x_h(g)}{A_\alpha(g)-1}.
\]

\begin{lemma}\label{lem:selectq}
There are $d$ elements $g_1,\ldots,g_d$ fixing $\mu_{p^\infty}$
with common value $\eta(g_i)=\lambda\ne1$, such that
$\mathcal D(g_i)$ form a basis of $\operatorname{Mat}_{\nu,\nu+1}(E)$.
For every sufficiently large $n$ there exist $d+1$ distinct primes
$q_{i,n}$ outside $S$, with choices of Frobenius representatives
$F_{i,n}$, satisfying the following conditions.
\begin{enumerate}
\item Every $q_{i,n}$ is $1$ modulo $p^n$ and
$\eta(q_{i,n})=\lambda$.
\item For $i\le d$ all the values of $x_h,y_j,l_{jh}$ at $F_{i,n}$
agree modulo $p^n$ with their values at $g_i$. Each finite prime
of $S$ is a $p^n$th power modulo $q_{i,n}$.
\item The residue of $p$ is not a $p$th power modulo $q_{d+1,n}$.
\end{enumerate}
When $d=0$ only the last prime is required and any nonidentity
value of $\eta$ can be used for $\lambda$.
\end{lemma}

\begin{proof}
Over $\mathbf Q(\mu_{p^\infty})$ the Galois group obtained by
adjoining all $p$-power radicals of the finite primes of $S$ embeds
in a product of $\mathbf Z_p(1)$. Conjugation by $c$ acts by
inversion. Every quotient abelian over $\mathbf Q$ is therefore
trivial over the cyclotomic $p$-tower, as $p$ is odd. The intersection
of the radical extension with the compositum of this tower and
$\mathbf Q(\mu_M)$ is exactly the tower. Choose $g_*$ fixing the
tower and all these radicals with $\eta(g_*)=\lambda\ne1$.

Put $H=G_{\mathbf Q(\mu_{Mp^\infty})}$, using inflation from the
group unramified outside $S$. Both lists $x_h,y_j$ restrict to
homomorphisms on $H$. They are separately independent by
Lemma~\ref{lem:compactinject} and inflation--restriction. Indeed
the first cohomology of an abelian group acting by a nontrivial
scalar character over $E$ vanishes, by commuting with any element
whose scalar differs from one. The two lists have opposite parities
under conjugation by $c$. Hence the vectors $(x(u),y(u))$ for
$u\in H$ span $E^{\nu+1}\oplus E^\nu$.

The matrices
\[
 \begin{pmatrix}
 \varepsilon(g)&-y_j(g)C_\alpha(g)&l_{jh}(g)\\
 0&C_\alpha(g)&x_h(g)\\
 0&0&1
 \end{pmatrix}
\]
are representations by the equation for $d l_{jh}$.
For $w=uvu^{-1}v^{-1}$ with $u,v\in H$ their two adjacent
off-diagonal entries vanish at $w$, and multiplication gives
\[
 \mathcal D(g_*w)-\mathcal D(g_*)
    =y(v)x(u)^t-y(u)x(v)^t .
\]
The right sides span the full matrix space by bilinearity and the
preceding spanning statement. Each $w$ fixes the radicals, since
$H$ acts on them through an abelian quotient. Thus $d$ individual
elements among $g_*$ and the $g_*w$ give the required matrices.

Apply Chebotarev to the joint finite image given by the displayed
representations modulo $p^n$, the conductor $M$, $\mu_{p^n}$,
and the $p^n$th roots of the finite primes in $S$. The choice of a
place above the prime realizes the desired representative in the
conjugacy class. The radical conditions give the second assertion.
For the last prime use instead the extension
$\mathbf Q(\mu_p,p^{1/p})$ with a nontrivial action over $\mu_p$.
Its intersection with any abelian extension containing $\mu_p$
is $\mathbf Q(\mu_p)$ by the same inversion argument. This gives
the remaining conditions, with all primes distinct.
\end{proof}

\subsection{Derivatives of the rectangular presentation}

Use $Q_n=\{q_{i,n}:1\le i\le d+1\}$ and put $m_{i,n}=v_p(q_{i,n}-1)$.
With the generators chosen above,
\[
 B_{Q_n}=\mathscr B/\bigl((1+z_i)^{p^{m_{i,n}}}-1\bigr)_{i=1}^{d+1},
 \qquad \mathscr B=\mathcal O[[s,z_1,\ldots,z_{d+1}]].
\]
Here $z_i$ denotes the variable corresponding to $q_{i,n}$. Write
$\lambda_{i,n}$ for the discrete logarithm of the $i$th component
of $\Psi_{Q_n}$, reduced modulo $p^n$. For $i\le d$ this character
is zero on the old local groups. Indeed it is unramified there, with
Frobenius logarithm zero by Lemma~\ref{lem:selectq}.

At $s=\alpha$, $z=0$ the inflated classes $x_h$ give integral
columns $X_{h,n}$ in the kernel of the specialized $M_{Q_n}$.
For all $i$, $A_\alpha(F_{i,n})$ tends to $\lambda\ne1$. Fix a single integer $\ell_0\ge0$ large enough that
\[
 v_{j,i,n}=\frac{p^{\ell_0} y_j(F_{i,n})}{A_\alpha(F_{i,n})-1}
\]
is integral for all sufficiently large $n$. These are local
primitives of $p^{\ell_0} y_j$ at the added primes, since the classes and
coefficients are unramified. Together with the scaled old primitives
they give compact classes. Cupping these classes with degree two
and taking the trace gives linear forms on
$\coker M_{Q_n}(\alpha,0)$. Compose with the projection of the
degree-two free module to obtain integral rows $Y_{j,n}$
annihilating $M_{Q_n}(\alpha,0)$.

\begin{lemma}\label{lem:derivmatrix}
For every $i\le d$ and any lift $\widetilde M_n$ of $M_{Q_n}$ to
$\mathscr B$, there is a unit $u_{i,n}\in\mathcal O^\times$,
independent of $j,h$, such that
\[
 Y_{j,n}\frac{\partial\widetilde M_n}{\partial z_i}(\alpha,0)X_{h,n}
 \equiv u_{i,n}\,p^{\ell_0}\mathcal D(F_{i,n})_{jh}\pmod{p^n}.
\]
\end{lemma}

\begin{proof}
Map $B_{Q_n}$ to $(\mathcal O/p^n)[e]/(e^2)$ by $s\mapsto\alpha$,
$z_i\mapsto e$ and $z_j\mapsto0$ for $j\ne i$.
This respects the relations as $m_{i,n}\ge n$. Write
$M_* = M_{Q_n}(\alpha,0)$ and $M_i=\partial_{z_i}\widetilde M_n(\alpha,0)$.
The differential over this ring is $M_*+eM_i$.
For a column $X$ with $M_*X=0$ we have
\[
 (M_*+eM_i)(X+eX')=e(M_iX+M_*X').
\]
The class of $M_iX$ in the cokernel is therefore the connecting
homomorphism. The second summand disappears against each $Y_{j,n}$.
Changing the lift of the matrix adds a sum of multiples of
$(1+z_k)^{p^{m_{k,n}}}-1$. Its $i$th derivative at zero is a
multiple of $p^{m_{i,n}}$, hence zero modulo $p^n$.
Even under a change of bases $\widetilde M_n\mapsto U\widetilde M_n V$,
the derivative has just the transported value against
$Y_{j,n}U_*^{-1}$ and $V_*^{-1}X_{h,n}$, where stars denote
evaluation at $(\alpha,0)$. The terms differentiating $U$ and
$V$ vanish by $M_*X_{h,n}=0$ and $Y_{j,n}M_*=0$, respectively.

On cochains
the action changes by the factor $1-e\lambda_{i,n}$, giving
$-\lambda_{i,n}\cup x_h$ by the inhomogeneous differential.
Lemma~\ref{lem:models} identifies the two connecting maps.

Pair with the compact lift of $p^{\ell_0}y_j$. By graded commutativity put
$\lambda_{i,n}$ last. In the compact convention
$d(a,b)=(da,-\operatorname{res}a-db)$ the local coordinate of
the lift is minus its primitive. Subtracting $d(p^{\ell_0} l_{jh},0)$
from the compact cup with $x_h$ leaves zero global coordinate and,
at $q_{k,n}$, the local cocycle
\[
               p^{\ell_0} l_{jh}-v_{j,k,n}x_h .
\]
The old terms vanish on cupping with $\lambda_{i,n}$.
At another added prime both classes are unramified, so their cup
is zero by residue cohomological dimension one. At $q_{i,n}$ the
last displayed class is unramified with Frobenius value
$p^{\ell_0}\mathcal D(F_{i,n})_{jh}$. The invariant of its cup with the
logarithm is this value multiplied by a unit. In fact $\mu_{p^n}$
is rational locally, the logarithm is primitive on inertia, and
modulo $p$ the unramified line pairs perfectly with the quotient
by the unramified line by local duality. This fixes a common unit
for all entries, including any sign from the ordering of the cup.
The division defining $v_{j,k,n}$ was made in $E$ before reduction.
A change of the cochain $l_{jh}$ by a global cocycle changes the
local expression by its restriction. The sum of the invariants of its
cup with $\lambda_{i,n}$ vanishes by reciprocity, and only the term
at $q_{i,n}$ can contribute. The paired value is thus independent
of this choice as well.
\end{proof}

\subsection{Passage to a regular local ring}

All limits up to the introduction of $\mathscr R$ below are taken in
compact integral rings. A matrix over $B_{Q_n}$ will be lifted entry
by entry to $\mathscr B$. The relations defining $B_{Q_n}$ tend to
zero in the maximal-ideal topology of $\mathscr B$. Indeed the
valuation of each fixed positive-degree binomial coefficient tends
to infinity. Thus for convergent lifts every fixed finite system of
polynomial identities between the matrices passes to the limit.
The same applies to inclusions of generated submodules when matrices
expressing the generators in terms of the others have been included
in the subsequence.

\begin{lemma}\label{lem:limitcompare}
Along a subsequence the lifts of
$M_{Q_n},N_{Q_n},L_{Q_n},a_{Q_n}$ and representatives of $u_{Q_n}$
converge to $M',N',L',a',u'$ of fixed sizes over $\mathscr B$.
Write a bar for setting all $z_i=0$ and put
$\rho=(1-\lambda^{-1})^{d+1}$. One can arrange that
\begin{enumerate}
\item $M'a'=0$, $L'N'=0$, and $(\bar a')=\rho \mathfrak a_0$ as coordinate
ideals in $\Lambda$.
\item With $P_{C_0}=M_0$ and $P_{W_0}=L_0$, the cokernels of
$\bar M'$ and $\bar L'$ are isomorphic, respectively, to those of
\[
 \begin{pmatrix}
 P_{\kappa} & V(\kappa)\\
 0 & (1-\lambda^{-1})\,1_{d+1}
 \end{pmatrix},
 \qquad \kappa=C_0,W_0,
\]
for some $V(\kappa)$ over $\Lambda$. Under the second isomorphism
$\bar u'$ corresponds to the class of $(u_0,0)$.
\item If $N'$ has a column, its entries generate an ideal containing
a nonzero scalar from $\mathcal O$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Bounds on the matrices.}
Write $k_E$ for the residue field of $\mathcal O$ and
$h=d+1$. For $\kappa=C_0,W_0$, write $\bar\kappa$ for
the residual character (at $s=0$). At every $Q_n$ the residual
character is its inflation, since the auxiliary group is a
$p$-group. The localization sequence over $k_E$ has terms
\[
 H^a_S(k_E(\bar\kappa))
 \longrightarrow H^a_{S\cup Q_n}(k_E(\bar\kappa))
 \longrightarrow
 \bigoplus_{q\in Q_n} H^{a-1}(\mathbb F_q,k_E(\bar\kappa)(-1)).
\]
For $a=1,2$ each summand has dimension at most one, and for $a=0$
the first arrow is an isomorphism. Minimality in
Lemma~\ref{lem:models} therefore gives
\[
 d_{Q_n}\le d_0+h,\qquad f_{Q_n}\le f_0+h,\qquad e_{Q_n}=e_0 .
\]
Pass to a subsequence with all sizes constant. Choose lifts to
$\mathscr B$ of the four matrices or columns in the statement,
and a column $\xi_n$ representing $u_{Q_n}$. By compactness they
can all be taken convergent. The defining relations of $B_{Q_n}$
tend to zero, giving $M'a'=0$ and $L'N'=0$.

\smallskip\noindent
\emph{The augmented column.}
For $\kappa=C_0,W_0$ the sequence $e_{q_{i,n}}(\kappa)$ tends to
$1-\lambda^{-1}$ in $\Lambda$, since $q_{i,n}\to1$ in $\Z_p$
and $\eta(q_{i,n})=\lambda$. Put
$\rho_n=\prod_i e_{q_{i,n}}(C_0)$. By Lemma~\ref{lem:movingloc}
the two columns $\bar a_{Q_n}$ and $\rho_n a_0$ generate the same
coordinate ideal. Thus there exist matrices $R_n,S_n$ over
$\Lambda$ such that
\[
 \bar a_{Q_n}=R_n\rho_n a_0,\qquad \rho_n a_0=S_n\bar a_{Q_n}.
\]
These matrices have bounded sizes. Include them in the subsequence
to obtain both inclusions in the limit, since $\rho_n\to\rho$.

\smallskip\noindent
\emph{Cokernels and the specified element.}
For each $\kappa$ let $P_n$ denote the augmented matrix
$\bar M_{Q_n}$ or $\bar L_{Q_n}$, respectively, and set
\[
 R^\circ_n=
 \begin{pmatrix}
 P_{\kappa}&V_{Q_n}(\kappa)\\
 0&\operatorname{diag}(e_{q_{i,n}}(\kappa))
 \end{pmatrix}.
\]
Top-degree base change and \eqref{eq:movblocks} give an isomorphism
$\coker P_n\to\coker R^\circ_n$. For $\kappa=W_0$ it sends the
class of $\bar\xi_n$ to that of $\binom{\xi_0}{0}$, where
$\xi_0$ is a fixed representative of $u_0$. This is the augmentation
hypothesis and the description of inflation in \eqref{eq:movblocks}.

Lift this isomorphism and its inverse to matrices $U_n,U'_n$
on the free target modules. Since they send the columns of relations
to relations and are inverse modulo the relations, there exist
matrices over $\Lambda$ satisfying
\[
\begin{aligned}
 U_nP_n&=R^\circ_n A_n, & U'_n R^\circ_n&=P_n A'_n,\\
 U'_n U_n-1&=P_n D_n, & U_n U'_n-1&=R^\circ_n D'_n .
\end{aligned}
\]
For $\kappa=W_0$ there is also a column $w_n$ over $\Lambda$ with
\[
 U_n\bar\xi_n-\binom{\xi_0}{0}=R^\circ_n w_n .
\]
The sizes of all these matrices, including $V_{Q_n}(\kappa)$,
are fixed. Pass to a common convergent subsequence in the
corresponding finite product of copies of $\Lambda$. The first two
equalities induce maps of the limiting cokernels, the second two
make them inverse, and the last identifies the class. This argument
requires no exactness assertion for a limit of cokernels.

\smallskip\noindent
\emph{The degree-zero column.}
Finally, choose an inertia element at a prime of $M$ on which
$\eta$ is nontrivial. Its difference $W_Q(g)-1=\eta(g)^{-1}-1$
is independent of $Q$ and nonzero. If $N_{Q_n}$ has a column,
keep an expression for this difference in terms of its entries
as established above. Compactness gives the third assertion.
\end{proof}

Now form
\[
 \mathscr R=E[[s-\alpha,z_1,\ldots,z_{d+1}]],\qquad
 \mathfrak n=(s-\alpha,z_1,\ldots,z_{d+1}) .
\]
The homomorphism $\mathscr B\longrightarrow\mathscr R$ is Taylor
expansion at $(\alpha,0)$. It exists since $|\alpha|_p<1$.
The augmentation of $\mathscr R$ is $\mathcal D_\alpha$.

\begin{proposition}\label{prop:limitminor}
Over $\mathscr R$ the coordinate ideal of $a'$ is the unit ideal
or has height at least two.
\end{proposition}

\begin{proof}
\emph{The tangent maps.}
Take the subsequence in Lemma~\ref{lem:limitcompare} to include
the columns and rows at $(\alpha,0)$ and the units of
Lemma~\ref{lem:derivmatrix}. Evaluation of a power series and of
its first derivatives at that point is continuous from the integral
maximal-ideal topology to the $p$-adic topology. The limiting columns
belong to the kernel of $M'(\alpha,0)$ and the rows annihilate its
image. The cokernel has dimension $\nu$ by
Lemma~\ref{lem:limitcompare}, since $1-\lambda^{-1}$ is nonzero
in $E$ and degree two commutes with specialization. The kernel has
dimension $\nu+1$ by the difference of ranks.

Suppose $\nu>0$. Let $X_h,Y_j,u_i$ be the limits of
$X_{h,n},Y_{j,n},u_{i,n}$. For $i\le d$ the numerators in
$\mathcal D(F_{i,n})$ converge by Lemma~\ref{lem:selectq}, and the
denominators tend to $\lambda-1\ne0$. Thus
\[
  \bigl(Y_j(\partial_{z_i}M')(\alpha,0)X_h\bigr)_{j,h}
  =u_i p^{\ell_0}\mathcal D(g_i).
\]
The right sides form a basis of $\operatorname{Mat}_{\nu,\nu+1}(E)$.
A linear dependence among the $X_h$ or among the $Y_j$ would
give a common right or left annihilator of every such matrix.
Thus the columns form a basis of the kernel and the rows a basis
of the dual of the cokernel.

\smallskip\noindent
\emph{The minors.}
Let $m'$ be the number of rows of $M'$. For $\nu=0$ the
maximal minors generate the unit ideal. For $\nu>0$, after
constant changes of basis, write
\[
 M'=\begin{pmatrix}U&V\\ W&Z\end{pmatrix},
 \qquad M'(\alpha,0)=\begin{pmatrix}1_{m'-\nu}&0\\0&0\end{pmatrix}.
\]
Eliminating $U$ leaves $G=Z-WU^{-1}V$ of size $\nu\times(\nu+1)$.
Since $W,V$ vanish at the point, $G\equiv Z\bmod\mathfrak n^2$.
Its derivatives there are therefore the maps from kernel to
cokernel just computed, up to the chosen changes of bases.
The $d$ entries of $G$, together with $s-\alpha$ and $z_{d+1}$,
form formal coordinates by the invertible linear term criterion.
Consequently
$I_{m'}(M')=I_\nu(G)$ has height at least two. For example the
determinants on the first and the last $\nu$ columns have relatively
prime initial forms in these coordinates. Each is a generic
determinant, irreducible since its zero set is the closure of the
rank $\nu-1$ matrices over an algebraic closure, with a smooth point
of rank $\nu-1$. Thus a common nonunit divisor of the series would
give a common nonconstant divisor of the initial forms.

\smallskip\noindent
\emph{The cyclotomic class.}
Return to arbitrary $\nu$. Let $v$ be the column of signed
maximal minors of $M'$ in its original bases,
with entry $(-1)^{j-1}$ times the determinant omitting column $j$.
Expansion along a repeated row gives $M'v=0$. It spans
the kernel over the fraction field. Since $\mathscr R$ is factorial
and no height-one prime contains all its entries, $M'a'=0$ gives
$a'=f v$ with $f\in\mathscr R$. At $z=0$ the two ideals of
coordinates over $\mathcal D_\alpha$ are
\[
  (\bar a')=\mathfrak a_0\mathcal D_\alpha,\qquad
  (\bar v)=I_{d_0}(M_0)\mathcal D_\alpha .
\]
For the second identity use the zeroth Fitting ideal of the
cokernel in Lemma~\ref{lem:limitcompare}, whose extra diagonal
is invertible here. The first identity uses $\rho\ne0$ in the
same lemma. By Lemma~\ref{lem:oldmatrix} the two ideals are equal
and nonzero. Hence $\bar f$ and therefore $f$ are units.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:variation}]
Work first at the chosen $\alpha$. Over $\mathscr R$ a column
$N'$, if present, splits off by Lemma~\ref{lem:limitcompare}.
As $L'N'=0$, the cokernel $\mathscr F$ of $L'$ has a square
presentation. Its determinant restricts at $z=0$ to a nonzero
series in $\mathcal D_\alpha$ since the augmented cokernel is
$F_0\otimes_\Lambda\mathcal D_\alpha$, a torsion module. In
particular no $z_i$ divides the determinant. The square presentation
is injective on the left. Every associated prime of $\mathscr F$
has height one, since localizing this resolution at an associated
prime gives depth zero and projective dimension at most one over a
regular local ring, and the determinant excludes the generic point.

We specify the factors of \eqref{eq:varann} that will pass to
the limit. At $q_{d+1,n}$ an inertia lift realizing $t_{q_{d+1,n}}$
has $D$-value $1+z_{d+1}$. Hence $H_D$ contains $z_{d+1}$, as
$2$ is a unit. For $C_p$ use the following three elements.
Take an inertia element mapping to $1+p$ and another mapping
to a generator $\omega_0$ of the Teichm\"uller group, and take a
lift of arithmetic Frobenius at $p$ with $\varepsilon=1$. Their
$D$-values minus one are
\[
 \frac{1+s}{1+p}-1,\qquad
 \omega_0^{i-1}-1,\qquad
 \eta(p)\prod_{j=1}^{d+1}(1+z_j)^{b_{j,n}}-1 ,
\]
where $b_{j,n}$ lifts the discrete logarithm of $p$ in the $j$th
Sylow group to $\mathbf Z_p$. The last logarithm $b_{d+1,n}$ is
a unit by the last condition of Lemma~\ref{lem:selectq}. Take
a subsequence on which all logarithms converge. Their binomial
series converge in $\mathscr B$. In $\mathscr R$ the limiting
ideal $I_p$ generated by these three elements is the unit ideal
unless the constant terms vanish. In the latter case the first
and last have independent linear terms, in $s-\alpha$ and the
auxiliary variables, respectively. Thus $I_p$ has height at
least two when proper.

Write $\gamma_{1,n},\gamma_{2,n},\gamma_{3,n}$ for the three
elements above and $\gamma_n^J$ for the corresponding monomial
with multi-index $J$. For each $|J|=k$ and each entry $(a_{Q_n})_t$
take a column $w_{J,t,n}$ over $B_{Q_n}$ such that
\[
 L_{Q_n} w_{J,t,n}=
 b \left(\prod_j z_j\right)^k z_{d+1}
      \gamma_n^J (a_{Q_n})_t\,\xi_n .
\]
Such columns exist by \eqref{eq:varann}. Their number and sizes
are bounded, so we may take a further subsequence on which all
their lifts converge. Pass to the limit over $\mathscr B$, then
extend scalars to $\mathscr R$, where $b$ is a unit. This gives
\[
 \left(\prod_j z_j\right)^k z_{d+1}\, I_p^k (a')\,u'=0
 \qquad\text{in }\mathscr F .
\]
No associated prime of $\mathscr F$ contains the annihilating ideal,
by the determinant test and Proposition~\ref{prop:limitminor}.
Prime avoidance gives a non-zero-divisor on $\mathscr F$ in that
ideal. Hence $u'=0$.

Set $z=0$ in this equality. The block isomorphism of
Lemma~\ref{lem:limitcompare} identifies the resulting class with
$(u_0,0)$, and the extra diagonal is invertible in
$\mathcal D_\alpha$. Therefore
$u_0=0$ in $F_0\otimes_\Lambda\mathcal D_\alpha$.
This is vanishing on the entire generalized eigenspace, since
completion preserves every quotient by $(s-\alpha)^j$. Repeat
the argument at each eigenvalue. Their generalized eigenspaces
exhaust $F_0[1/p]$ after the finite field extension, which proves
the assertion by faithful scalar extension.
\end{proof}

\subsection{The case of a one-dimensional cokernel}

\begin{remark}
Suppose $\nu=1$. There are two primes for the tangent maps and a
third for the local condition at $p$. Put $t=s-\alpha$.
After eliminating $U$ as above the first presentation is a row
$(x,y)$ over $\mathscr R=E[[t,z_1,z_2,z_3]]$. The two derivative
pairings say precisely that
\[
 \det\begin{pmatrix}
 \partial_{z_1}x&\partial_{z_1}y\\
 \partial_{z_2}x&\partial_{z_2}y
 \end{pmatrix}(\alpha,0)\ne0.
\]
Thus $\mathscr R=E[[t,x,y,z_3]]$. Augmentation still means
$z_1=z_2=z_3=0$. It need not set $x,y$ equal to zero.
Write $(a_1,a_2)^t$ for the remaining coordinates of the cyclotomic
class. The relation $xa_1+ya_2=0$ implies $x\mid a_2$ by reducing
modulo $x$, so $(a_1,a_2)=f(-y,x)$ for $f\in\mathscr R$.
By Lemmas~\ref{lem:oldmatrix} and~\ref{lem:limitcompare} we have
\[
 (\bar x,\bar y)=(t^j)=(\bar a_1,\bar a_2)
   =(\bar f t^j)\quad\text{in }E[[t]]
\]
for some finite $j\ge1$. It follows that $f$ is a unit.

Let $D_*$ be the determinant of the square presentation of
$\mathscr F$, and write $\bar D_*=t^e$ times a unit. No $z_i$
divides $D_*$. If $I_p$ is proper, it has two generators with
independent linear terms. Thus both $I_p$ and $(x,y)$ avoid every
prime divisor of $D_*$. In each of these ideals choose an element
coprime to $D_*$ by prime avoidance, say $a$ and $b_*$,
respectively. Then
$w=(z_1z_2z_3)^k z_3 a^k b_*$ is coprime to $D_*$ and kills
$u'$. If $P$ is the square matrix and $\xi$ represents $u'$,
write $w\xi=P v_*$. Multiplication by the adjugate shows that
$D_*$ divides every entry of $\operatorname{adj}(P)\xi$.
Hence $\xi=P(\operatorname{adj}(P)\xi/D_*)$. Augmentation gives
the vanishing of the specified class in the entire cokernel over
$E[[t]]$, without replacing $t^e$ by $t$.
\end{remark}

\begin{remark}
The integral augmentation and annihilation relations alone would
allow nonzero specializations for general matrices. For example,
over each $B_Q$ take
\[
 (s,0),\qquad \binom{0}{s},\qquad (s^e),\qquad
 u_Q=s^{e-1}\bmod s^e,\quad e\ge1
\]
as row, kernel column, square matrix and class, respectively.
The entries of the column generate the ideal of maximal minors,
which kills $u_Q$. The matrices and the class are compatible
under every augmentation. Nevertheless $u_0$ remains nonzero
after inverting $p$. Here all auxiliary derivatives of the row
vanish, and $(s)$ is an associated prime of the second cokernel
over the limiting regular local ring at $s=0$. The basis of
derivatives constructed above rules out this example.
\end{remark}

\section{Descent and the two identities}\label{sec:end}

\subsection{Evaluation of the fixed tame character}

We apply the arithmetic criterion to both differences of
Definition~\ref{def:errors}. For $u_m(g)$ take the image of a
single $g\in G_{\Q}$ at every level.

\begin{lemma}\label{lem:specerrors}
Let $\theta=\eta\omega^i$ be even, where $\eta$ has conductor
$M>1$ prime to $p$. With $Q,B_Q,F_Q$ as in
\S\ref{sec:variation}, evaluation of either difference defines
$w_Q\in F_Q$. One has
\[
 \operatorname{aug}_Q w_Q=\operatorname{inf} w_0,\qquad
 b\Bigl(\prod_{q\in Q} z_q\Bigr)^2 H_D C_p^2\mathfrak a_Q w_Q=0
\]
for a nonzero $b\in\OO$ independent of $Q$. The second relation
also holds for $Q=\varnothing$.
\end{lemma}
\begin{proof}
Write $\eta=\eta'\eta_p$ according to the prime-to-$p$ and
$p$-parts of its order, and put $\Delta_M=((\Z/M)^\times)_p$.
At tame level $M\prod_{q\in Q}q$ take the component for
$\eta'\omega^i$ and the trivial prime-to-$p$ auxiliary character.
After coefficient extension the homomorphism to use is
\[
 \OO[\Delta_M\times\Delta_Q][[s]]\longrightarrow
 B_Q,\qquad [a,b']\longmapsto\eta_p(a)[b'] .
\]
The characters on the target are $C_Q,W_Q$ of
\S\ref{sec:variation}. By Lemma~\ref{lem:models}, extension
of scalars in degree two is the cokernel of the specialized last
matrix, hence gives $F_Q$. We take the image of the difference
itself. We do not require a base change isomorphism for homology
or for a kernel. The normalized Kummer cocycle maps term by
term to the cocycle defining $\mathfrak a_Q$, by its normalization
at $c$. The ideals $H_D$ and $C_p$ specialize by their generators.
Projecting away the factors in $Q$ commutes with the displayed
homomorphism. Proposition~\ref{prop:transport} and
Lemma~\ref{lem:enlarge} give the first equality, in cohomology
with $Q$ still inverted.

Choose $d$ with $\eta(d)\ne1$ and extend it by $1$ at $p$ and
the auxiliary primes. In Theorem~\ref{thm:wind} the image of
$z_*^2$ is $(\eta(d)-1)^2$. For $l\mid M$ with $\eta'|_{I_l}=1$,
the chosen generator $\tau_l$ has $\eta(\tau_l)\ne1$ by
primitivity. Consequently we may take
\[
 b=(\eta(d)-1)^2
       \prod_{\substack{l\mid M\\\eta'|_{I_l}=1}}(\eta(\tau_l)-1).
\]
The remaining factors of $Z_0$ are $z_q$ times units. Multiplying
by the extra $z_q$ and, for the global coordinate, by $C_p$,
gives the second assertion. At no stage have we divided by the
order of $\Delta_M$.
\end{proof}

\subsection{The case of disjoint support}

The next result uses no derivative calculation. We state it for
the two differences, which take values in the group with the
tame primes inverted.

\begin{proposition}\label{prop:oneprime}
Under the hypotheses of Lemma~\ref{lem:specerrors}, let
$|\alpha|_p<1$. If $H^2_S(E(C_\alpha))=0$, then
$w_0\otimes 1=0$ in $F_0\otimes_\Lambda\mathcal D_\alpha$.
If the characteristic-zero supports of
$H^2_S(\Lambda(C_0))$ and $F_0$ are disjoint, then
$w_0=0$ in $F_0[1/p]$.
\end{proposition}
\begin{proof}
It suffices to treat an eigenvalue of $s$ on $F_0[1/p]$.
Lemma~\ref{lem:oldmatrix} gives
$\mathfrak a_0\mathcal D_\alpha=\mathcal D_\alpha$.
If $D_\alpha^2\ne1$ and $D_\alpha|_{G_p}\ne1$, each of
$H_D$ and $C_p$ contains an element nonvanishing at $\alpha$.
Apply Lemma~\ref{lem:specerrors} with $Q=\varnothing$.

In the remaining cases take just the last prime $q_n$ of
Lemma~\ref{lem:selectq}. Write $z$ for the extra variable.
By Lemma~\ref{lem:limitcompare}, over $E[[s-\alpha,z]]$ the
limiting cyclotomic column generates the unit ideal. The second
cokernel has a square presentation $L$ after splitting off the
column of degree zero if present. Its determinant $f$ satisfies
$f(s,0)\ne0$ since the additional local factor specializes to
$1-\lambda^{-1}\ne0$ and $F_0$ is torsion. Hence $z$ acts
injectively on $\coker L$. Indeed $L$ modulo $z$ is injective
by its determinant, so a relation $zx=Ly$ forces $y=zy'$.

An inertia generator at $q_n$ gives $z$ in the limiting $H_D$,
up to a unit. In the limiting $C_p$ we have the three elements
\[
 (1+s)/(1+p)-1,\qquad \omega_0^{i-1}-1,\qquad \eta(p)(1+z)^a-1
\]
where $\omega_0$ generates $\mu_{p-1}$ and $a\in\Z_p^\times$
by the choice of $q_n$ and passage to a subsequence.
If the ideal is proper, then $\eta(p)=1$, so it contains $z$.
Retain along the subsequence the columns expressing the products
in Lemma~\ref{lem:specerrors} as images of the last differential,
using the chosen inertia element and the squares of the three
elements at $p$. The limit class is then killed by $z^5$
and hence is zero. Its specialization is the specified class
$w_0\otimes 1$ by Lemma~\ref{lem:limitcompare}. The last
assertion follows by decomposition into generalized eigenspaces.
\end{proof}

\begin{example}
Take $p=5$, $M=11$, $\eta$ the character of
$K=\Q(\sqrt{-11})$, $i=1$ and $\alpha=5$. Then
$C_\alpha=D_\alpha=\eta$ and $W_\alpha=\varepsilon\eta$.
Both $H_D$ and $C_p$ vanish at $\alpha$, since $5$ splits in $K$.
Nevertheless
\[
 H^2_S(E(\eta))=0,\qquad
 \dim_E H^2_S(E(\varepsilon\eta))=1 .
\]
Indeed class field theory identifies the rational continuous
additive characters unramified outside $S$ over $K$ with the
dual of the local units at the two primes over $5$ after tensoring
with $E$. The global unit group is finite and the extra local
units at $11$ have no rational $5$-part. The minus dimension is
one, giving the first equality by the Euler characteristic.
For the second equality use the Kummer sequence. The two local
invariants at $5$ have a one-dimensional anti-invariant part,
and the place over $11$ is fixed. Thus disjointness at this
point does not justify cancelling the two local factors.
\end{example}

\subsection{Descent to the original level}

\begin{proposition}\label{prop:vanish}
At every level $m\geq5$ one has
\[
             u_m(g)=0\quad(g\in G_{\Q}),\qquad v_m=0
                   \quad\text{in }F^o_m .
\]
\end{proposition}
\begin{proof}
Take inverse limits at fixed tame level using
Proposition~\ref{prop:transport}. In what follows $w$ denotes
either difference in Definition~\ref{def:errors}, with one fixed
$g$ in the global case. When the tame level varies we use that
same $g$. First keep the full integral ring in the tame direction.

\smallskip\noindent
\emph{Nontrivial primitive tame character.}
For each nontrivial primitive tame character use
Lemma~\ref{lem:specerrors}. At an eigenvalue outside the common
support Proposition~\ref{prop:oneprime} suffices. In general
Theorem~\ref{thm:variation} applies with $k=2$ and gives the
vanishing of $w_0$ after inverting $p$.

\smallskip\noindent
\emph{Trivial tame conductor.}
For $i=0,2$ the group vanishes by Lemma~\ref{lem:structure}.
Otherwise $i$ is even and $\overline W\ne1$. For each $a\ge1$
take a prime $q\equiv1\bmod p^a$ and at level $q$ retain its
Sylow group $\Delta_q$ and take the trivial character on the
complement. Every nontrivial character of $\Delta_q$ has conductor
$q$. The first step and integral torsion-freeness show that $w_q$
is invariant under $\Delta_q$. By Lemma~\ref{lem:structure} the
module is free over $\OO[\Delta_q]$. Thus $w_q$ is a group norm,
so its augmentation is divisible by $|\Delta_q|$ in the
degree-two group with $q$ inverted.

The map from the pure group into that group is injective with
$p$-torsion-free cokernel. Indeed the localization proof of
Lemma~\ref{lem:movingloc} gives cokernel
$\OO[[s]]/(1-W(F_q)/q)$ on this component. The series is
nonzero modulo the uniformizer. To see this, the exponent of
$1+s$ is a nonzero $p$-adic integer since $q$ is not a root of
unity in $\Z_p^\times$. If the exponent has valuation $j$, the
first nonconstant term of the reduced power occurs at degree $p^j$.
Regularity modulo the uniformizer gives the assertion by reduction
of the defining sequence. Proposition~\ref{prop:transport} now
implies that the pure difference is divisible by $p^a$ in the
pure group. Its vanishing follows by separatedness, since $a$
is arbitrary. All modular levels in this step may be taken
cofinally with $p^r\geq5$.

\smallskip\noindent
\emph{Arbitrary tame level.}
Invert $p$ at the fixed tame level and split only the finite
characters. If a tame character has smaller conductor, project
successively to that conductor, first reducing exponents of the
primes already present. The projection on the given character
is computed in cohomology with the original set of places by
Lemma~\ref{lem:models}. By Proposition~\ref{prop:transport} it
is the image of the lower difference under enlargement of this set,
hence zero by the first two steps. This proves rational vanishing
on every finite character. Apply Lemma~\ref{lem:structure} to the
original full integral group to return to integral coefficients.

At finite wild depth the coordinates in the tower have the prescribed
projections by Proposition~\ref{prop:transport} and
Lemma~\ref{lem:enlarge}. If $m=M$ is prime to $p$, first work at $Mp$
and then apply Proposition~\ref{prop:transport} for $q=p$.
In this last projection the set of places stays fixed.
\end{proof}

\subsection{Restoring the tame primes}
We still have to relate a compact class on $V_S$ to a connecting
map on $X$. Knowledge of a global cocycle without its local
coordinate at $p$ would generally be insufficient here.

\begin{lemma}\label{lem:glue}
Let $A=B(1)$, where $B$ is a finite $R$-module with trivial
Galois action before twisting. Let
$0\to A\to\mathcal V\to E_m\to0$ on $V_S$ be split over each
$G_v$ at finite places of $S$, with chosen retractions $r_v$.
The connecting map on $H^2(X,j_*E_m)$ formed using only $r_p$
after applying $j_*$ equals the restriction of the all-places
connecting map on $H^2_S(E_m)$ using all $r_v$.
\end{lemma}
\begin{proof}
Write $C_q(A)=R\Gamma(k_q,A)$ for $q\mid M$, where $k_q$
is the residue field of $\Q_q$. Use as an intermediate complex
the fibre of
\[
 \begin{split}
 R\Gamma(V_S,\mathcal V)\oplus\bigoplus_{q\mid M} C_q(A)
 &\longrightarrow R\Gamma(\Q_p,A)\oplus
                              \bigoplus_{q\mid M}R\Gamma(\Q_q,A),\\
 (x,(a_q)_q)&\longmapsto
 \left(r_p\res_p x,(r_q\res_q x-\operatorname{inf}a_q)_q\right).
 \end{split}
\]
It is in a triangle with quotient $R\Gamma(V_S,E_m)$. On the
kernel the fibre is $R\Gamma_c(X,A)$, since $A$ is unramified
away from $p$. More explicitly the square with upper row
$R\Gamma(X,A)\to R\Gamma(V_S,A)$ and lower row
$\bigoplus C_q(A)\to\bigoplus R\Gamma(\Q_q,A)$ is homotopy
cartesian. Excision identifies the fibres of these rows with
the same cohomology with supports, using the henselian local
schemes. Taking the remaining fibre at $p$ gives the stated kernel.

The all-places fibre maps to the intermediate one by inserting
$a_q=0$. This induces the identity on the quotient and extension
by zero on the compact term. For the fibre over $X$, use restriction
on the global term and take $a_q$ to be the image of the closed
stalk under $r_q^{I_q}$. Indeed, writing $s_q$ for the chosen
section, the stalk calculation is
\[
 \mathcal V^{I_q}= A\oplus s_q(E_m^{I_q}),\qquad
 r_q^{I_q}(x+s_q(y))=x .
\]
The splitting is $G_q$-equivariant. On the henselian scheme
$j_*\mathcal V$ is thus the direct sum of the unramified sheaf $A$
and $j_*E_m$. After projection to $A$, restriction to the punctured
scheme agrees with inflation from the closed point by henselian
invariance. This supplies the homotopy for the displayed fibre.
The resulting morphism is the excision identification on the compact
term and restriction on the quotient. Extension by zero preserves
trace. Naturality of the two connecting morphisms gives the assertion
with the sign of Lemma~\ref{lem:trace}.
\end{proof}

\begin{lemma}\label{lem:push}
Let $\phi:P\to F_m^o$ be $\varpi_m$ followed by the inclusion
in \eqref{eq:arith}. If both differences of
Definition~\ref{def:errors} vanish at $m$, then
$\varpi_m\Upsilon_m=1$.
\end{lemma}
\begin{proof}
Push out $\mathcal E_t$ along $\phi$ before applying the Tate
twist. In the coordinates of \S\ref{sec:onto} the map and the
new action are
\[
 (x,a)\longmapsto(\phi x,a),\qquad
 g(y,a)=(y+\delta(g)b_{\ar,m}(g)a,\delta(g)a).
\]
Here $\phi\beta_m=b_{\ar,m}$ as normalized cocycles.
Put $h_v=h_{\ar,m,v}$ from Proposition~\ref{prop:pair}.
At every finite $v\in S$, $g\in G_v$, we have
\[
 \begin{aligned}
 b_{\ar,m}(g)&=(1-D(g))h_v,\\
 g(ah_v,a)&=(ah_v+(\delta(g)-1)ah_v,\delta(g)a)
             =(\delta(g)ah_v,\delta(g)a).
 \end{aligned}
\]
Thus $s_v(a)=(ah_v,a)$ is a local section, with retraction
$r'_v(y,a)=y-ah_v$. At $p$ the second vanishing gives
$r'_p(\phi x,a)=\phi(x-ah_m)$.
For each $q\mid M$ the map of inertia invariants has exact rows
\[
\begin{array}{ccccccccc}
0&\to&P&\to&\mathcal E_t^{I_q}&\to&R(\delta)^{I_q}&\to&0\\
 &&\downarrow\phi&&\downarrow&&\Vert\\
0&\to&F_m^o&\to& F_m^o\oplus s_q(R(\delta)^{I_q})
                       &\to&R(\delta)^{I_q}&\to&0.
\end{array}
\]
The upper row uses Lemma~\ref{lem:inertia}, the lower one the
section just computed. These are exactly the stalks needed for
$j_*$, also after twisting by $(1)$. Thus we have a morphism of
the triangles of Definition~\ref{def:Ut}. No commutation of
$j_*$ with pushouts is required.

By Lemma~\ref{lem:trace} the all-places connecting map of the
new sequence is the identity on $F_m^o$. Lemma~\ref{lem:glue}
therefore identifies $\phi\Upsilon_m$ with the inclusion
$Y_m\hookrightarrow F_m^o$. Its injectivity gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Proposition~\ref{prop:vanish} and Lemma~\ref{lem:push}.
For $x\in P_m$ choose $y$ with $x=\Upsilon_m y$ by
Proposition~\ref{prop:norm}. Then
$\Upsilon_m\varpi_m x=\Upsilon_m\varpi_m\Upsilon_m y=x$.
All the constructions are $R_m$-linear.
\end{proof}

\begin{corollary}
The maps $\varpi_m$ and $\Upsilon_m$ commute with the
transitions of Lemma~\ref{lem:level}. They induce
mutually inverse maps over $R_\infty$ in the cyclotomic tower.
At any one level the integral plus group $Y_m$ is generated by
the images of absolute combinations of the indicated Steinberg
symbols.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:main} we may compose the forward transition
on both sides with the respective inverses and then take inverse
limits. The final assertion is
surjectivity of $\varpi_m$ and Lemma~\ref{lem:abs} together with the relative symbol presentation.
\end{proof}

\section{Cyclotomic symbols and class groups}\label{sec:applications}

We use only the surjectivity of $\varpi_m$, which follows from
the first identity in Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:generation}
Let $r\ge1$, $m=p^r\ge5$, $F_r=\Q(\zeta_m)$ and
$A_r=\OO_{F_r}[1/p]$. Then
$(K_2(A_r)\otimes\Z_p)^+$ is generated over $\Z_p$ by
\[
 e^+\{1-\zeta_m^a,1-\zeta_m^b\},\qquad
 a,b\in(\Z/m)^\times,\qquad e^+=(1+c)/2.
\]
\end{corollary}
\begin{proof}
Localization at the unique prime above $p$ preserves the $p$-part
of $K_2$, since $K_2(\F_p)=0$ and $p\nmid|\F_p^\times|$.
Lift a class to $P_m$ and write the image of an absolute
representative in relative homology as a sum of the Manin symbols
of \S\ref{sec:relsym}. This gives the asserted symbols with nonzero
indices modulo $m$. For $p\nmid a$ and $0\le j<r$ use
\[
 1-\zeta_m^{p^ja}
        =\prod_{t=0}^{p^j-1}(1-\zeta_m^{a+t p^{r-j}}).
\]
Every exponent on the right is prime to $p$. Apply bilinearity
in both entries.
\end{proof}

\begin{corollary}[McCallum--Sharifi, {\cite[Conjecture~5.3]{MCSh}}]

Suppose that $p$ satisfies Vandiver's conjecture.
For $A=\Z[\zeta_p,1/p]$
the natural homomorphism
\[
 K_2^M(A)\otimes\Z_p\longrightarrow K_2(A)\otimes\Z_p
\]
from Milnor to Quillen $K$-theory is surjective.
\end{corollary}
\begin{proof}
Put $F=\Q(\zeta_p)$. By Tate's comparison, cohomological
dimension two and the Kummer sequence,
\[
 K_2(A)/p \simeq H^2_{\et}(A,\mu_p^{\otimes 2})
 \simeq (\Cl(F)/p)\otimes_{\F_p}\mu_p.
\]
Indeed the sole prime above $p$ is principal and
$\operatorname{Br}(A)[p]=0$ by the sum of local invariants.
Thus the minus part on the left vanishes by Vandiver, since
the twist interchanges signs. The same holds integrally on the
$p$-part by finiteness. For $p=3$ the class number is one.
For $p\ge5$ apply Corollary~\ref{cor:generation}. Both entries
in each symbol are units of $A$, and the image of Milnor $K_2$
is stable under $e^+$ after tensoring with $\Z_p$.
\end{proof}

\begin{corollary}[Tame conductor]
Under the hypotheses of \cite[\S6.1]{FK}, the generation
assertion of \cite[Conjecture~7.1.8]{FK} holds at every level
$Mp^r$ with $r\ge1$.
\end{corollary}
\begin{proof}
We use the notation of \cite[\S\S7.1.8--10]{FK}, replacing
their $N$ by $M$. Let $m=Mp^r$. On arithmetic classes take
$\theta$ for the action by $\sigma_d$ and on homology use
the inverse diamond. As $p\nmid\varphi(M)$, the finite character
projection is exact. At each $q\mid M$, inertia fixes the
places above $q$ and acts trivially on their residue groups.
Primitivity makes the restriction of $\theta$ to this inertia
nontrivial. The residue terms in localization therefore vanish
after projection. Hence the projected target identifies with
$H^2_{\et}(\Z[\zeta_m,1/Mp],\Z_p(2))_\theta$.
By Theorem~\ref{thm:main} every such class lifts to the
Eisenstein quotient of absolute homology. Expressing the lift
by relative symbols gives the projected symbols with $a,b\ne0\bmod m$ and $\gcd(a,b,m)=1$.
For the class group formulation the character after removing
a twist is $\theta\omega^{-1}$, as in \cite[\S7.1.9]{FK}.
The implication via the tower is due to Fukaya and Kato
\cite[\S7.1.10]{FK}. Their Theorem~7.2.8 already gives
generation under either of the hypotheses there.
\end{proof}

\begin{example}
Let $p=3$, $M=239$ or $971$, and let $\eta$ correspond to
$K=\Q(\sqrt{-M})$. Write $\theta=\eta\omega$. Then
\[
 \dim_{\F_3}(Y_{3M}/3)_\theta=2 .
\]
By Theorem~\ref{thm:main} the same holds for
$(P_{3M}/3)_\theta$. Both examples have $\eta(3)=1$.
\end{example}
\begin{proof}
Put $F=\Q(\zeta_{3M})$. The $\theta$-part of the residue term
at $M$ vanishes by inertia. The Kummer sequence for $F$
with $3M$ inverted computes the dimension as the sum of the
$\eta$-dimensions of the class group modulo $3$ with these
places removed and the $3$-torsion in the Brauer group of
the same ring. Here we have removed one twist, and
$3\nmid[F:\Q]$ so projection is exact. By restriction and norm
we may compute the former term over $K$. The class number is
$15$ in both cases. Indeed the positive definite reduced forms
of discriminant $-M$, besides the principal form, occur in
inverse pairs. For positive middle coefficient their leading
coefficients with multiplicity are
\[
 \begin{array}{c|rrrrrrr}
 239 & 2&3&4&5&6&6&8\\
 971 & 3&5&7&9&13&15&15 .
 \end{array}
\]
This follows by listing $0<b\le a\le\sqrt{M/3}$ with
$(b^2+M)/(4a)$ integral and at least $a$.
The ramified prime has class of order dividing two. The elements
$2+\sqrt{-239}$ and $(1+\sqrt{-971})/2$ have norm $3^5$
and trace prime to three. Hence neither prime over three
contributes to the $3$-class group. Complex conjugation acts by
inversion, giving dimension one. For the Brauer term the two
primes of $K$ over three contribute a single anti-invariant
line, and the ramified prime contributes none. Equivalently, the
permutation representation on places of $F$ over three contains
$\eta$ once, and the sum of invariants has trivial character.
\end{proof}

\appendix
\section{The Galois orbit of the ordinary submodule}\label{app:geom}

We prove Theorem~\ref{thm:orbit}. We use the notation and
the point model of \S\ref{sec:geomorbit} throughout.
We first control the ordinary lattice, then exclude a
nonzero quotient of the reduction by the orbit using
a constant torsor on the modular curve.

\subsection{Trace and wild diamonds}

\begin{lemma}\label{lem:geomwild}
Suppose $s\ge r\ge1$ and $Mp^r\ge5$. Put
$D_{sr}=(1+p^r\mathbf Z_p)/(1+p^s\mathbf Z_p)$.
The first degeneracy induces an isomorphism
$(\mathscr T_s)_{D_{sr}}\simeq\mathscr T_r$.
\end{lemma}

\begin{proof}
We recall the trace calculation of \cite[Lemmas 1.2.10, 1.2.12
and Corollary 1.2.11]{GOhta99}, including the boundary at $3$.
Write $\Gamma_j=\Gamma_1(Mp^j)$ and
$\Phi=\Gamma_r\cap\Gamma_0(p^s)$. The covering of open curves
from $\Gamma_s$ to $\Phi$ is a torsor for $D_{sr}$, since the
groups are torsion-free. Restriction on $H_c^1$ with coefficients
$\mathbf Q_p/\mathbf Z_p$ identifies the lower group with the
invariants. In the covering spectral sequence the only possible
outer terms in degree one come from $H_c^0$, which is zero.
Duality identifies corestriction on $H^1(1)$ with passage to
coinvariants. We can compute this on relative homology for the
pair consisting of the compact curve and its cusps. The branches
$z\mapsto(z+j)/p$, $0\le j<p$, project bijectively to the lower
branches, so that the trace commutes with the ordinary projectors.

For $a=s-r$, let $f,g$ be the maps from the intermediate curve
to level $r$ given by $z$ and $p^az$. On relative homology,
writing $g^*$ for transfer, the two composites $f_*g^*$ and
$g^*f_*$ are $U_p^a$ at their respective levels. In fact
$\operatorname{diag}(p^a,1)\Phi\operatorname{diag}(p^{-a},1)$
inside $\Gamma_r$ is given by divisibility of the upper right entry
by $p^a$. Translations modulo $p^a$ represent the cosets, since
the upper left entry is a unit at $p$. Thus on either side the
lifts and projections give the paths $(z+j)/p^a$,
$0\le j<p^a$. Transfer can be computed on the interiors of paths
and extended to the ends. The composites become invertible on
ordinary parts. This proves the assertion for relative homology.

At level $Mp^s$ the cusp of a primitive column $(u,v)^t$ is
specified by $v\bmod Mp^s$ and $u\bmod (v,Mp^s)$, up to
simultaneous sign. Indeed reduction modulo $Mp^s$ identifies the
cusp classes with the orbits of upper unitriangular matrices on
primitive columns up to sign. The $U_p$-branches are the primitive
representatives of $(u+jv,pv)^t$. On the submodule generated by
$p\mid v$, the valuation of the lower entry increases until it
reaches $s$, after which the $p$ branches give the same cusp.
The operator is therefore topologically nilpotent on this
submodule. If $p\nmid v$, just one branch survives modulo it,
given by $p\mid u+jv$. On cusp parameters this is the permutation
$(u,v)\mapsto(u/p,v)$, with division modulo $(v,Mp^s)$.
The degree quotient has eigenvalue $p$. Hence the ordinary
degree-zero cusp module identifies with the permutation module
on the $p$-unit lower entries with their upper parameters.
The wild action is free there, even modulo sign since $p$ is odd,
and the orbits are precisely the lower labels. Its coinvariants
are the lower ordinary boundary. Its freeness over
$\mathbf Z_p[D_{sr}]$ gives exactness on taking coinvariants of
the sequence from absolute to relative homology to this boundary.
The result follows. All traces used on compact homology are
defined over $\mathbf Q$ and commute with the other Hecke
operators, as one also sees on the chains by the corresponding
double cosets.
\end{proof}

\begin{lemma}\label{lem:geomsmall}
At $p=3$ and $M=1,2,4$ the compact ordinary homology is zero
whenever $r\ge1$ and $Mp^r\ge5$.
\end{lemma}
\begin{proof}
For $M=1,2,4$ the least admissible levels are $9,6,12$,
respectively. In this order the indices in $\mathrm{PSL}_2(\Z)$
are $36,12,48$ and the numbers of cusps are $8,4,10$.
The genus formula gives genus zero in all three cases.
By Lemma~\ref{lem:geomwild} the coinvariants at the least
admissible depth therefore vanish. The augmentation ideal of
the finite wild group lies in the Jacobson radical of its
$\Z_3$-group ring. Nakayama's lemma gives the assertion.
\end{proof}

\subsection{The ordinary filtration}

\begin{lemma}\label{lem:geomfiltration}
For $r\ge0$ the ordinary filtration exists on the integral
lattice. If $r>0$, let $\lambda_p$ be the unramified character
taking arithmetic Frobenius to $U_p$. Then $G_{\Q_p}$ acts by
$\lambda_p$ on the quotient and by $\mathfrak d\lambda_p^{-1}$
on the submodule.
\end{lemma}
\begin{proof}
We construct the filtration in characteristic zero and then
intersect with the lattice. We use the same argument for all
odd $p$. Under Poincar\'e duality the transpose Hecke action
on $H^1_{\et}(1)$ of the point curve corresponds to the action
on covariant homology. In particular pullback by the inverse
diamond corresponds to pushforward by the diamond.

Over $\overline{\Q}_p$ apply the oldform decomposition
\cite[\S\S6.2--6.3, \S12.5]{GDI} to the Tate module. On the
copies of a weight-two newform $f$ of conductor $L$ the determinant
is $\varepsilon$ times its nebentype, that is, $\mathfrak d$.
If $p\nmid L$ and $r>0$, the nonzero roots on its $p$-translates
are the roots of
$X^2-a_p(f)X+p\langle p\rangle_f$,
where the diamond is taken at level $L$. If $p\mid L$, the only
possible nonzero root is $a_p(f)$, with multiplicity one in the
$p$-degeneracy polynomial. This follows by applying $U_p$ to
$f(p^jz)$ for successive $j$. Thus the ordinary summand keeps
just the unit root when it exists. At $r=0$ this amounts to
$a_p(f)$ being a unit. Copies coming from other primes carry
the same Galois representation by the degeneracy isogenies.

We use the ordinary local theorem of Wiles
\cite[Theorem~2.2]{GWiles88} in the covariant formulation of
Diamond and Im \cite[Remarks~12.5.1 and~12.5.15]{GDI}.
On the unramified quotient line arithmetic Frobenius acts
by the unit root of the displayed polynomial if $p\nmid L$,
and by $a_p(f)$ if $p\mid L$. The determinant gives the action
on the kernel line.
Let $\sigma$ belong to inertia over $\Q_p(\mu_m)$ with
$\varepsilon(\sigma)\ne1$. The sum of the kernel lines is
precisely the $\varepsilon(\sigma)$-eigenspace. Hence it
descends to $\Q_p$ and is preserved by all the Hecke operators.
Intersecting with $\mathscr T_r$ gives a saturated lattice.
The actions on both graded pieces follow integrally by
torsion-freeness. This argument does not require distinct
characters modulo $p$. For comparison, see Vu
\cite[Theorem~4.1.2 and \S4.1.1]{GVu} for the integral sequence
and the case $p=3$.
\end{proof}

\subsection{The nontrivial finite diamonds}

\begin{lemma}\label{lem:geommult}
Suppose $r\ge1$, $M\ge5$, and project away from the trivial
finite diamond at $p$. On this part $\mathscr L_r$ exists
and is locally cyclic over the ordinary cuspidal Hecke algebra.
The quotient is unramified with arithmetic Frobenius $U_p$.
The trace of Lemma~\ref{lem:geomwild} identifies
$(\mathscr L_s)_{D_{sr}}$ with $\mathscr L_r$.
\end{lemma}

\begin{proof}
We specify the change of model in the integral comparison.
Let $X^{\rm pt}$ and $X^\mu$ classify respectively a point of
order $m$ and a closed immersion of $\mu_m$. The isomorphism
$w:X^{\rm pt}\to X^\mu$ over $\Q$ sends $(E,A)$ to
$E/\langle A\rangle$ with the immersion determined by the
kernel of the dual isogeny. Indeed evaluation at $A$ identifies
the Cartier dual of the kernel with $\mu_m$. Dualizing again
recovers the point. Replacing $A$ by $aA$ therefore precomposes
the immersion by $a^{-1}$. Over $\mathbf C$ the map is Fricke
up to a diamond. Conjugation by
$\left(\begin{smallmatrix}0&-1\\m&0\end{smallmatrix}\right)$
interchanges the two degeneracies in the Hecke correspondences.
With Cais's conventions \cite[\S1.4, (A.12), Remarks~B.7 and B.23]{GCaisI},
a correspondence $(\pi_1,\pi_2)$ on a Jacobian acts by
$\operatorname{Alb}(\pi_2)\operatorname{Pic}^0(\pi_1)$.
Consequently $w_*$ takes $U_p$ to $U_p^*$ and a diamond to its
inverse. The same rule holds for the other Hecke operators with
the transpose in place of the original correspondence.

Let $e^{*\prime}$ denote the adjoint ordinary projector with
the trivial finite diamond at $p$ removed, and write $G_r$ for
the $p$-divisible group of \cite[Definition~3.1.14]{GCais}. Here
the tame level in Cais's notation is $N=M$. Thus $N>3$
and $Np>4$, as required in Parts~I and~II, respectively, and
both parts allow $p=3$. We use the numbering of the July 2014
manuscript for references to Part~II. With $J^\mu$ the Jacobian of $X^\mu$ we have
\[
 \mathscr T_r\xrightarrow[\ w_*\ ]{\sim} e^{*\prime}T_pJ^\mu\xrightarrow[\ T_p\alpha_r^*\ ]{\sim} T_p G_r
\]
on this summand, by \cite[Proposition~3.1.11, (3.1.12)]{GCais}.
In particular the projected $H^1_{\et}$ in
\cite[(3.2.26)]{GCais} is the
$\Z_p$-linear dual of this Tate module, with no extra Tate twist.
By \cite[Corollary~3.1.21, (3.2.25)--(3.2.29)]{GCais} its Tate
filtration is
\[
 0\longrightarrow T_pG_r^{\rm m}
 \longrightarrow T_p G_r\longrightarrow
 T_pG_r^{\et}\longrightarrow0 .
\]
Over $\Q_p(\mu_m)$ the inertia actions on the two ends are
cyclotomic and trivial. The eigenspace test of
Lemma~\ref{lem:geomfiltration}, followed by saturation, identifies
the left end with $\mathscr L_r$. This also fixes the direction of
the Frobenius convention. On the dual of the right end arithmetic
Frobenius acts by $(U_p^*)^{-1}$, as in
\cite[(1.2.5a), Corollaries~1.2.7--1.2.8]{GCais}.

Both graded lattices are free over the finite wild group ring
by \cite[Corollary~1.2.8 and the proof of (3.2.27)]{GCais},
using the coefficient-of-identity pairing for the dual. Taking
$D_{sr}$-coinvariants therefore preserves exactness and gives a
saturated submodule of the coinvariants of the middle term.
Over $\mathbf Q_p$ the trace identifies this subspace with the
lower subspace, by the inertia eigenspace test over
$\mathbf Q_p(\mu_{Mp^s})$. Saturation and
Lemma~\ref{lem:geomwild} give the asserted integral identification.

For cyclicity let $\Lambda_{\rm w}$ be the completed group ring
of the wild diamonds over $W(\overline{\mathbf F}_p)$. Denote by
$D_\infty^{\mathrm m}$ and $D_\infty^{\mathrm{\acute et}}$
the multiplicative and \'etale Dieudonn\'e summands of
\cite{GCais}, extending coefficients to this ring and forgetting
the Galois actions. By \cite[Lemma 3.2.10, (3.2.25b)]{GCais},
the linear dual of $\mathscr L_r$ after extending scalars is
the multiplicative Dieudonn\'e module at level $r$, with its
Galois action forgotten. By \cite[Theorem~3.2.2(1)--(2)]{GCais}
this is the finite wild specialization of $D_\infty^{\mathrm m}$.
Write $W=W(\overline{\mathbf F}_p)$. Denote by $\mathfrak H'_W$
Cais's ordinary cuspidal Hecke algebra with the trivial finite
diamond removed, extended from $\Z_p[[1+p\Z_p]]$ to
$\Lambda_{\rm w}$. Then
\cite[Proposition~3.2.3 and Remark~3.2.9]{GCais} give
\[
 \Hom_{\Lambda_{\rm w}}(D_\infty^{\mathrm m},\Lambda_{\rm w})
 \simeq D_\infty^{\et}
 \simeq \mathfrak H'_W .
\]
The last isomorphism intertwines $T^*$ on the left with
multiplication by $T$ on the right. The twists in these
comparisons concern the Galois actions alone.

Duality commutes with specialization by freeness over
$\Lambda_{\rm w}$. For the finite wild group $D$, the pairing
on $W[D]$ taking $x,y$ to the coefficient of $1$ in $xy$ is
perfect. It identifies the group-ring dual with the $W$-linear
dual, with the transpose action on the latter. Thus
$\mathscr L_r\otimes_{\Z_p}W$ is cyclic over the specialized
Hecke algebra, whose action factors through the finite-level
algebra. Faithful flatness and Nakayama's lemma give local
cyclicity before extending scalars.
\end{proof}

\subsection{The trivial finite diamond and good reduction}

\begin{lemma}\label{lem:geomtriv}
Suppose $M\ge5$. For the trivial finite diamond at $p$, and also if $p\nmid m$,
the ordinary submodule exists and is locally cyclic. For positive
wild depths the trace identifies
$(\mathscr L_s)_{D_{sr}}$ with $\mathscr L_r$.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:geomfiltration}.
Choose $\sigma\in I_p$ with $\varepsilon(\sigma)=-1$. Here
$\mathfrak d(\sigma)=-1$. Thus
\[
             \tfrac12(1-\rho(\sigma))\mathscr T_r
                     =\mathscr L_r .
\]
Indeed the two graded actions imply the polynomial
$(X-1)(X+1)$ on the lattice, even for a nonsplit filtration.
The projector commutes with trace and wild diamonds, proving
the trace assertion. For $r\ge1$ and $p\ge5$, compare Ohta
\cite[\S\S1.3.6, 1.3.8 and Theorem~2.1.11]{GOhta00}.

We give a common multiplicity argument for all odd $p$.
At positive depth the trace assertion and Nakayama reduce us
to $r=1$, since the wild augmentation ideal is in the Jacobson
radical and all away-from-$p$ operators and $U_p$ descend
under trace.
Descent by the finite diamonds,
using pullback and norm and the invertibility of $p-1$, gives
the Jacobian of the curve $X$ of group
$\Gamma_1(M)\cap\Gamma_0(p)$. In the good reduction case use
$X=X_1(M)$ directly. We work over the completed strict unramified
DVR and take the model on which the usual Fourier operators are
induced on cotangents. At tame level a choice of root of unity
identifies the two level structures over this base.

At first wild depth the model of $X$ has two smooth components
meeting transversely at the supersingular points
\cite[Part II, (5.2.4)--(5.2.5)]{GOhta20}. For the full finite
diamond quotient this is the regular semistable model of
\cite[V, \S2]{GDR}. The cotangent lattice of the identity
component of the N\'eron model is the lattice of sections of
the relative dualizing sheaf. Indeed the identity component is
the connected Picard scheme of the regular semistable curve
\cite[Chapter 9, \S5, Theorem 4]{GBLR}, with tangent space
$H^1(\mathcal O_X)$, and one applies relative duality. Denote
the ordinary projector on the cotangent lattice by $e_p$.

The expansion at infinity is injective on the ordinary part
of the space of regular differentials on the special fibre.
For the smooth curve this follows by connectedness. In the
semistable case a differential with zero expansion vanishes on
the component through infinity. Matching residues at the nodes
makes its restriction to the other component holomorphic. The
degeneracy $\pi_2$ quotienting by the cyclic subgroup is Frobenius
on the first component and an isomorphism up to a tame diamond
on the second. This follows on the ordinary locus by taking the
multiplicative and the \'etale kernels, respectively. Hence the
differential is $\pi_2^*$ of a holomorphic differential at tame
level. Such a differential lifts integrally by smooth proper
duality. In characteristic zero the Fourier formula on
$dq/q$ gives $U_p\pi_2^*=p\pi_1^*$, where $\pi_1$ forgets
the subgroup, up to a fixed tame diamond if the degeneracy is
renormalized. Thus the differential is killed modulo $p$ by
$U_p$, proving injectivity on the ordinary part. Compare
\cite[Proposition 8.18]{GGross}.

Cartier is bijective on this ordinary cotangent space. In fact
it is the cotangent operation of Verschiebung on the special
Picard variety. Pullback under relative Frobenius of the curve
induces Verschiebung on the Picard variety, since its composite
with Frobenius of the latter is multiplication by $p$.
On $H^1(\mathcal O)$ its tangent map is Frobenius pullback,
whose dual is Cartier, as one sees by the residue pairing at
smooth points. This description also gives preservation of the
ordinary part by functoriality. A differential killed by Cartier
has $a_{pn}=0$ for all $n$. The Fourier formula, with
$a_n(T_pf)\equiv a_{pn}(f)\pmod p$ in the good case, now
gives injectivity and hence bijectivity.

For the integral comparison, complete the N\'eron model at the
identity. The idempotent $e_p$ acts on the formal group by
taking limits on its Artin neighbourhoods, where sufficiently
high powers of $p$ act by zero. The image is a smooth formal
direct factor of dimension $d$, the ordinary cotangent dimension.
Verschiebung is an isomorphism on this factor in the special
fibre by the tangent criterion. Hence multiplication by $p^b$
there is finite free of degree $p^{bd}$, by factorization through
the $b$th Frobenius. This lifts integrally. In power series
coordinates lift a basis for the finite free module modulo $p$,
expand successively modulo $p^j$ and use completeness for
generation and $p$-torsion-freeness for independence.
The resulting finite flat kernels have \'etale Cartier dual,
since Frobenius on the special fibre of the dual is invertible.
They are therefore products of $\mu_{p^b}$ over the strictly
henselian base. They embed in the generic Jacobian torsion,
as the finite local kernels in the completion map into the
original scheme and points specializing to the identity are
determined by their formal coordinates. The Tate lattice is
saturated by injectivity on $p$-torsion, and inertia acts on it
cyclotomically.

The rank $d$ is half the ordinary Tate rank by the
characteristic-zero Hodge decomposition. Indeed on each oldspace
the calculation of Lemma~\ref{lem:geomfiltration} keeps one
differential and one copy of a two-dimensional representation
per ordinary eigenform and per degeneracy away from $p$.
The cyclotomic inertia eigenspace has exactly this rank.
Hence the saturated multiplicative lattice is $\mathscr L_r$.
Finally the cotangent of the
$p$-kernel modulo $p$ is the whole ordinary cotangent space,
since the differential of $[p]$ is zero. For a product of
$\mu_p$ this cotangent space is the dual of the multiplicative
Tate lattice modulo $p$, after extending the residue field and
forgetting the Tate twist. The comparison respects the Hecke
action. The injectivity just proved and $a_n=a_1\circ T_n$
give multiplicity at most one for simultaneous eigenvectors
there. Duality and Nakayama finish the proof.
\end{proof}

\subsection{Descent at small tame levels}

\begin{lemma}\label{lem:geomaux}
The cyclicity and trace conclusions of
Lemmas~\ref{lem:geommult} and \ref{lem:geomtriv} hold also for
$M<5$, whenever the levels in question are at least five.
\end{lemma}
\begin{proof}
Here $r\ge1$. Lemma~\ref{lem:geomsmall} covers $p=3$.
For $p\ge5$ choose a prime $v\nmid Mp$ with $Mv\ge5$ and
$v\not\equiv\pm1\pmod p$. Denote by $f,g$ the two degeneracies
from level $mv$ to $m$ given by $z,vz$. The degree of $f$ is
$v^2-1$. Transfer $f^*$ and pushforward $f_*$ respect the ordinary
filtration by the eigenspace test and commute with the wild
diamonds. They split off the lower level since
$f_*f^*=v^2-1$ is a unit. The maps at different wild depths
commute with trace in the $p$-direction. For transfer this follows
by choosing the additional point of order $v$ independently of
the $p$-power level on the open curves and then passing to compact
homology. Thus trace on the two graded lattices at the smaller
tame level is a direct summand of the corresponding isomorphism
on wild coinvariants at the larger tame level. The same holds for
the submodule itself.

We justify descent of cyclicity, since $U_v$ at the new level
has to be taken into account. Work on the dual of the submodule
modulo $p$ over $\overline{\F}_p$. Fix one simultaneous Hecke
eigenspace and write $a,b$ for the eigenvalues of $T_v$ and
$\langle v\rangle$ there. For a root $\alpha$ of
$X^2-aX+vb$ send a functional $h$ in this space to
\[
            h f_*-(b/\alpha) h g_* .
\]
This is an eigenfunctional for $U_v$ with eigenvalue $\alpha$,
by $f_*U_v=T_v f_*-\langle v\rangle g_*$ and $g_*U_v=vf_*$
as in Lemma~\ref{lem:level}. It is an eigenfunctional for all
other operators, including the new diamonds which act through
the old ones. On precomposing with $f^*$ the result is
$(v-1)(v+1-a/\alpha)h$. Indeed
$g_*f^*=(v-1)\langle v\rangle^{-1}T_v$, since the correspondence
forgetting and then quotienting by a cyclic subgroup gives the
transpose of $T_v$ and a generator can be chosen in $v-1$ ways.
Equivalently, on the complex curve $g$ sends the point induced
on the quotient to its multiple by $v^{-1}$, since the isogeny
on the complex torus is multiplication by $v$.
For two distinct roots the factor cannot vanish for both,
and for a double root $a/\alpha=2$. Thus one obtains an injection
into a single eigenspace upstairs. Its dimension is at most one
by the two preceding lemmas. This proves local cyclicity by
Nakayama's lemma.
\end{proof}

\begin{lemma}\label{lem:geomaction}
On $T$ the image $H$ is cyclic over $R$. The actions on $H$
and $T/H$ are respectively $\delta$ and $1$ at $p$.
\end{lemma}
\begin{proof}
The ordinary submodule is locally cyclic by the preceding
lemmas. All Hecke operators have prescribed values in $R$ after
reduction, and a locally cyclic module over a semilocal ring is
cyclic. For every $r>0$ the actions follow from
Lemma~\ref{lem:geomfiltration}, which has no lower bound on $M$.
Indeed $\lambda_p$ becomes trivial since $U_p=1$ on $T$,
and $\mathfrak d$ acts as $\delta$. The two assertions descend
to the image of $\mathscr L_r$ and the quotient by that image.

For $r=0$ take $\sigma\in I_p$ with $\varepsilon(\sigma)=-1$
and use the inertia projector in the proof of
Lemma~\ref{lem:geomtriv}.
By Lemma~\ref{lem:sign}, with the two signs ordered $+,-$, its
image is the graph
\[
                     y\longmapsto (-b_\sigma y/2,y),
                 \qquad y\in T^- .
\]
For $g\in G_{\mathbf Q_p}$ the negative coordinate of the
translate is $\delta(g)y$, since $c_g b_\sigma=0$.
The quotient is identified with $P$ by
$(x,y)\mapsto x+b_\sigma y/2$. The image of $g(x,0)$ is $x$
since $b_\sigma c_g=0$.
\end{proof}

\subsection{A local test on a pointed torsor}

Let $k_0/\mathbf Q$ be abelian of degree prime to $p$, unramified
at $p$. A $G_{k_0}$-invariant linear functional on the mod $p$
compact homology with values in $\mathbf F_p$ defines a pointed
constant $\mathbf F_p$-torsor on the curve over $k_0$. We use the
rational cusp as base point. Explicitly, let $J_X$ be the Jacobian
and push out its multiplication-by-$p$ torsor by the corresponding
map $J_X[p]\to\mathbf F_p$. Pull back by Abel--Jacobi based at
the cusp. This gives the functional on geometric homology since
Abel--Jacobi identifies the geometric abelianized fundamental
groups, and the zero above the cusp fixes the constant twist.
If the functional is nonzero the torsor is geometrically connected.

\begin{lemma}\label{lem:geomlocal}
Let $r=1$ and $M\ge5$. Suppose that the functional is supported on
the nontrivial finite diamond ordinary summand and kills
$\mathscr L_1$. For every finite extension $F/\mathbf Q_p$
containing $\mu_{Mp}$ and a completion of $k_0$, the torsor
evaluated at any $F$-point is unramified.
\end{lemma}

\begin{proof}
Transport the Jacobian $J_X$ to $J^\mu$ by $w_*$ as in
Lemma~\ref{lem:geommult}. Write $e=e^{*\prime}$ and
$A=B_1^*$ for Cais's good quotient. By
\cite[Propositions~3.1.9 and 3.1.11, (3.1.12)--(3.1.14)]{GCais}
the map $a=\alpha_1^*:J^\mu\to A$ identifies $eJ^\mu[p^\infty]$
with $eA[p^\infty]$ in characteristic zero. In particular
\[
  a:eJ^\mu[p]\xrightarrow{\sim} eA[p]
\]
is an isomorphism. In (3.1.14) the two composites of the indicated
maps are units on the projected groups, so passing to $p$-torsion
introduces no isogeny denominator.

Put $\mathcal O=\mathcal O_F$. The abelian scheme
$\mathcal A/\mathcal O$ extending $A$ exists by
\cite[Proposition~3.1.13]{GCais}, since $F$ contains $\mu_p$.
Every Hecke endomorphism in the integral action extends by the
N\'eron property. Reducing the action modulo $p$ therefore defines
$e$ on $\mathcal A[p]$. Write $G=e\mathcal A[p^\infty]$.
By \cite[Definition~3.1.14, Corollary~3.1.21]{GCais} this is
ordinary. Its multiplicative and \'etale parts give
\[
 0\longrightarrow G^{\rm m}[p]\longrightarrow G[p]
   \xrightarrow{\pi}G^{\et}[p]\longrightarrow 0 .
\]
On the generic fibre $a w_*$ takes the image of
$\mathscr L_1/p$ in the specified summand onto $G^{\rm m}[p]$
by the saturated Tate sequence in Lemma~\ref{lem:geommult}.

Let $h:J_X[p]\to\mathbf F_p$ be the functional. It is supported on
the indicated projector, and vanishes on that image. Thus on the
generic fibre there is a unique $G_F$-map
$\bar h:G^{\et}[p]_F\to\mathbf F_p$ satisfying
\[
                h=\bar h\,\pi e a w_* .
\]
Here $G_F=\Gal(\overline F/F)$, and $\pi e$ is defined on the full $p$-torsion of $A$.
The finite \'etale equivalence extends $\bar h$ over $\mathcal O$,
so $\bar h\pi e$ extends over $\mathcal O$ as well. Push out
$[p]:\mathcal A\to\mathcal A$ in the flat topology by this
homomorphism. The resulting torsor is finite \'etale because
its structure group is constant. Naturality of multiplication
by $p$ and the displayed equality show that the pullback along
$X\to J_X\xrightarrow{aw_*}A$ is exactly the given pointed
torsor. Each $F$-point maps to an integral point of $\mathcal A$
by properness. Evaluation therefore gives an unramified class
over $F$ regardless of its ramification index.
\end{proof}

\subsection{CM fields with a bounded extra \texorpdfstring{$p$}{p}-part}

For this subsection take $r=0$ or $1$. Choose an imaginary
quadratic field $K$ with $\mathcal O_K^\times=\{\pm1\}$ in
which all primes of $Mp$ and all ramification primes of $k_0$
split. Choose an odd split prime $l$ outside these primes with
$l\not\equiv1\pmod p$. Such a prime exists by Chebotarev since
$K\cap\mathbf Q(\mu_p)=\mathbf Q$ by splitting at $p$.
Let $H_n^{\mathrm{cm}}$ be the ring class field of conductor $l^n$
and put
\[
 \begin{aligned}
 B&=K(m\mathcal O_K)k_0,&
 B_0&=B^{\operatorname{Syl}_p\operatorname{Gal}
                   (B/H_0^{\mathrm{cm}})},\\
 E_n&=H_n^{\mathrm{cm}}B_0,&
 E'_n&=H_n^{\mathrm{cm}}B .
 \end{aligned}
\]
Here $K(m\mathcal O_K)$ is the ray class field of the full
modulus. It contains $K(\mu_m)$ by reciprocity. Write $\Sigma$
for the primes of $K$ over $M$ and the ramification primes of
$k_0$.

\begin{lemma}\label{lem:geomfield}
For the $\Gal(K/\Q)$-stable set $\Sigma$ above, let $D'_n$
be the compositum of all cyclic extensions of degree $p$ of
$E'_n$ unramified outside the primes over $\Sigma$. Then
$D'_n/\Q$ is Galois and
$D'_n=D'_{n_0}E'_n$ for $n\ge n_0$ and some $n_0$.
\end{lemma}

\begin{proof}
The full ray modulus and the order of conductor $l^n$ are
stable under conjugation. Their class fields are Galois over
$\Q$, and so is $E'_n$ since $k_0/\Q$ is abelian. Stability
of $\Sigma$ now implies that conjugation permutes the extensions
defining $D'_n$.

Apply \cite[Part II, Corollary~(2.1.8)]{GOhta20} with exponent
parameter one and $\widetilde H_0=B_0$. Conditions (2.1.1)
and (2.1.2) hold by the choices of $K$ and $l$. Since $B/K$
is abelian and $[H_0^{\mathrm{cm}}k_0:H_0^{\mathrm{cm}}]$ is
prime to $p$, we have $H_0^{\mathrm{cm}}k_0\subseteq B_0$.
The degree $[B_0:H_0^{\mathrm{cm}}]$ is prime to $p$. Moreover
$B_0/K$ is unramified above $l$ and ramifies only above rational
primes split in $K$. This verifies (2.1.4), which allows
ramification over the split prime $p$. Every prime in $\Sigma$
lies above a split prime different from $p$, as required for
the corollary.

The density input in
Part I, \S7.4 of that paper is supplied by
\cite[Theorem (2.3.4) and Remark (2.3.5)(1)]{GOhta26}.
More explicitly, in the notation of Part I, p.~381 of
\cite{GOhta20}, keep a subsequence of the $n(\epsilon)$
strictly increasing above the fixed initial index $n_1$.
By the choice before (7.3.3) the shifts
$\{\mathfrak q\}_\Gamma$ lie in
$\ker(\Cl_\infty\to\Cl_{n_1})$, and
(7.2.4)(iv) makes their classes distinct modulo
$\Cl^{\rm alg}$. The $j$-images of the tuples indexed by
$\{\mathfrak a\}_{n(\epsilon)}$ in that kernel contain the tuples
of (2.3.4) in \cite{GOhta26} for this subsequence. Adjoining the initial index adds at most one tuple, which cannot affect density in a positive-dimensional irreducible product. One may choose
the ideal representatives prime to the fixed auxiliary modulus.
The $j$-images are therefore dense. Finiteness of the forgetful
map and irreducibility of the ordinary product in Part I, p.~381,
give the requisite density there. Both results
allow $p=3$.

In particular the elementary abelian $p$-extension in that
corollary has bounded degree over $E_n$. Its Galois group is the
maximal elementary abelian quotient of the group under consideration.
Consequently the maximal pro-$p$ group $\mathcal G_n$ over $E_n$
unramified outside $\Sigma$ has uniformly bounded generator
number, by the pro-$p$ Burnside basis theorem. The extension
$E'_n/E_n$ has $p$-power degree bounded by $[B:B_0]$. It is
unramified outside $\Sigma$. Indeed at the primes over $p$ the
modulus has exponent at most one, and inertia in the ray field
has order dividing $p-1$ there. The ring class field and $k_0$ are unramified there.
The $p$-part of inertia in the compositum is therefore trivial. At primes above $l$
the extension by $B$ is unramified.

The subgroup of $\mathcal G_n$ corresponding to $E'_n$ is the
analogous maximal pro-$p$ group over $E'_n$. The normal closure
over $E_n$ of each finite Galois $p$-extension over $E'_n$
with the prescribed ramification still has $p$-power degree
and the same ramification restriction. Writing $d(-)$ for the minimal number of topological generators
and $\mathcal G'_n$ for this subgroup, Schreier's bound gives
\[
 d(\mathcal G'_n)\le1+[E'_n:E_n]\bigl(d(\mathcal G_n)-1\bigr).
\]
In particular $d(\mathcal G'_n)$ is bounded independently of $n$. Thus
$[D'_n:E'_n]$ is bounded. Base change gives
$D'_n E'_{n+1}\subseteq D'_{n+1}$, and the degree of
$E'_{n+1}/E'_n$ is eventually a power of $l$. Hence the
bounded relative degrees are eventually nondecreasing, and
then constant. The inclusions become equalities.
\end{proof}

\begin{proposition}\label{prop:geomtorsor}
Let $m=Mp^r\ge5$, $r\in\{0,1\}$, $p\nmid M$. Let
$k_0/\Q$ be abelian of degree prime to $p$, unramified at $p$.
A $G_{k_0}$-invariant functional on mod $p$ compact
homology, supported on the ordinary part and killing
$\mathscr L_r$, vanishes.
\end{proposition}

\begin{proof}
Assume there is a nonzero such functional $h$.
We may assume $M\ge5$ throughout. When $M<5$ use
Lemma~\ref{lem:geomsmall} for $p=3$ and otherwise replace
$h$ by $h f_*$ with $f$ as in Lemma~\ref{lem:geomaux}.
This remains nonzero because $f_*f^*$ is a unit, is ordinary
since $f_*$ commutes with $U_p$, and kills the upper ordinary
submodule by functoriality. At $r=1$ replace $h$ by a nonzero
projection to either the trivial finite diamond or its complement.
The projectors are defined over $\Q$ and respect $\mathscr L_1$.
Let $Z\to X$ be the resulting pointed torsor over $k_0$.

\smallskip
\noindent\emph{Step 1. Fields of definition.}
Choose $K,l$ and the fields in Lemma~\ref{lem:geomfield}
after any auxiliary change of level. In particular, if $v$ was
adjoined to the tame level, it splits in $K$ and both primes
above it belong to $\Sigma$.
Use the CM points of \cite[Part II, \S3.2]{GOhta20}, taking a
split ideal of norm $m$ with cyclic quotient. All the lifts
at conductor $l^n$ are defined over $E'_n$. To see this with
both level conventions, take $l^n$ to be the conductor of the
endomorphism order, put $\mathcal O_n=\mathbf Z+l^n\mathcal O_K$
and let $U(m)$ be the ray units inside
$\widehat{\mathcal O}_K^\times$. The stabilizer by complex
multiplication of the full marked level contains
$K^\times(\widehat{\mathcal O}_n^\times\cap U(m))$.
At primes of $m$ the order is maximal and the local units
used here act trivially on the marked torsion. The subgroup is
the intersection of $K^\times\widehat{\mathcal O}_n^\times$
and $K^\times U(m)$, since their two decompositions can differ
by a global unit only, and $\pm1$ are units of $\mathcal O_n$.
Its class field is $H_n^{\mathrm{cm}} K(m\mathcal O_K)$.
In \cite[Part II, \S3.2]{GOhta20} the marking is an embedding
of $\mu_m$. Evaluate it at a fixed $\zeta_m\in E'_n$ to get
the point marking on the same elliptic curve. This identification
over $E'_n$ preserves the underlying CM curve and cyclic subgroup.
It differs from the rational Fricke isomorphism used for the
comparison with the good quotient in Lemma~\ref{lem:geomlocal}.

\smallskip
\noindent\emph{Step 2. Local evaluations.}
For $x\in X(E'_n)$ among these CM points the evaluation of $Z$
is an element of $H^1(E'_n,\mathbf F_p)$. We show that its
restriction to $D'_n$ vanishes. For a nonzero functional on the
$p$-torsion of a Jacobian $J$, the pushout of multiplication
by $p$ is the isogeny
\[
     J/\ker(h)\longrightarrow J,\qquad [y]\longmapsto py
\]
with kernel $J[p]/\ker(h)=\mathbf F_p$. This description also
applies to the functional on a quotient curve used below. Away
from $Mp$ the two abelian varieties have good reduction by
isogeny invariance, and the isogeny is \'etale on good models
since it has degree prime to the residue characteristic.
Thus the evaluation is unramified there. For each place over $p$
let $F_0$ and $F$ be the corresponding completions of $k_0$ and
$E'_n$. In particular $e(F_0/\Q_p)=1<p-1$.

We record where the condition $h(\mathscr L_r)=0$ enters.
Since $k_0$ is unramified at $p$, inertia at $p$ fixes $h$.
In cases \textup{(1)} and \textup{(3)} below it acts on
$\mathscr L_r/p$ by the nontrivial mod $p$ cyclotomic character $\bar\omega$,
so the condition is automatic. In case \textup{(2)}, on the
summand where the point diamond $\langle t\rangle$ at $p$ acts
by $\psi(t)$, the inertia character of $\mathscr L_1/p$ is
\[
        \sigma\longmapsto\bar\omega(\sigma)\psi(\bar\omega(\sigma)).
\]
Thus only the summand with $\psi(t)=t^{-1}$ can require this
hypothesis. Equivalently, $[t]=\langle t\rangle^{-1}$ acts there
by $t$. The vanishing on $\mathscr L_1$ gives the factorization
through the \'etale quotient in Lemma~\ref{lem:geomlocal}.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $r=0$, both abelian varieties have good reduction over
$F_0$. The isogeny extends to a finite \'etale covering of
abelian schemes by \cite[Part II, Proposition~(4.2.1)]{GOhta20},
since its kernel is constant and $e(F_0/\Q_p)<p-1$.
After base change to $\mathcal O_F$, properness gives the required
unramified evaluation.
\item If $r=1$ and the functional is on the nontrivial summand,
then $\mu_{Mp}\subset F$ and Lemma~\ref{lem:geomlocal} applies.
\item If $r=1$ and the finite diamond is trivial, put
$A=(\mathbf Z/p)^{\times}$ and let $u:X\to X/A$ be the quotient
on the point model. On Jacobians put $h_0=|A|^{-1}h u^*$ on
$p$-torsion. Then
\[
          h_0u_*=|A|^{-1}h\sum_{a\in A}\langle a\rangle=h.
\]
Using the image of the base cusp on $X/A$, the norm $u_*$
commutes with Abel--Jacobi. Thus the evaluation at $x$ is
that for $h_0$ at $u(x)$. The quotient parametrizes a tame
marking and a cyclic subgroup of order $p$. It has semistable
reduction over $F_0$ by \cite[V, \S2]{GDR}, or
\cite[Part II, (5.2.4)--(5.2.5)]{GOhta20} after the unramified
choice of tame roots of unity. Its Jacobian and the isogenous
source of the displayed isogeny have semistable reduction.
The specialization of $u(x)$ is in the smooth locus. Indeed its
image at tame level is ordinary since $p$ splits in $K$ and the
CM order is maximal at $p$, whereas the nodes lie over the
supersingular locus. Apply \cite[Part II, Proposition~(4.2.1)
and Corollary~(4.2.4)]{GOhta20} to this isogeny and the
Abel--Jacobi map over $F_0$ with extension $F/F_0$.
The ramification bound there is on $F_0$, and the smooth-locus
condition is on the point over $F$. This proves the assertion
also in this case.
\end{enumerate}
The evaluation is therefore unramified outside $\Sigma$, so
every fibre splits over $D'_n$ by its definition.

\smallskip
\noindent\emph{Step 3. Reduction and Ihara's theorem.}
By Chebotarev choose a rational prime $v_0\nmid 6Mpl$
unramified in $D'_{n_0}/\Q$, away from the primes of bad
reduction of the curve and cover, with Frobenius conjugate to
complex conjugation in $\Gal(D'_{n_0}/\Q)$. It is inert in $K$,
and its prime
in $K$ splits completely in $D'_{n_0}$ because the square of
that Frobenius is trivial. It splits in every $H_n^{\mathrm{cm}}$
as it is generated by a rational integer prime to $l$.
Lemma~\ref{lem:geomfield} gives complete splitting over $K$
in every $D'_n$, using base change also for $n<n_0$.
Moreover $v_0\equiv-1\pmod m$ since $\mu_m\subset D'_{n_0}$.

Now reduce at a compatible choice of primes over $v_0$.
By \cite[Part II, Proposition (3.2.5)]{GOhta20} these CM
points map onto the supersingular locus over
$\mathbf F_{v_0^2}$. Indeed the ray field for the conjugate
split ideal in \cite[Part II, (3.2.2)]{GOhta20} is contained in
$K(m\mathcal O_K)$, so the required splitting holds.
The dual of the isogeny in Step~2 gives the inclusion
$\mu_p\hookrightarrow J^\vee\simeq J$. Its dual isogeny,
pulled back by the same based Abel--Jacobi map, recovers our
pointed torsor. Since $v_0\ne p$, \cite[Part II, Lemma~(4.1.5)(i)
and Proposition~(4.1.6)]{GOhta20} therefore give a geometrically
connected \'etale cover on reduction.
All the points of a fibre over any chosen CM lift are defined
over fields with residue field $\mathbf F_{v_0^2}$ and reduce
to distinct points by \'etaleness. Hence the reduced torsor
splits completely at every supersingular point. Pull it back
by the full-level map from Ihara's model of $X(m)$ over
$\mathbf F_{v_0^2}$ as in
\cite[Part II, (3.2.6) and p.~404]{GOhta20}.
Since $v_0\equiv-1\pmod m$, the scalar acting in the
Ihara descent datum is trivial modulo sign. Over
$\mathbf F_{v_0^2}$ the chosen primitive root still identifies
the point and $\mu_m$ markings, as in Step~1. The geometric degree is $m$
by the index of $\Gamma(m)$ in $\Gamma_1(m)$, and the cusp
widths above infinity are $m$ and $1$, respectively.
Hence the map is totally ramified there.
Its geometric function field can therefore contain no
nontrivial everywhere unramified subextension. The pullback
remains geometrically connected since our cover is cyclic of
prime degree. This contradicts Ihara's theorem
\cite[{[MT 2]}$_m$]{GIhara}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orbit}]
It remains by Lemma~\ref{lem:geomaction} to prove the spanning
assertion. Reduce at a maximal ideal of $R$, with residue field
$k$, and write $V=T\otimes_R k$ and $\overline H$ for the image
of $H$ in $V$. When $r>1$ the wild diamonds act trivially on
this field. Lemmas~\ref{lem:geomwild}--\ref{lem:geomaux}
identify the pair $(V,\overline H)$ with that at first depth
by taking coinvariants and then the same residual Hecke
quotient. Here the operators defining $I$ correspond under
trace, and the assertion on images uses only surjectivity of
the trace on the submodules. The small case $Mp=3$ was treated
in Lemma~\ref{lem:geomsmall}.

If $V/k[G_{\mathbf Q}]\overline H$ is nonzero take a simple
quotient. Its character is $1$ or $\bar\delta$.
Indeed the two sign projectors belong to the image algebra,
and the ideal generated by the off-diagonal blocks is square-zero
by Lemma~\ref{lem:sign}. The diagonal algebra acts by the stated
characters. This quotient is trivial on $G_{\mathbf Q_p}$ by
Lemma~\ref{lem:geomaction}. Take $k_0$ to be the fixed field of
the kernel of its character, an abelian extension of degree
prime to $p$ unramified at $p$. At $r=0$ we have
$\bar\delta|_{I_p}=\bar\omega\ne1$, since the diamonds of level
$M$ are unramified at $p$. Only the trivial character occurs
in this case and $k_0=\Q$. Composing with the ordinary and
residual projections and a nonzero $\mathbf F_p$-coordinate on
the image gives a nonzero $G_{k_0}$-invariant functional on
the full mod $p$ homology killing $\mathscr L_r$ at depth zero
or one. Proposition~\ref{prop:geomtorsor} excludes this.
Nakayama proves the claim. In a cyclic quotient with scalar
action the image of $H$ already contains every translate.
\end{proof}

\end{document}